\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.3in,textheight=9.3in,top=.55in,footskip=30pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{times,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@maketitle}{\vskip 2em}{\vskip 0em}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .9em}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .5em}{}{}
\makeatother
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\disc}{\Disc}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\covol}{\operatorname{covol}}
\newcommand{\Pf}{\operatorname{Pf}}

\newcommand{\vol}{\operatorname{vol}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\eps}{\varepsilon}
\newcommand{\OO}{\mathcal O}
\newcommand{\oo}{\mathfrak{o}}
\newcommand{\PP}{\mathbb P}
\newcommand{\cP}{\mathcal P}
\newtheoremstyle{numbered}{\topsep}{\topsep}{\itshape}{}{\bfseries}{}{.5em}{}
\theoremstyle{numbered}
\newtheorem{mainthm}{Theorem}
\newtheorem{theorem}[mainthm]{Theorem}
\newtheorem{proposition}[mainthm]{Proposition}
\newtheorem{lemma}[mainthm]{Lemma}
\newtheorem{corollary}[mainthm]{Corollary}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\newtheorem{remark}[mainthm]{Remark}
\newlength{\sigcountwidth}
\newlength{\sigdenwidth}
\newenvironment{siglimits}{%
  \settowidth{\sigcountwidth}{$M_6^{(3)}(-X,0)$}%
  \settowidth{\sigdenwidth}{$1440$}%
  \begin{list}{}{\setlength\leftmargin{2.45em}%
    \setlength\labelwidth{1.75em}\setlength\labelsep{.7em}%
    \setlength\topsep{.8ex}\setlength\itemsep{1.15ex}\setlength\parsep{0pt}}%
}{\end{list}}
\newcommand{\sigline}[7]{\item[\textup{(#1)}]$\displaystyle
 \lim_{X\to\infty}\frac{\mathmakebox[\sigcountwidth]{#2_6^{(#3)}(#4)}}{X}
 =\frac{#5}{\mathmakebox[\sigdenwidth]{#6}}#7$}
\title{\fontsize{18}{22}\selectfont The density of discriminants of sextic rings and fields}
\author{\Large Manjul Bhargava and Robert Lemke Oliver}
\date{\Large December 13, 2026}
\hypersetup{pdftitle={The density of discriminants of sextic rings and fields},
 pdfauthor={Manjul Bhargava and Robert Lemke Oliver},pdfsubject={Counts of sextic fields and orders.},
 bookmarksnumbered=true}
\begin{document}
\maketitle
\setlength{\abovedisplayskip}{7.25pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{7.25pt plus 2pt minus 3pt}

\begin{abstract}
We determine the density of discriminants of sextic fields of each
real signature. In particular, for $S_6$-sextic fields we prove the
asymptotic formula, including the leading constant, as conjectured
by the first author. We also determine the density of discriminants
of all orders in sextic fields.

We parametrize primitive sextic rings of nonzero discriminant by
using a decic resolvent map and configurations of six points
in~$\mathbb P^4$. We then count orders in sextic fields by counting
integral solutions of ten quadratic equations in sixteen variables
as a quaternary quadratic form varies.  A sieve to maximal orders is
then used to count sextic fields. 
\end{abstract}

\section{Introduction}

The purpose of this article is to prove the following theorem.

\begin{mainthm}\label{main:density}
Let $N_6^{(i)}(\xi,\eta)$ denote the number of isomorphism classes of $S_6$-sextic
fields $L$ with $6-2i$ real embeddings for which $\xi<\Disc(L)<\eta$. Then
\begin{siglimits}
\sigline{a}{N}{0}{0,X}{1}{1440}{\prod_p (1+p^{-2}+p^{-3}-2p^{-5}-p^{-6}),}
\sigline{b}{N}{1}{-X,0}{1}{96}{\prod_p (1+p^{-2}+p^{-3}-2p^{-5}-p^{-6}),}
\sigline{c}{N}{2}{0,X}{1}{32}{\prod_p (1+p^{-2}+p^{-3}-2p^{-5}-p^{-6}),}
\sigline{d}{N}{3}{-X,0}{1}{96}{\prod_p (1+p^{-2}+p^{-3}-2p^{-5}-p^{-6}).}
\end{siglimits}
\end{mainthm}
\noindent
Theorem~\ref{main:density} proves \cite[Conjecture~1.2]{Mass}
in degree six.

We also obtain a count of all orders in $S_6$-sextic fields.

\begin{mainthm}\label{main:orders}
Let $M_6^{(i)}(\xi,\eta)$ denote the number of orders $R$, up to isomorphism,
in $S_6$-sextic fields having $6-2i$ real embeddings, with $\xi<\Disc(R)<\eta$.
Then there is a positive constant $\beta$ such that
\begin{siglimits}
\sigline{a}{M}{0}{0,X}{\beta}{1440}{,}
\sigline{b}{M}{1}{-X,0}{\beta}{96}{,}
\sigline{c}{M}{2}{0,X}{\beta}{32}{,}
\sigline{d}{M}{3}{-X,0}{\beta}{96}{.}
\end{siglimits}
\end{mainthm}

As in \cite[\S3.3]{Quartic}, \cite[\S1]{Quintic}, 
\cite[(4.2)]{Mass}, and  \cite[Theorem~8, (8)]{BST}, the constants appearing in
Theorems~\ref{main:density} and~\ref{main:orders} have a natural interpretation.
Indeed, the sextic \'etale $\R$-algebra
$L_\infty=\R^{6-2i}\times\C^i$ has $2^i i!(6-2i)!$ automorphisms.
Summing over the four signatures in order of increasing $i$ gives
\begin{equation}\label{eq:alphainfty}
 \alpha_\infty=\beta_\infty=\frac12\sum_{L_\infty}\frac1{|\Aut_\R(L_\infty)|}
 =\frac1{1440}+\frac1{96}+\frac1{32}+\frac1{96}=\frac{19}{360}.
\end{equation}
Thus the four
signatures occur in the proportions $1:15:45:15$ in both
theorems. These are precisely the numbers of permutations in $S_6$
that are products of $0$, $1$, $2$, and $3$ disjoint transpositions,
respectively.

Similarly, for any prime $p$, let
\begin{align}
 \alpha_p&=\frac{p-1}{p}
       \sum_{L_p}\frac1{|\Aut_{\Q_p}(L_p)|}\cdot\frac1{\Disc_p(L_p)},
             \label{eq:alphap}\\
 \beta_p&=\frac{p-1}{p}\sum_{R_p}
       \frac1{|\Aut_{\Z_p}(R_p)|}\cdot\frac1{\Disc_p(R_p)},
             \label{eq:betap}
\end{align}
where $L_p$ ranges over the sextic \'etale $\Q_p$-algebras and
$R_p$ over the $\Z_p$-orders in such algebras, up to isomorphism.
Here $\Disc_p(R_p)=|\Disc(R_p)|_p^{-1}$, and $\Disc_p(L_p)$ means
$\Disc_p$ of the maximal order of~$L_p$. Then
\begin{equation}\label{eq:localproducts}
 \alpha_p=1+p^{-2}+p^{-3}-2p^{-5}-p^{-6},\qquad
 \beta=\prod_p\beta_p.
\end{equation}
The first equality follows from a mass formula for \'etale extensions of given degree over $\Q_p$
\cite[Proposition~2.3]{Mass}. We prove the second in
\S\ref{s:15}. Thus the sums of the four constants in
Theorems~\ref{main:density} and~\ref{main:orders} are
$\alpha_\infty\prod_p\alpha_p$ and $\beta_\infty\prod_p\beta_p$,
respectively. In Theorem~\ref{main:density} we may prescribe
the completions at finitely many primes by restricting the
corresponding sums in \eqref{eq:alphap} (Proposition~\ref{prop:localfields}).

The analogues of Theorems~\ref{main:density} and \ref{main:orders} 
for $n=3$, $4$, and $5$ were
proved in \cite{DH} \& \cite[Theorem~8]{BST}, \cite[Theorems~1 and~2]{Quartic},
and \cite[Theorems~1 and~2]{Quintic}, respectively.
For $n=2$ the analogous formulas are elementary, with an extra
factor of two for ordinary counts required since every quadratic field
and every order in it has two automorphisms (see \cite{Mass}).

A sextic field is \emph{primitive} if it has no proper intermediate
field. Primitive fields with group other than~$S_6$ and their
orders contribute $o(X)$ to the respective counts (\S\ref{s:15}).
The remaining fields have a quadratic or a cubic subfield.
In \S\ref{s:towers} we count the two types of towers, showing
that their overlap contributes $o(X)$. This gives the densities
for \emph{all} sextic fields and their orders by signature
(Corollary~\ref{main:all}). In particular the number of sextic
fields of absolute discriminant less than $X$ is $cX+o(X)$ for
some $c>0$.

\subsection{The parametrization of sextic rings}\label{s:paramintro}

In \cite{HCLIII} and \cite{HCLIV}, respecitvely, quartic rings with a cubic resolvent
were parametrized by integral orbits of pairs of ternary quadratic
forms, and quintic rings with a sextic resolvent by integral
orbits of quadruples of alternating $5\times5$ matrices. We
recall two approaches to these parametrizations: one via multiplication, and the other via
the quadrics through four points in $\PP^2$ or five points in
$\PP^3$. Both extend to sextic rings and lead to the same
parametrization by quadratic forms.

A ring $R$ of rank $n$ is commutative with identity and free of
rank $n$ over $\Z$. Write $[1,v_1,\ldots,v_{n-1}]_R$ for the
determinant of these columns in a basis beginning with $1$.
We may lift the $v_i$ from $R/\Z$ arbitrarily.

\vspace{-.1in}
\paragraph{Quartic rings.}
How does a pair of ternary quadratic forms describe multiplication
in a quartic ring $R$? Let $S$ be a cubic resolvent of $R$.
In bases of $R/\Z$ and $S/\Z$ write the cubic resolvent map as
\[
 \phi_{4,3}:R/\Z\longrightarrow S/\Z,\qquad
 \bar u\longmapsto (A(u),B(u)).
\]
With compatible orientations the identity of
\cite[Lemma~9 and (29)]{HCLIII} is
\[
       [1,u,v,uv]_R=[1,\phi_{4,3}(\bar u),\phi_{4,3}(\bar v)]_S
                   =A(u)B(v)-B(u)A(v).
\]
The left side is the coefficient of $1\wedge u\wedge v\wedge uv$
in the induced basis of $\bigwedge^4 R$. It depends only on
$\bar u,\bar v$, since changing the lifts changes $uv$ by a
linear combination of $1,u,v$. Comparing coefficients recovers
the products modulo scalars up to the choice of lifts.
Associativity then gives the scalar terms.

Where do the two conics come from? Suppose that $\Disc(R)\ne0$.
Over $\overline\Q$ the four coordinate idempotents $e_i$ of the
split algebra give four points $[\bar e_i]$ in the projective
plane of $R$ modulo scalars. In split coordinates $u=(u_1,\ldots,u_4)$
the entries of the cubic resolvent, modulo a common summand, are
$u_i u_j+u_k u_\ell$ for the three pairings $ij\mid k\ell$.
They agree at each $e_i$. Their differences, such as $(u_1-u_2)(u_3-u_4)$, span the pencil of
conics through the four points. Thus the very same $A$ and $B$
that give the multiplication law cut out the four points.

\vspace{-.1in}
\paragraph{Quintic rings.}
Let $R$ now be a quintic ring with sextic resolvent $S$, and
put $V=S/\Z$. The fundamental resolvent map
\[
       \phi_{5,6}:R/\Z\longrightarrow\bigwedge\nolimits^2 V
\]
is linear. In compatible bases it is given by an alternating
matrix $M(u)$ of size five whose entries are linear forms in
four variables.
Let $P(u)$ be the column of the five signed $4$ by $4$ Pfaffians
of $M(u)$. The analogue of the quartic identity is
\[
                      [1,u,w,v,uv]_R=P(u)^tM(w)P(v)
\]
by \cite[\S\S4--5, (13), Lemma~4(a) and the normalization following
(20)]{HCLIV}. The identity extends to discriminant zero by
polynomiality in the matrix entries. As $w$ runs through a basis
of $R/\Z$ we recover, up to signs, the four components of
$1\wedge u\wedge v\wedge uv$ and hence the multiplication law.

For $\Disc(R)\ne0$ the five points $[\bar e_i]$ in $\PP^3$
are cut out by the five Pfaffians. The six pairs of complementary
pentagons on five letters index the six embeddings of the resolvent
algebra. Identifying $\bigwedge^4 V$ with $V^\vee$ by the chosen
basis, $\tfrac12 M(u)\wedge M(u)$ has coordinates $P(u)$.
With the normalization of \cite[\S8, (40) and Theorem~9]{HCLIV},
Cayley's quadratic resolvent map $R/\Z\to V^\vee$ is
$\bar u\mapsto 4P(u)$ in this dual basis. Thus the linear map
$M$ gives, by its Pfaffians, the very quadrics through the five
points that occur in the multiplication law.

\vspace{-.1in}
\paragraph{The two constructions.}
To see how both constructions extend to degree six, let $R$ be
a ring of rank $n\ge4$. Multiplication gives a form, quadratic in
each variable,
\[
 Q_R(\bar u,\bar v)=\bar u\wedge\bar v\wedge\overline{uv}
                  \in\bigwedge\nolimits^3(R/\Z).
\]
Wedging with $1$ gives $1\wedge u\wedge v\wedge uv$ in
$\bigwedge^4 R$. The $\binom{n-1}{3}$ components of $Q_R$
thus give one, four, and ten determinants in degrees four,
five, and six, respectively.

On the other hand, for $\Disc(R)\ne0$ we have $n$ points in
$\PP^{n-2}$. Explicitly, let $\alpha_0=1,\alpha_1,\ldots,\alpha_{n-1}$
be a basis of $R$ and let $\alpha_0^*,\ldots,\alpha_{n-1}^*$
be its trace-dual basis in $R\otimes\Q$. Writing $\alpha^{(i)}$
for the $i$th conjugate of $\alpha$, we have, as in \cite[\S2]{HCLIV},
\[
 x_R^{(i)}=[\bar e_i]=[\alpha_1^{*(i)}:\cdots:\alpha_{n-1}^{*(i)}],
 \qquad X_R=\{x_R^{(1)},\ldots,x_R^{(n)}\}.
\]
Indeed, $\Tr(e_i\alpha_j^*)=\alpha_j^{*(i)}$. The $\bar e_i$
sum to zero and any $n-1$ are independent, so the $n$ points
are in \emph{general position}.

Why do the same quadratic forms arise in both constructions?
Since $e_i v=v^{(i)}e_i$, we have $Q_R(\bar e_i,\bar v)=0$
for every $v$. Hence the coefficients in $v$ of the components
of $Q_R$ are quadrics in $u$ through the $n$ points. In fact,
they span the whole space $I_2(X_R)$ of such quadrics. Write
$u_i=u^{(i)}$. For distinct $i,j,k,\ell$, put $v=e_i+e_j$ and
take the minor of $(1,u,v,uv)$ on rows $i,j,k,\ell$ in split
coordinates. We obtain $\pm(u_i-u_j)(u_k-u_\ell)$.

There is a particularly simple basis for this space over a
splitting field. Arrange the $n$ letters in cyclic order and
attach to the $i$th edge the linear form
$h_i=u_i-u_{i+1}$, with subscripts taken modulo $n$.
The only relation among the $h_i$ is $\sum_i h_i=0$. Thus
the products $h_i h_j$, $i<j$, form a basis of the quadrics
on $\PP^{n-2}$. Indeed, the relation
eliminates the squares and there are $\binom n2$ products.
At $e_i$ the only nonzero product is $h_{i-1}h_i$. Hence
a basis of $I_2(X_R)$ is given by the products belonging to
\emph{disjoint edges}. Each is one of the minors just obtained,
and their number is
\[
           \dim I_2(X_R)=\binom n2-n=\frac{n(n-3)}2.
\]
For four letters these are the two conics $h_1h_3,h_2h_4$.
For five letters the five products $h_i h_{i+2}$ are, up to
sign, the Pfaffians of the alternating matrix with entries
$h_i$ in positions $(i,i+1)$ cyclically and zeros off the
edges of the pentagon, a special case of \cite[(4)]{HCLIV}.
This choice of basis over the splitting field is only for
describing the quadrics. The space they span is defined over $\Q$.

\vspace{-.1in}
\paragraph{Sextic rings and the decic resolvent.}
The nine pairs of disjoint edges of a hexagon give the nine
quadrics through the six points in $\PP^4$. The expression
$1\wedge u\wedge v\wedge uv$ already occurs on the sextic side
of \cite[Lemma~7]{HCLIV}, where it recovers multiplication in
the sextic resolvent of a quintic ring. For an arbitrary sextic
ring $R$ of nonzero discriminant, how can we express the ten
determinants $[1,u,a,b,v,uv]_R$, with $a,b$ ranging over the
ten pairs from an ordered basis of $R/\Z$, in terms of these
nine quadrics?

Put $L=R\otimes\Q$. The three pairings of four letters now give
way to the ten partitions of six letters into two triples. Let
$L_{10}$ be the \'etale $\Q$-algebra of this Galois set.
For $u\in L$ and $\pi=ijk\mid\ell mr$ put
\[
 p_\pi(u)
    =u_i u_j+u_i u_k+u_j u_k+u_\ell u_m+u_\ell u_r+u_m u_r .
\]
Adding $c\in\Q$ to $u$ adds $2c\Tr(u)+6c^2$ to every entry.
We thus obtain a quadratic map
\[
              \phi_{6,10}:L/\Q\longrightarrow L_{10}/\Q.
\]
Its nine coordinates form a basis of $I_2(X_R)$. Indeed, all ten
expressions vanish at each $e_i$. For a triple $I$ let
$e_I=\sum_{i\in I}e_i$. Then $p_\pi(e_I)$ is $3$ if $\pi=I\mid I^c$
and $1$ otherwise. Thus the values of $\phi_{6,10}$ at the
$\bar e_I$ are twice the ten coordinate vectors modulo scalars,
and so span the target over $\overline\Q$.

Write $P(u)$ for the coordinate column of $\phi_{6,10}(\bar u)$
in a basis of $L_{10}/\Q$. The sextic analogue of the quartic
and quintic identities is
\begin{equation}\label{eq:sexticidentity}
                 [1,u,a,b,v,uv]_R=P(u)^tN(a,b)P(v).
\end{equation}
Indeed, the left side belongs to $I_2(X_R)$ in each of $u,v$.
Thus it determines a unique rational matrix $N(a,b)$ of order nine.
Interchanging $u,v$ changes the sign, so $N$ is skew-symmetric.
Its entries are alternating bilinear forms in $\bar a,\bar b$.

We can read off these forms from the ten partitions. Over a splitting
field omit one partition $\pi_0$ and take $P_\pi=p_\pi-p_{\pi_0}$
for $\pi\ne\pi_0$. For $\rho=I\mid I^c$ put $E_\rho=e_I$.
Then $P_\pi(E_\rho)=2\delta_{\pi\rho}$ for $\pi,\rho\ne\pi_0$, so
\[
       4N_{\pi\rho}(a,b)=[1,E_\pi,a,b,E_\rho,E_\pi E_\rho]_R .
\]
Either triple gives the same answer, since replacing $E_\rho$ by
$1-E_\rho$ negates its class modulo scalars and the determinant
is quadratic in that class.

For $\pi\ne\rho$ choose the triples $ijm$ and $k\ell m$, so
$E_\pi E_\rho=e_m$. Let $\delta$ be the determinant of the embedding
matrix of the chosen basis of $R$, with rows in the order
$i,j,k,\ell,m,r$. Subtracting the second row from the first and
the fourth from the third in the split determinant gives
\[
 4\delta N_{\pi\rho}(a,b)
    =(a_i-a_j)(b_k-b_\ell)-(b_i-b_j)(a_k-a_\ell).
\]
Thus the differences $H_{ij}(u)=u_i-u_j$ on disjoint pairs give
both the quadrics $H_{ij}H_{k\ell}$ and the entries
$4\delta N_{\pi\rho}=H_{ij}\wedge H_{k\ell}$. They reappear on
the secants in \S\ref{s:affine}.

By \eqref{eq:sexticidentity}, both constructions extend to sextic
rings and give the same parametrization by quadratic forms. In each
degree, the coordinates of the quadratic resolvent map form a basis
of $I_2(X_R)$ over $\Q$.
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
 \toprule
 n & X_R & \dim I_2(X_R) & \text{Degree of resolvent}\\
 \midrule
 4 & \text{four points in }\PP^2 & 2 & 1+2=3\\
 5 & \text{five points in }\PP^3 & 5 & 1+5=6\\
 6 & \text{six points in }\PP^4 & 9 & 1+9=10\\
 \bottomrule
\end{array}
\]
For $u\in R$ the entries of $p(u)=(p_\pi(u))_\pi$ are algebraic
integers. Since $R$ is Zariski dense in $L$, these $p(u)$ together
with $1$ span $L_{10}$ over $\Q$. Hence
$S=\Z[p(u):u\in R]$ is an order of rank ten in $L_{10}$.
We call $S$ the \emph{decic resolvent} of $R$ and obtain by
restriction the quadratic map
\[
                 \phi_{6,10}:R/\Z\longrightarrow S/\Z.
\]

\vspace{-.1in}
\paragraph{The integral parametrization.}
The nine quadrics recover the six points. Scaling a basis of $R/\Z$
by a positive integer $c$ leaves the points unchanged but replaces
$R$ by $\Z+cR$, of index $c^5$. Call a ring \emph{primitive} if it
does not arise this way with $c>1$.

Put $E=\Z^5$ and let $V_\Z$ be the lattice of forms
\[
 Q_m(x,y)=x\wedge y\wedge m(x,y)\in\bigwedge\nolimits^3 E ,
\]
as $m:E\times E\to E$ runs through the symmetric bilinear maps.
Here $(gQ)(x,y)=(\bigwedge^3g)Q(g^{-1}x,g^{-1}y)$ for
$g\in\GL_5(\Z)$. Let $X(Q)$ be the common zero locus in
$\PP^4(\overline\Q)$ of the coefficients in $y$ of the components
of $Q$. A basis of $R/\Z$ gives $Q_R\in V_\Z$.

We shall see in \S\ref{s:pfaffians} that the six points determine
a line of possible tensors $Q_R$. A primitive integral generator
of this line, unique up to sign, gives a primitive ring $R_0$.
Since $Q_{\Z+cR_0}=cQ_{R_0}$ in the scaled basis, the content of
$Q_R$, i.e., the greatest integer dividing it in $V_\Z$, tells
us which of the rings $\Z+cR_0$ we started with.

\begin{mainthm}\label{thm:frames}
\textup{(a)} The map $R\mapsto Q_R$ gives a canonical bijection
between the isomorphism classes of sextic rings of nonzero
discriminant and the $\GL_5(\Z)$-orbits on elements $Q\in V_\Z$ for which
$X(Q)$ consists of six points in general position. We have
$X(Q_R)=X_R$, the stabilizer of $Q_R$ is isomorphic to $\Aut(R)$,
and $\Disc(R)$ is a homogeneous polynomial of degree ten in $Q_R$.

\smallskip
\noindent\textup{(b)} The map $R\mapsto X_R$ gives a canonical
bijection between the isomorphism classes of primitive sextic rings
of nonzero discriminant and the $\GL_5(\Z)$-orbits on the
Galois-invariant sets of six points in general position in
$\PP^4(\overline\Q)$. The rings giving the same orbit as a primitive
ring $R$ are $\Z+cR$, $c=1,2,\ldots$, of discriminants
$c^{10}\Disc(R)$, respectively.
\end{mainthm}

The six points are conjugate precisely when $L$ is a field,
in which case the number of real points gives its signature.
The field is primitive precisely when the fifteen secants of
$X_R$ are conjugate (Lemma~\ref{lem:absolute}). The maximal order
of every sextic field is primitive as a ring, whether or not the
field is primitive.

In his Princeton thesis~\cite[Chapter~5]{Lee}, S.~H. Lee
parametrized primitive sextic rings of nonzero discriminant
by $\GL_5(\Z)$-classes of primitive integral Segre cubic forms
in five variables. He also associated to the quadruple of
alternating matrices of a nondegenerate quintic ring a Segre
cubic giving a subring of its sextic resolvent algebra.

In degrees four and five the parametrizations lead to a count
of irreducible integral points in fundamental domains, followed
by a sieve for maximality \cite{Quartic,Quintic}. In degree six
we first fix part of the multiplication table and count its
possible completions.

\vspace{-.1in}
\paragraph{Why choose a hyperplane?}
On a hyperplane in $\PP^{n-2}$ the space of all quadrics has dimension
$\binom{n-1}{2}$, exactly one more than $\dim I_2(X_R)$. If the
hyperplane misses $X_R$, restriction is injective on $I_2(X_R)$.
Indeed, a quadric divisible by the equation of the hyperplane
would have a linear factor vanishing at all $n$ points. Thus
the restrictions span a hyperplane in the space of quadrics.

In degree six let $\lambda:L\to\Q$ give the last coordinate in
a basis of $R/\Z$ and put $W=(\ker\lambda)/\Q$. Choose the basis
so that $\PP(W)$ misses the six points. Any basis will do for
a field, since a rational hyperplane containing one of the six
conjugates would contain all of them. The coefficient of the last
basis vector in the products of the first four gives the
\emph{middle form}
\[
             B(\bar u,\bar v)=\lambda(uv)
                 \qquad (u,v\in\ker\lambda).
\]
This form is nonsingular by \S\ref{s:affine}. Contracting
$Q_R$ with $\lambda$ gives
\[
       \iota_\lambda Q_R(\bar u,\bar v)
                  =B(\bar u,\bar v)\,\bar u\wedge\bar v
                    \qquad(\bar u,\bar v\in W).
\]

How does $B$ arise from the decic resolvent? Lift the basis to
$u_1,\ldots,u_4,x_0$ in $R$ with $\lambda(x_0u_i)=0$. Identifying
$W$ with the span of the first four lifts, write
\[
          uv=a(u,v)1+C(u,v)+B(u,v)x_0\qquad (u,v\in W).
\]
Then $T(u,v,w)=B(C(u,v),w)=\lambda(uvw)$ is symmetric. In
\S\ref{s:affine} we identify $L_{10}/\Q$ with
$\Sym^2(W^*)/\Q B$ so that
\begin{equation}\label{eq:homogeneousres}
 \phi_{6,10}(w+t\bar x_0)
       =\big[B(w,\cdot)^2-t\,T(w,\cdot,\cdot)-t^2a\big].
\end{equation}
At $t=0$ the linear map $w^2\mapsto[B(w,\cdot)^2]$ on
$\Sym^2 W$ has kernel $\Q B^{-1}$. Thus the nine restricted
quadrics span exactly the hyperplane of symmetric matrices $A$
with $\operatorname{tr}(B^{-1}A)=0$. They recover $B$ up to
scale, and the contraction above gives its scale. Geometrically,
the fifteen secants meet $\PP(W)$ in fifteen points, those from
disjoint pairs being orthogonal for $B$.

At $t=1$ the linear terms determine $T$ and hence $C$, since
$f(w)B(u,v)$ can be fully symmetric only if $f=0$. The constant
terms give $a$ modulo $\Q B$, reflecting the freedom to add a
scalar to $x_0$.

We may still translate the origin. Adding a linear combination
$b$ of the first four basis vectors to the last and restoring
$\lambda(x_0u_i)=0$ replaces $C$ by $C-\mathcal S_b$, where
\[
               \mathcal S_b(u,v)=B(b,u)v+B(b,v)u+B(u,v)b .
\]
We call this change of basis a \emph{shear}. Given the first four
vectors, there are two choices for the last modulo integral shears,
one for each sign of $\lambda$. We identify bases carried to one
another by a ring isomorphism followed by an integral shear.

\vspace{-.1in}
\paragraph{The integral points.}
The four parameters of a shear leave $20-4=16$ coordinates
for the class $\sigma=[C]$ of $C$ modulo rational shears.
Given $B$ and a representative $C$, associativity determines
$a$ modulo $\Q B$ and imposes ten quadratic equations on the
sixteen coordinates of $\sigma$. Their solutions form an
eleven-dimensional cone $\mathcal P_B$. The nine quadrics through
$X_R$ describe one configuration, while the ten quadrics defining
$\mathcal P_B$ allow the ring to vary.

Scaling all five basis vectors modulo scalars by $t$ multiplies
the discriminant by $t^{10}$ as in Theorem~\ref{thm:frames}.
To keep $B$ fixed we scale the first four by $t$ and the last
by $t^2$. This multiplies $\sigma$ by $t$ and the discriminant
by $t^{12}$. Thus $\Delta_B(\sigma)$ is homogeneous of degree twelve.

The pair $(B,\sigma)$ determines the rational algebra and the
basis modulo rational shears. Two orders giving this pair have
the same discriminant. If one is maximal, it contains the other
after we identify their rational algebras. Equality of discriminants
then gives equality of orders, so the shear is integral. Two
nonisomorphic nonmaximal orders can give the same pair
(\S\ref{s:integraltable}).

Let $R^\#$ be the dual of $R$ for the pairing $\lambda(uv)$.
The extra local data come from the action of $R$ on
$R^\#/R\simeq B^{-1}\Z^4/\Z^4$.
A \emph{label} $\mathcal R_p$ is
a commutative ring of self-adjoint endomorphisms of the $p$-part
of this group satisfying the conditions of \S\ref{s:labels}.
Compatibility requires
containment of the image of $R$ and the determinant congruence
\eqref{eq:labeldet}. For a maximal order the image is the unique
compatible label. For fixed $B$ there are finitely many tuples
$\mathcal L=(\mathcal R_p)_p$, just one if the group is cyclic.
A \emph{primitive} point of a lattice is one divisible by no prime
in the lattice.

\begin{mainthm}\label{thm:spinorpoints}
Given a nonsingular symmetric $4\times4$ integral matrix $B$ and
labels $\mathcal L$, there is a lattice $\Gamma_{\mathcal L}$ of
rank sixteen in the space of classes $[C]$ and a canonical
discriminant-preserving bijection between
\begin{itemize}
\item[\textup{(a)}] the integral points
$\sigma\in\Gamma_{\mathcal L}\cap\mathcal P_B(\Q)$, and
\item[\textup{(b)}] the isomorphism classes of sextic rings $R$
with a basis of $R/\Z$ modulo integral shears, having middle
form $B$ and compatible with $\mathcal L$.
\end{itemize}
In suitable coordinates on $\Gamma_{\mathcal L}$ the points in
\textup{(a)} are the solutions in $\Z^{16}$ of
\[
                       xz=\Pf(Y),\qquad Yz=0,
\]
where $x$ is a scalar, $Y$ is an alternating matrix of size five,
$z$ is a column of length five, and $\Pf(Y)$ is the column of
signed $4$ by $4$ Pfaffians of $Y$.

For a maximal order, each basis modulo shears with middle form $B$
gives a unique $\mathcal L$ and a primitive point of
$\Gamma_{\mathcal L}$. For fixed $B$ and $\mathcal L$, maximality
at $p$ for primitive points depends only on $\sigma\bmod p^2\Gamma_{\mathcal L}$.
\end{mainthm}

Thus we always count integral points on the same cone, the cone
of pure spinors. The labels specify the lattice. In its integral
spinor coordinates the discriminant $\Delta_B$ and the maximality
tests (Lemma~\ref{lem:pmaxlevel}) depend on $B$ and $\mathcal L$.
Primitivity alone does not imply maximality. Theorem~\ref{thm:spinorpoints}
also includes rings of discriminant zero, which enter in the cusp.

The five Pfaffians of the quintic parametrization reappear here.
Indeed, the line $[s:tY:0]$ through $[1:0:0]$ in a direction
$Y\ne0$ lies on the projective spinor variety precisely when
$\Pf(Y)=0$. Restricting these equations to a general $\PP^3$
of directions gives the five points of the quintic case.

We use Theorem~\ref{thm:spinorpoints} to count maximal orders with
a basis modulo shears. We then count their suborders by index.

\subsection{Counting the integral points}\label{s:countintro}

Put $H=X^{1/10}$. Dividing the five nonscalar basis vectors by
$H$ replaces $(B,\sigma)$ by $(b,s)=(B/H,\sigma/H)$ and divides
the discriminant by $X$. How many spinors do we expect for each
labelled form? Dilating $s$ by $H$ multiplies the cone measure by
$H^8$, while replacing $b$ by $Hb$ multiplies it by $H^{-8}$
(\S\ref{s:12}). Thus $d\mu_{Hb}(Hs)=d\mu_b(s)$. In a fixed compact
region with $b$ nonsingular the spinor average stays bounded.
All the growth comes from the ten entries of $B$, for which
$dB=H^{10}\,db$. An error of one per form could be as large as
the main term.

We first count maximal orders in $S_6$-fields with a basis
modulo integral shears. Prescribe sets $\Sigma_p$ of completions,
unrestricted outside finitely many primes. For a continuous
weight $F(b,s)\ge0$ of compact support where the algebra is
\'etale of a given signature and $b$ has signature $(2,2)$, the
total weight is
\[
          X\int F(b,s)\,db\,d\mu_b(s)\prod_p m_p(\Sigma_p)+o(X)
\]
by \eqref{eq:fieldidentity}. Here $m_p(\Sigma_p)$ is the local
volume \eqref{eq:pmax} for maximal orders with basis modulo shears.
The same formula holds for all primitive fields. Why does signature
$(2,2)$ suffice? On each real sextic \'etale algebra we can choose
$\lambda$ with $\lambda(1)=0$ so that $\lambda(uv)$ has signature
$(3,3)$. Splitting off the hyperbolic plane through $1$ leaves
signature $(2,2)$ on $W$ (\S\ref{s:basisaverage}).

\vspace{-.1in}
\paragraph{The main term by equidistribution.}
For each labelled form let $W_F$ be the sum of the weights over
\emph{all} primitive pure spinors in its lattice. If $W_F>D$,
multiply each weight by $D/W_F$. Only then impose maximality
and the prescribed local conditions at a finite set of primes.

Averaging over an $\SL_4(\Z)$-class of labelled forms gives
an integral over a closed orbit of
$\operatorname{SO}(2,2)^\circ$ in a product of two spaces of
lattices. The first records the change of basis of $B$, the
second the spinor lattice. Using Einsiedler, Margulis, and
Venkatesh~\cite{EMV}, we prove joint equidistribution for product
measure as the squareclass of $\det B$ leaves every finite set
(Theorem~\ref{thm:equid}). At fixed $D$ any finite set of
squareclasses contributes $o(X)$.

For fixed $D$ and fixed local tests we can therefore replace the
truncated count by its spinor average with total error $o(X)$.
As $H\to\infty$, a weighted Riemann sum over $B$ gives the factor
$H^{10}=X$ and the local densities (\S\ref{s:14}). We then let
$D\to\infty$. The mean value formula for primitive pure spinors
(Theorem~\ref{thm:mean}) evaluates the limiting integral. To remove
the cutoff in the field count we need a separate estimate.

\vspace{-.1in}
\paragraph{The cusp by geometry of numbers.}
A short spinor may give many points per form. Removing the
weights on bases also requires us to treat fields with very
unequal basis lengths. We bound this \emph{cusp} by comparing
two boxes in the same lattice and inducting on the discriminant.

Dividing the first four basis vectors by $\kappa>1$ and the last by
$\kappa^2$ fixes $B$, replaces $\sigma$ by $\sigma/\kappa$, and divides
the discriminant by $\kappa^{12}$. After reduction the norm ball is
comparable to a box in the sixteen integral coordinates. What
does it cost to shrink the box by $\kappa$? In the smaller box we
count all integral pure spinors, requiring a specified polynomial,
usually the discriminant, to be nonzero.

The nonzero coordinate of least width, called the \emph{pivot},
is unique by \S\ref{s:7}. Its position divides the cone minus
its vertex into sixteen cells. After a signed permutation of coordinates, a point of the
open cell has the form $(q,Y,\Pf(Y)/q)$ with pivot $q\ne0$.
Integrality requires $\Pf(Y)\equiv0\pmod{|q|}$. Modulo each prime
dividing $q$ these equations cut out the cone over
$\operatorname{Gr}(2,5)$, of codimension three. This suggests a
cost of $\kappa^{1+10-3}=\kappa^8$, also the scaling of the cone measure
$|q|^{-3}\,dq\,dY$ in \eqref{eq:coneform}.

In each cell draw a graph on five vertices, with an edge $ij$ for
each free $Y_{ij}$. Eliminating one row gives both a count of
solutions of the Pfaffian congruences and a real volume estimate.
At each step we delete a prescribed edge and interchange its
endpoints, passing to a cell in the closure with a wider pivot.
If some cell so reached, possibly the original one, has
pivot width at least $C_2\kappa$ for a sufficiently large constant
$C_2$ and the polynomial is nonzero somewhere on it, the comparison
costs $O(\kappa^8)$ in the open cell and $O(\kappa^7)$ elsewhere
(\S\ref{s:7}).

Where does the saving come from? For a primitive field $L$ with
$X/2<|\Disc(L)|\le X$, let $P_1\le\cdots\le P_5$ be the lengths,
up to bounded factors, of a reduced basis of $\OO_L/\Z$. First
take the hyperplane spanned by the first four vectors. When
comparison applies, Theorem~\ref{thm:5.5} accounts for the
multiplicity of bases and gives, apart from logarithms for
products of fields, the factor
\[
 \kappa^8\kappa^{-12}\prod_{j=1}^4\max(1,\kappa P_j/P_5)
           =\prod_{j=1}^4\max(\kappa^{-1},P_j/P_5).
\]
We save a factor of $\kappa$ if $\kappa\le P_5/P_1$. Two difficulties
remain. The five lengths may be comparable, and the smaller box
may contain no point of nonzero discriminant.

Both difficulties lead us to the lines on the projective spinor
variety through the field point. Using the fifteen secants of
$X_{\OO_L}$, we describe their directions by five quadrics in a single
lattice $\mathcal A\subset\bigwedge^2(L/\Q)$ independent of the
hyperplane (Proposition~\ref{prop:10.1}). Let $\ell(L)$ be the
least length of a nonzero element of $\mathcal A$ giving a line.
A short spinor gives a short direction (Lemma~\ref{lem:10.2}).
We therefore measure the cusp by
\[
       J(L)=\max\left\{\frac{P_5}{(P_1P_2P_3P_4)^{1/4}},
                              \frac{P_1}{\ell(L)}\right\}.
\]

For $J\le J(L)<2J$ with $J$ large, take $\kappa=J^{1/48}$.
We call a direction \emph{short} if its length is at most
$P_1/(K\kappa)^6$, for a sufficiently large fixed $K$. In the absence
of a short direction, $P_1/\ell(L)<(K\kappa)^6<J$. Thus the first
term in $J(L)$ dominates and $\kappa\le P_5/P_1$. We keep the original
hyperplane. Varying one free entry gives a line, so the lower
bound on the length of a direction bounds the width of the entry
relative to the pivot. This allows us to use the count of
quaternary forms in \S\ref{s:6} even for narrow pivots, with one
difficulty arising from a complete graph on four vertices.

Here the decic resolvent reappears. In \S\ref{s:7} we consider
a family of six-dimensional quadrics through the field point.
Which admit a hyperplane section on which the discriminant
vanishes identically? By
Proposition~\ref{prop:decicsections} they correspond precisely to
the partition points $[\bar e_I]=[\bar e_{I^c}]$ lying in our
chosen hyperplane. For a primitive field there are none. Thus
the discriminant does not vanish identically on the wider cell
of Proposition~\ref{cor:descendants}. Either we can compare there,
or its pivot has width $O(\kappa)$, precisely the bound needed in
the four-vertex case.

If there is a short direction, we put a \emph{shortest} vector
last and vary the hyperplane. For $\gg\prod_{j=2}^5(P_j/P_1)$
choices the line gives a point in the smaller box of trace rank
at least five (Proposition~\ref{prop:manyhyp}). We now compare
using a nonvanishing trace minor of size five. The open pivot
has bounded width, so even there the cost drops to $\kappa^7$.
In rank six the multiplicity of hyperplanes cancels the extra
multiplicity of bases, leaving $\kappa^7\kappa^{-8}=\kappa^{-1}$. Rank five
also occurs (Remark~\ref{rem:rankfive}). We count the resulting
rings with a double point in Proposition~\ref{prop:double}.

We obtain a linear upper bound, with only $O(XJ_0^{-1/50})$
primitive fields in the interval having $J(L)>J_0$
(Theorem~\ref{thm:linear} and Corollary~\ref{cor:tails}).
For every labelled form representing one of the remaining fields
in the support of $F$, Lemma~\ref{lem:10.2} with all five scales
equal to $H$ gives $W_F\ll_{F,J_0}1$. Thus we can remove the cutoff.

\vspace{-.1in}
\paragraph{The sieve and the count of orders.}
The field bound and Corollary~\ref{cor:allorders} give a weighted
bound $O_F(X/p^2)$ for orders $R$ in fields $L$ with $p\mid[\OO_L:R]$.
For the lower bound we require each of the unramified types
$(6)$, $(5,1)$, and $(2,1,1,1,1)$ to occur somewhere among a
growing set of auxiliary primes. This forces an $S_6$-field.
The upper bound allows products of fields. As the set grows the
two bounds give the same main term (\S\ref{s:sieve}).

Finally we give the bases of each field total weight tending to
one. The extra factors in $m_p(\Sigma_p)$ cancel, leaving
$\alpha_p$ at unrestricted primes (\S\ref{s:basisaverage}).
Any isomorphism between suborders extends to an automorphism of
$L$. Since an $S_6$-field has trivial automorphism group, distinct
suborders are nonisomorphic. The number of suborders of index
$m$ is the product of the local counts at $p\mid m$, and each
has discriminant $m^2\Disc(L)$. Corollary~\ref{cor:allorders}
bounds the tail, so we may sum the field asymptotics at $X/m^2$.
This replaces $\alpha_p$ by $\beta_p$ and proves
Theorem~\ref{main:orders}. For the towers in \S\ref{s:towers}
we must also take orbits under the global automorphism group
as in \eqref{eq:ordermultiplier}.

\vspace{-.1in}
\subsection{Organization}

In \S\ref{s:2} we recover $R$ from $Q_R$ and the primitive ring
from the six points, proving Theorem~\ref{thm:frames}. In affine
coordinates the decic resolvent map gives the middle form $B$ and
the tensor $C$. We identify the ten equations of associativity
with those of the spinor cone. In \S\ref{s:3} we construct the
integral lattices, give the local test for maximality, and prove
Theorem~\ref{thm:spinorpoints}. In \S\S\ref{s:4}--\ref{s:6} we
reduce the spinor lattice and bound the number of representations
of a given order and the number of quaternary forms $B$.

In \S\ref{s:7} we count points in the sixteen cells and compare
these counts with those in smaller boxes. Here we use the two
binary quartics and the ten partitions of the decic resolvent.
In \S\ref{s:10} the fifteen secants allow us to vary the hyperplane
while keeping a line direction fixed. In \S\ref{s:11} we count
rings with a double point, complete the induction, and bound the
contribution of the cusp.

We prove the mean value formula for pure spinors and compute the
local masses in \S\ref{s:12}. In \S\ref{s:13} we prove joint
equidistribution of the two lattices. Section~\ref{s:14} gives
the count in a bounded region with finitely many local conditions.
In \S\ref{s:15} we sieve for maximality, average over bases,
and deduce Theorems~\ref{main:density} and~\ref{main:orders}.
Finally, \S\ref{s:towers} treats all sextic fields and their
orders by signature.

\section{The multiplication table and the spinor cone}\label{s:2}

\subsection{The quadrics through the six points}\label{s:pfaffians}

We prove Theorem~\ref{thm:frames}. By \S\ref{s:paramintro} the
products $H_{ij}H_{kr}$ on disjoint pairs span $I_2(X_R)$
over a splitting field.
They cut out just the six reduced points. Indeed, on $h_i=1$
all the other edge coordinates vanish except $h_{i-1},h_{i+1}$,
whose sum is $-1$ and product zero. This gives $[\bar e_i]$
and $[\bar e_{i+1}]$.

For any six points $X$ in general position we claim that the
conditions $Q_m(x,y)=0$ for $[x]\in X$ and all $y$ cut out a
line in $V_{\overline\Q}=V_\Z\otimes\overline\Q$. Take the
points to be the five coordinate points $[v_i]$ and $[\sum v_i]$.
For any representative $v$ of a point of $X$ we have
$m(v,y)\in\langle v,y\rangle$ for $y$ independent of $v$.
Replacing $y$ by $y+v$ and varying $y$ gives $m(v,v)\in\langle v\rangle$.
Thus $m(v_i,\cdot)$ preserves every line modulo $v_i$ and hence
induces a scalar $f_i$ on that quotient. By symmetry, subtracting
\[
              m_f(x,y)=f(x)y+f(y)x,\qquad f(v_i)=f_i,
\]
leaves only $m(v_i,v_i)=d_i v_i$, without changing $Q_m$.
Applying the square condition to $\sum_i v_i$ shows that all
$d_i$ are equal. The value $1$ gives the split algebra above,
proving the claim. Thus the kernel of $m\mapsto Q_m$ consists
of the $m_f$, with $f$ integral for integral $m$ by inspection
of the mixed products. In particular $V_\Z$ has rank $75-5=70$.

Let $Q_m\in V_\Z$ be nonzero on this line, with $m$ integral.
Over $\overline\Q$ it gives the products modulo scalars in the
split algebra, by scaling the first five idempotents by the common
$d_i$ and adding $f(x)1$ to the lifts. In the original basis
write $\alpha_i\alpha_j=a_{ij}1+\sum_{r=1}^5 m_{ij}^r\alpha_r$.
Comparing coefficients of $\alpha_k$ in
$(\alpha_i\alpha_j)\alpha_k=\alpha_i(\alpha_j\alpha_k)$ gives,
for $k\ne i$,
\[
         a_{ij}=\sum_{r=1}^5
               (m_{jk}^r m_{ir}^k-m_{ij}^r m_{rk}^k).
\]
Thus the missing entries are unique and integral. Adding $m_f$
amounts to the unique corresponding change of lifts, proving
the bijection and the assertion on stabilizers. We may choose
$m$ linearly over $\Z$ by imposing $m_{ij}^j=0$ for $j=i+1$
cyclically modulo five, since adding $m_f$ changes this entry
by $f(\bar\alpha_i)$. Thus $\Tr(\alpha_i)$ and
$\Tr(\alpha_i\alpha_j)$ for $i,j>0$ are linear and quadratic,
respectively, in $Q_m$. The trace determinant is homogeneous
of degree ten, proving \textup{(a)}.

For Galois-invariant $X$ the line is rational. Its intersection
with $V_\Z$ has a primitive generator unique up to sign, the signs
being interchanged by $-I\in\GL_5(\Z)$. Multiplication by $c>0$
scales the last five basis vectors by $c$ and the discriminant by
$c^{10}$, proving \textup{(b)}.
The same argument recovers a ring of nonzero discriminant of any rank $n\ge4$ from its
$n$ points in general position and the content of $Q_R$ in the corresponding lattice of forms.
For a construction of the multiplication table over a field in
arbitrary degree by means of a minimal free resolution of the
points, see Fisher and Radi\v cevi\'c~\cite[Theorem~5.2]{FR}.
\qed

\subsection{The choice of a hyperplane}\label{s:affine}

For a sextic ring $R$, possibly of discriminant zero, fix a basis
of $R/\Z$. Let $\lambda:R\to\Z$ give the last coordinate and
identify $\Lambda=\ker\lambda/\Z$ with $\Z^4$ by the first four.
The pairing $g(u,v)=\lambda(uv)$ induces the middle form
\begin{equation}\label{eq:middleform}
         B(\bar u,\bar v)=\lambda(uv)\qquad (u,v\in\ker\lambda).
\end{equation}
Fix a lift $x_0$ of the last vector. Subtracting $\lambda(x_0u)1$
from a lift $u$ of a vector in $\Lambda$ gives its unique lift
orthogonal to $x_0$.
Thus $g$ splits as $B$ and the unimodular plane on $1,x_0$,
so $\det g=-\det B$. If $L=R\otimes\Q$ is \'etale, then in split
coordinates $\lambda(x)=\sum_jq_jx_j$ with $q_j=\lambda(e_j)$.
Hence $g$ is nonsingular precisely when the hyperplane misses
$X_R$, as it always does for a field by conjugacy.

\vspace{-.1in}
\paragraph{The decic resolvent.}
For $L$ \'etale and $B$ nonsingular put $W=\Lambda\otimes\Q$.
Consider the quadratic map from $L/\Q$ to $\Sym^2(W^*)/\Q B$
given by
\[
 \Psi_\lambda(\bar x)=\big[(\bar u,\bar v)\longmapsto
 \lambda(xu)\lambda(xv)-\lambda(x)\lambda(xuv)\big]
                   \qquad(u,v\in\ker\lambda).
\]
Adding scalars to $u,v$ has no effect, and adding $c$ to $x$
changes the form by $-c\lambda(x)B$. Since $e_j u=u^{(j)}e_j$,
the map vanishes at each $[\bar e_j]$. Already on $W$ the
squares $B(\bar x,\cdot)^2$ span $\Sym^2(W^*)$. Thus the nine
coordinates form a basis of $I_2(X_R)$, identifying $\Psi_\lambda$
with $\phi_{6,10}$ by a unique linear isomorphism on the target.
In particular the coordinate vector of $I\mid I^c$ maps to
$\tfrac12\Psi_\lambda(\bar e_I)$.

Write $\widetilde u$ for the orthogonal lift of $u\in W$ and
$a(u,v)$ for the scalar term of the product as in \S\ref{s:paramintro}.
Substituting $x=\widetilde w+t x_0$ gives \eqref{eq:homogeneousres},
since $\lambda(x_0\widetilde u\widetilde v)
=a(u,v)+\lambda(x_0^2)B(u,v)$. Over a splitting field put
$b_j=\overline{e_j/q_j-x_0}$. Then
\begin{equation}\label{eq:affinepoints}
 x_R^{(j)}=[b_j:1],\qquad B(b_j,u)=\widetilde u^{(j)} .
\end{equation}
Subtracting gives the secant identities
\begin{equation}\label{eq:secants}
 H_{ij}|_{W}=B(b_i-b_j,\cdot),\qquad
 B(b_i-b_j,b_k-b_r)=0\quad(i,j,k,r\ \text{distinct}).
\end{equation}
In fact, collecting the terms in $x_i x_j$ gives
\begin{equation}\label{eq:secantsquares}
 \Psi_\lambda(\bar x)=-\left[\sum_{i<j}q_iq_j x_ix_j
                     (H_{ij}|_W)^{\otimes2}\right].
\end{equation}
We shall meet the cubes of these same fifteen linear forms in
\S\ref{s:10}.

\begin{lemma}\label{lem:absolute}
A sextic field is primitive if and only if the fifteen secants
of its six points are conjugate. In this case the stabilizer of
each point contains a $5$-cycle.
\end{lemma}
\begin{proof}
A proper intermediate field gives an invariant partition into
pairs or into triples, so that secants joining points in the same
part cannot be conjugate to those joining different parts.
Conversely, if the secants are not conjugate, take a smallest
orbit of them as the edges of a graph on the six points.
By transitivity on the vertices this graph is regular of degree
one or two. It consists of three edges, two triangles, or a
hexagon. Its components in the first two cases and the pairs of
opposite vertices in the last give an invariant partition, hence
a proper intermediate field.

In the primitive case $15$ divides the group order, giving
a $5$-cycle whose fixed point we may prescribe by conjugation.
\end{proof}

\subsection{The equations of associativity}\label{s:integralpoints}

We now recover the multiplication table from $B$ and $C$,
assuming only that $B$ is nonsingular. Over a field $k$ of
characteristic zero put $W=k^4$. Let $V_B$ consist of the
bilinear maps $C:W\times W\to W$ for which
$T(u,v,w)=B(C(u,v),w)$ is fully symmetric. Write $C_u v=C(u,v)$
and use the twenty entries $T_{ijk}$, $i\le j\le k$, as coordinates.
For $b\in W$ put
\begin{equation}\label{eq:shear}
 \mathcal S_b(u,v)=B(b,u)v+B(b,v)u+B(u,v)b,\qquad
 \mathcal C_B=V_B/\mathcal S_W,\qquad \mathcal S_W=\{\mathcal S_b:b\in W\}.
\end{equation}
Since $\operatorname{tr}((\mathcal S_b)_u)=6B(b,u)$, the quotient
$\mathcal C_B$ has dimension sixteen. Write $[C]$ for the
image of $C$ in this quotient.

In the basis of \S\ref{s:affine} replace $x_0$ by
$h=x_0-\frac12\lambda(x_0^2)1$, so that $\lambda(h)=1$ and
$\lambda(h^2)=0$. The identity $g(ab,c)=g(a,bc)$ gives
\begin{equation}\label{eq:2.1}
\begin{aligned}
  uv&= B(Du,v)1+C_u v+B(u,v)h,\\
  hu&= B(q,u)1+Du,\qquad h^2=\psi 1+q,
\end{aligned}
\end{equation}
where $D$ is self-adjoint, $q\in W$, $\psi\in k$, and
$T(u,v,w)=B(C_u v,w)$ is symmetric in its three arguments.
In the \'etale case \eqref{eq:affinepoints} gives
$T=\sum_j\lambda(e_j) B(b_j,\cdot)^{\otimes3}$. Taking $x_0=h$ in
\S\ref{s:affine} gives $a(u,v)=B(Du,v)$, so the constant
terms of the nine quadrics determine $D$ modulo scalars.
Conversely, \eqref{eq:2.1} has invariant pairing for any
such $C,D,q,\psi$, even before imposing associativity.

The middle component of $(uv)w=(wv)u$ gives
\begin{equation}\label{eq:2.2}
 B(Du,v)w+B(u,v)Dw+C_{C_u v}w
    =B(Dw,v)u+B(w,v)Du+C_{C_w v}u .
\end{equation}
This one component suffices.

\begin{proposition}\label{prop:2.1}
A tensor $C\in V_B$ occurs in the multiplication table
\eqref{eq:2.1} of a sextic $k$-algebra if and only if
\eqref{eq:2.2} holds for some self-adjoint $D$. In this case
$D,q,\psi$ are given by
\begin{equation}\label{eq:recovery}
\begin{aligned}
 G_C(u,v)&=\operatorname{tr}(C_u C_v)-\operatorname{tr}(C_{C_u v}),\\
 D&=\tfrac12 B^{-1}G_C-\tfrac1{12}\operatorname{tr}(B^{-1}G_C)I,\\
 B(q,v)&=\tfrac13\operatorname{tr}(w\mapsto C_vDw-C_wDv),\\
 \psi&=\tfrac14\operatorname{tr}(D^2-C_q).
\end{aligned}
\end{equation}
The condition on $[C]$ is given by ten quadrics in $\mathcal C_B$.
Their common zero locus $\mathcal P_B$ parametrizes sextic
$k$-algebras $L$ with a basis of $L/k$ modulo shears having
middle form $B$, up to isomorphism.
\end{proposition}

\begin{proof}
Taking the trace in $w$ in \eqref{eq:2.2} gives
\begin{equation}\label{eq:2.3}
 G_C(u,v)=2B(Du,v)+\operatorname{tr}(D)B(u,v),\qquad
 \operatorname{tr}D=\tfrac16\operatorname{tr}(B^{-1}G_C).
\end{equation}
This gives the asserted formula for $D$. Comparing $h(uv)$ with
$u(hv)$ gives
\begin{equation}\label{eq:2.4}
\begin{aligned}
 B(u,v)q &= C_uDv-DC_u v+B(q,v)u,\\
 \psi B(u,v)&=B(D^2u,v)-B(q,C_u v).
\end{aligned}
\end{equation}
Antisymmetrizing the first equation in $u,v$ and taking the
trace in $v$ gives the formula for $q$. Contracting the second
with $B^{-1}$ gives the formula for $\psi$.

Conversely, suppose \eqref{eq:2.2} holds and define $D,q,\psi$
by \eqref{eq:recovery}. For $u\in W$ let $L_u$ denote multiplication
by $u$ in \eqref{eq:2.1}. We claim that the $L_u$ commute.
Indeed, $[L_u,L_v]$ is skew-adjoint, kills $1$, and has zero
middle block by \eqref{eq:2.2}. It therefore sends $h$ to
\[
 p(u,v)=C_uDv-C_vDu+B(q,v)u-B(q,u)v
\]
and $w\in W$ to $-B(p(u,v),w)1$. By the choice of $q$, the map
$v\mapsto p(u,v)$ has trace zero. The middle block of the Jacobi
identity for $L_u,L_v,L_w$, with one index raised by $B^{-1}$, gives
\[
 u\odot p(v,w)+v\odot p(w,u)+w\odot p(u,v)=0,
 \qquad u\odot b=u\otimes b+b\otimes u .
\]
Contracting $u$ with the first tensor factor gives
$(5-1-1)p(v,w)=0$, proving the claim.

Evaluation at $1$ identifies the commutative algebra generated
by $I$ and the $L_u$ with $k\oplus W\oplus kh$. Indeed the image
contains $1$, $W$, and $L_uL_v1$ for $B(u,v)\ne0$, while an
operator killing $1$ kills every vector $A1$ by commutativity.
The resulting multiplication has invariant pairing, since the
operators are self-adjoint. It agrees with \eqref{eq:2.1} on
products involving $1$ or $W$, and hence also on $h^2$ by the
necessity of the formula for $\psi$.

Changing the isotropic last vector and lifting orthogonally gives
\begin{equation}\label{eq:2.5}
\begin{aligned}
 h'&=h+b-\tfrac12 B(b,b)1,\qquad u'=u-B(b,u)1,\\
 C'&=C-\mathcal S_b,\qquad
 D'=D+C_b-b\otimes B(b,\cdot)-\tfrac12 B(b,b)I .
\end{aligned}
\end{equation}
These equalities follow by multiplication, even before associativity
is imposed. They prove the assertion about isomorphism classes.

Finally, put
\begin{equation}\label{eq:2.6}
 \Phi(u,v;w,r)=B(Du,v)B(w,r)+B(u,v)B(Dw,r)+B(C_u v,C_w r).
\end{equation}
Equation \eqref{eq:2.2} says that $\Phi=g(uv,wr)$ is fully symmetric.
Differences between pairings vanish with one input $1$ by
invariance, hence are unchanged by \eqref{eq:2.5}. Full symmetry imposes
$\dim\Sym^2(\Sym^2 W^*)-\dim\Sym^4 W^*=55-35=20$ conditions
on a tensor symmetric in the two pairs and under their interchange.
By \eqref{eq:2.3} the contribution of $D$ to these conditions
is injective. Eliminating its ten entries thus leaves ten
quadrics in $[C]$.
\end{proof}

Denote by $\Delta=\Delta_B([C])$ the determinant of the trace
pairing in the basis consisting of $1$, the chosen basis of $W$,
and $h$. It is independent of the lifts by \eqref{eq:2.5}, and is
nonzero precisely for \'etale algebras. Replacing $\lambda$ by $s\lambda$,
the basis of $W$ by the columns of $U$, and $h$ by $h/s$ gives
\begin{equation}\label{eq:2.7}
\begin{aligned}
 B'&=sU^tBU,\qquad C'(u,v)=U^{-1}C(Uu,Uv),\\
 D'&=s^{-1}U^{-1}DU,\qquad q'=s^{-2}U^{-1}q,\qquad\psi'=s^{-2}\psi .
\end{aligned}
\end{equation}
The discriminant is thus multiplied by $s^{-2}(\det U)^2$. Taking
$U=aI$ and $s=a^{-2}$ fixes $B$, replaces $C$ by $aC$, and scales
the basis with weights $0,1,1,1,1,2$. Hence for any linear section
$[C]\mapsto C$, each trace minor is homogeneous on $\mathcal P_B$
of degree the sum of its row and column weights. In particular,
$\Delta_B$ is homogeneous of degree twelve.

\subsection{The integral multiplication table}\label{s:integraltable}

Let $\oo$ be a principal ideal domain with fraction field $k$ of
characteristic zero, and put $\Lambda=\oo^4$. Let $B$ be integral
and nonsingular over $k$. To pass from $k$ to $\oo$ we must allow
for the fact that $h$ need not be integral, even for a maximal
order.

\begin{proposition}\label{prop:integraltable}
There is a canonical bijection between isomorphism classes of
sextic rings $R$ over $\oo$ with a basis of $R/\oo$ having middle
form $B$, and tensors $C\in V_B$ satisfying \eqref{eq:2.2} and
\begin{align}
 &C(\Lambda,\Lambda)\subset\Lambda,\label{eq:intC}\\
 &D_0\in\End_\oo(\Lambda),\quad 2\tau\in \oo,\quad
      q\in\Lambda,\quad \psi-\tau^2\in \oo,\label{eq:2.9}
\end{align}
where $\tau=D_{11}$ and $D_0=D-\tau I$. Shears of the basis
correspond to translations $C\mapsto C-\mathcal S_b$ for $b\in\Lambda$.
\end{proposition}

\begin{proof}
In \eqref{eq:2.1} put $x_0=h+\tau1$, initially with $\tau\in k$
arbitrary. The products become
\begin{equation}\label{eq:2.8}
\begin{aligned}
 uv&=B(D_0u,v)1+C_u v+B(u,v)x_0,\\
 x_0u&=B(q,u)1+(D_0+2\tau I)u,\\
 x_0^2&=(\psi-\tau^2)1+q+2\tau x_0 .
\end{aligned}
\end{equation}
The last product requires $2\tau,q,\psi-\tau^2$ to be integral.
The second then requires $D_0$ to be integral, and the first
requires just the integrality of $C$. In particular $\tau\equiv D_{11}$
modulo $\oo$. Adding a scalar in $\oo$ to $x_0$ leaves the ring and
the basis modulo scalars unchanged. Thus we may take $\tau=D_{11}$.

Conversely, given $R$ and a basis of $R/\oo$, lift the first four
vectors orthogonally to a lift $x_0$ of the last. This gives
\eqref{eq:2.8} with $\tau=\tfrac12\lambda(x_0^2)$ by
Proposition~\ref{prop:2.1}. The resulting $C$ is independent of
the lift of the last vector. This proves that the two constructions
are inverse. The assertion on shears follows from \eqref{eq:2.5}.
\end{proof}

In particular, an automorphism preserving a basis modulo shears
is trivial. Indeed $\mathcal S_b=0$ implies $b=0$, so \eqref{eq:2.5}
fixes $h$ and the four orthogonal lifts.

\vspace{-.1in}
\paragraph{Integral and rational shears.}
Suppose that two rings over $\Z$ give the same pair $(B,[C])$.
By Proposition~\ref{prop:2.1} we may identify their rational
algebras so that the bases modulo scalars differ by a rational
shear. In particular the rings have the same discriminant.
If either is maximal, the other is contained in it and hence
is equal to it. The shear is therefore integral. The same argument
applies over $\Z_p$.

For nonmaximal orders this conclusion can fail. Take a basis
$1,u_1,\ldots,u_4,h$ of an order $\OO$ in an $S_6$-field. For
any prime $p$ the two lattices
\[
       R_i=\Z+p^3\OO+\Z p^2(h+i u_1),\qquad i=0,1,
\]
are rings, since products of their nonscalar generators lie
in $p^4\OO$. They are distinct modulo $p^3\OO$, hence
nonisomorphic since the field has trivial automorphism group.
Yet their bases $p^3u_1,\ldots,p^3u_4,
p^2(h+i u_1)$ modulo scalars differ by a rational shear.

\subsection{The discriminant module of the middle form}\label{s:discmod}
We return to $\oo$. Write $\Lambda^\#=B^{-1}\Lambda^*$, $M=\Lambda^\#/\Lambda$,
and let $R^\#$ be the dual of $R$ with respect to $\lambda(ab)$.
By invariance, $R^\#$ is an $R$-module. Since the plane on $1,x_0$
is unimodular, we obtain from \eqref{eq:2.8}
\begin{equation}\label{eq:2.10}
 R^\#/R\simeq M,\qquad u\ \text{acts by }C_u,\qquad
 x_0\ \text{acts by }D_0+2\tau I .
\end{equation}
The identification is independent of the lifts, since the change of
a vector $v\in\Lambda^\#$ is $-B(b,v)1\in \oo$.

\begin{lemma}\label{lem:2.3}
Over a discrete valuation ring $\oo$, if $B$ has rank at least three
modulo the maximal ideal, every integral $C\in V_B$ satisfying \eqref{eq:2.2} also satisfies
\eqref{eq:2.9} for $\tau=D_{11}$.
\end{lemma}
\begin{proof}
Any two integral self-adjoint operators $U,V$ preserve $\Lambda^\#$
and commute on $M$, which is cyclic by Smith reduction. Thus $[U,V]B^{-1}$ is
integral. Apply this first to $C_u,C_w$ for $u,w\in\Lambda$.
By \eqref{eq:2.2},
\[
 [C_u,C_w]B^{-1}=DA+AD^t,\qquad A=wu^t-uw^t .
\]
Taking distinct basis vectors gives integrality of every
off-diagonal entry of $D$ and every sum of two distinct diagonal
entries, hence of $D_0$ and $2\tau$. Now \eqref{eq:2.4} gives
$qu^t-uq^t=[C_u,D_0]B^{-1}$ integral, so $q\in\Lambda$. Finally
$(\psi-\tau^2)I=D_0^2+2\tau D_0-C_q$ is integral.
\end{proof}

\subsection{The spinor cone}
To identify the quadrics of Proposition~\ref{prop:2.1}, let
$F$ be a five-dimensional $k$-space with basis $f_1,\ldots,f_5$,
$E=F^*$ with dual basis $v_1,\ldots,v_5$, and
$\eta=f_1\wedge\cdots\wedge f_5$. On $\bigwedge F$ the Clifford
operator $c(v+\xi)=\iota_v+\xi\wedge$ for $v\in E$, $\xi\in F$,
satisfies $c(a)^2=Q(a)I$, where $Q(v+\xi)=\xi(v)$. The cone
$\mathcal P$ of \emph{pure spinors} in
$\mathbb S=\bigwedge^{\rm even}F$ consists of zero and the
vectors whose annihilator in $E\oplus F$ has dimension five,
the largest possible since it is totally isotropic. Write
\[
 \sigma=x+Y+\alpha,\qquad Y=\sum_{i<j}Y_{ij}f_i\wedge f_j,\qquad
 \alpha=\iota_z\eta\quad(z\in E).
\]
Also write $Y$ for the alternating matrix with upper entries $Y_{ij}$,
and $F_\oo,\mathbb S_\oo$ for the corresponding based modules over $\oo$.

Two families of maps preserving purity are
\begin{equation}\label{eq:2.11}
 W_\beta=\exp(\beta\wedge),\qquad C_\gamma=\exp(\iota_\gamma),
 \quad \beta\in\bigwedge^2 F,\quad\gamma\in\bigwedge^2 E,
\end{equation}
where $\iota_{v\wedge w}=\iota_w\iota_v$.
Indeed both normalize the space of Clifford multiplications by
$[c(a)c(b),c(u)]=\langle b,u\rangle c(a)-\langle a,u\rangle c(b)$,
where the brackets on the right denote the polar form of $Q$.
The commuting square-zero summands of each exponent give a
factorization into maps $1+t(f_i\wedge f_j)\wedge$ or
$1+t\iota_{v_j}\iota_{v_i}$. Thus integral parameters give integral
maps with integral inverses. The involution $c(v_i+f_i)$ also
normalizes the Clifford multiplications. Up to signs it toggles
membership of $i$ in each exterior monomial. An even number of
toggles preserves $\mathbb S$. Finally, scalar maps and
\begin{equation}\label{eq:2.12}
   D(c,A)=\diag\big(1,c\textstyle\bigwedge^2 A,
                           c^2\textstyle\bigwedge^4 A\big),
      \qquad c\in k^\times,\quad A\in\GL(F),
\end{equation}
preserve $\mathcal P$, as one sees by taking the exterior action of
$\sqrt c\,A$ over a field extension.

\begin{lemma}\label{lem:2.4}
The cone $\mathcal P$ is geometrically irreducible of dimension
eleven. Its equations are
\begin{equation}\label{eq:2.13}
    xz_i=(-1)^{i-1}\Pf(Y_{\widehat i})\quad(1\le i\le5),
           \qquad Yz=0 ,
\end{equation}
where the hat deletes a row and column. Its dense open subset
$x\ne0$ consists of the spinors $x\exp(Y/x)$.
\end{lemma}
\begin{proof}
For $x\ne0$ apply $W_{-Y/x}$ to obtain $x+\alpha-Y\wedge Y/(2x)$.
Its annihilator lies in $E$ and equals $E$ precisely when the
four-form vanishes. This gives the five Pfaffian equations, and
$Yz=0$ follows by contracting $Y\wedge Y\wedge Y=0$.

The scalar coordinate of $C_\gamma\sigma$, as a polynomial
in the $\gamma_{ij}$, has among its coefficients every coordinate
of $\sigma$ up to sign. Thus for $\sigma\ne0$ it is generically
nonzero. Varying $\gamma$ shows that the chart
$\mathbb G_m\times\mathbb A^{10}$ is dense in the pure cone,
so the equations hold throughout and the cone is geometrically
irreducible.

In characteristic zero the ten equations span all quadratic relations.
Index coordinates by even subsets of the five letters. In a
relation, a product of coordinates differing in zero or two
letters has coefficient zero, since the corresponding basis
vectors span a pure space by toggling one index set to
$\varnothing$. The remaining pairs differ in four letters.
They have ten distinct weights under the diagonal torus of
$\GL(F)$, according to the remaining letter and whether it occurs
in both sets or neither. These weight spaces are precisely the
ten supports in \eqref{eq:2.13}. Each weight separately gives
a relation. By toggling, it suffices to consider a support
containing $xz_i$. Substitution of $x=1$ and $z=\Pf(Y)$ shows
the relation there is unique up to scale. Thus even toggles
permute the ten equations up to sign. Conversely, any nonzero
solution can therefore be toggled into the chart $x\ne0$, where
we proved purity. The signed permutations preserve the equations
over $\Z$, so a unit coordinate gives such a chart even modulo $2$.
\end{proof}

\subsection{A system of coordinates for the parametrization}
We shall need a second set of coordinates on the cone. Let $H$
be a four-dimensional space with ordered basis of exterior product
$\omega_H$, and set $\star(m\wedge n)=\iota_n\iota_m\omega_H$.
In the coordinates $h,u\in H$ and $m,n\in H^*$ the equations are
\begin{equation}\label{eq:3.10}
  h\wedge u=\star(m\wedge n),\qquad
  m(h)=n(h)=m(u)=n(u)=0 .
\end{equation}
Here the vector $h$ is unrelated to the last basis vector of $L$.
To see that this is just
\eqref{eq:2.13} up to a signed permutation, write
$h=(x,A)$, $u=(y,D)$, $m=(d,-b)$, $n=(c,-a)$, with $A,D,a,b$
columns of length three, identifying rows with columns by transpose.
Put $[A]_{12}=A_3$, $[A]_{23}=A_1$, $[A]_{31}=A_2$ in a
three-by-three alternating matrix. Take
\[
  Y=\begin{pmatrix}
  [A]&-a&-b\\ a^t&0&y\\ b^t&-y&0
  \end{pmatrix},\qquad z=(D^t,d,-c)^t .
\]
The five Pfaffian equations give $xD=yA-a\times b$,
$xd=A^tb$, $xc=A^ta$. The equations $Yz=0$ give
$A\times D=cb-da$, $a^tD=cy$, $b^tD=dy$, as required.
In particular these coordinates give the same integral lattice.

\begin{proposition}\label{prop:2.5}
There is a linear isomorphism over $k$ from
$(\mathcal C_B,\mathcal P_B)$ to $(\mathbb S,\mathcal P)$
carrying the ten quadrics of Proposition~\ref{prop:2.1} to the
span of \eqref{eq:2.13}.
\end{proposition}
\begin{proof}
Choose an orthogonal basis $p_1,\ldots,p_4$ of $W$ and distinct
$\rho_1,\ldots,\rho_4\in k$. Put $B_i=B(p_i,p_i)$ and
$T_{ijk}=T(p_i,p_j,p_k)$. Take $H$ with coordinate vectors $p_i$
but with ordered basis $\sum_i\rho_i^j p_i$ for $0\le j\le3$.
Thus $\omega_H=V p_1\wedge\cdots\wedge p_4$ where
$V=\prod_{i<j}(\rho_j-\rho_i)$. Subscripts on vectors and covectors
denote coefficients and values, respectively, in the $p_i$ basis.
For distinct $i,j,k,r$, put
\begin{equation}\label{eq:3.11}
\begin{aligned}
 d_{ij}&=\frac{T_{iij}}{B_i B_j},\qquad h_i^0=\frac{T_{iii}}{B_i},
 \qquad h_i=h_i^0-B_i\sum_{j\ne i}d_{ji},\\
 u_r&=\frac{T_{ijk}}{B_i B_j B_k},\qquad
 z_{ij}=\rho_i\rho_j+\rho_k\rho_r=z_{kr}.
\end{aligned}
\end{equation}
For fixed $j$ interpolate
\begin{equation}\label{eq:3.12}
           d_{ij}=g_j+n_j z_{ij}+m_j z_{ij}^2\qquad(i\ne j).
\end{equation}
The three interpolation arguments are distinct since their
differences are products of root differences. Addition of $\mathcal S_b$
increases $d_{ij}$ by $b_j$ and $h_i^0$ by $3B_i b_i$. Thus
$h,m,n,u$ descend to the quotient and give linear coordinates there,
since specifying the four $g_j$ as well permits recovery of all
twenty entries.

To impose full symmetry on \eqref{eq:2.6}, write $C_{ij}=C(p_i,p_j)$
and $\Phi(i,j;k,r)=\Phi(p_i,p_j;p_k,p_r)$. First, with four
distinct indices, we have
\[
 \frac{\Phi(i,j;k,r)}{B_iB_jB_kB_r}
    =\sum_a g_a u_a+z n(u)+z^2m(u),\qquad z=z_{ij}.
\]
Equality for the three partitions into pairs gives precisely
$m(u)=n(u)=0$.

Next the comparison with $i$ repeated twice gives
\[
 E(i,j,k):=\frac{B(C_{ii},C_{jk})-B(C_{ij},C_{ik})}{B_iB_jB_k}
             =-\frac{B(Dp_j,p_k)}{B_jB_k}.
\]
This determines the off-diagonal entries of $D$ provided
$E(i,j,k)=E(r,j,k)$. Put
$Q(i,j,k)=(d_{ij}-d_{kj})(d_{ik}-d_{jk})$. Expanding in the
orthogonal basis gives
\[
\begin{aligned}
 E(i,j,k)={}&h_i u_r-Q(i,j,k)+d_{jk}d_{kj}\\
            &+B_i d_{ri}u_r+B_r d_{ir}u_i-B_iB_r u_j u_k .
\end{aligned}
\]
Only the first two terms change on interchanging $i,r$. Hence, writing
$z_1=z_{ij}$, $z_2=z_{ik}$, $z_3=z_{ir}$, we require
\[
\begin{aligned}
 h_i u_r-h_r u_i
 &=Q(i,j,k)-Q(r,j,k)\\
 &=(z_1-z_3)(z_2-z_3)(z_2-z_1)(n_jm_k-m_jn_k)\\
 &=\operatorname{sgn}(i,j,k,r)V(m_jn_k-n_jm_k),
\end{aligned}
\]
by \eqref{eq:3.12} and factorization of the three differences.
These are the six coordinates of $h\wedge u=\star(m\wedge n)$.

Finally put
\[
 A_{ij}=\frac{B(C_{ii},C_{jj})-B(C_{ij},C_{ij})}{B_iB_j}.
\]
The six equations $D_{ii}+D_{jj}=-A_{ij}$ on the diagonal entries
of $D$ are soluble precisely when the three sums $A_{ij}+A_{kr}$
agree. But, for $z=z_{ij}$,
\[
\begin{aligned}
 A_{ij}+A_{kr}
  &=\sum_a g_a h_a+z n(h)+z^2m(h)\\
  &\quad+\sum_a B_a\!\sum_{\substack{b<c\\b,c\ne a}}d_{ba}d_{ca}
               -\sum_a\Big(\prod_{b\ne a} B_b\Big)u_a^2.
\end{aligned}
\]
Thus the last two conditions are $m(h)=n(h)=0$. This accounts for
all comparisons and proves the proposition.
\end{proof}

The formulas \eqref{eq:3.11}--\eqref{eq:3.12} commute with simultaneous
permutations of the $p_i$ and $\rho_i$. Thus we may also take the
$p_i$ to be the idempotents of a separable quartic algebra with
generator having conjugates $\rho_i$, whenever these idempotents
are orthogonal for $B$. In this case the four sets of coordinates
are given over the ground field in the power basis and its dual.

\subsection{Changes of coordinates}
We call an isomorphism as in Proposition~\ref{prop:2.5} a
\emph{spinor chart}.

\begin{proposition}\label{prop:2.7}
The group of linear automorphisms of $(\mathbb S,\mathcal P)$
is generated by scalars and the maps \eqref{eq:2.11} and
\eqref{eq:2.12}. The stabilizer of the scalar line consists of
the maps
\begin{equation}\label{eq:2.23}
        \mu D(c,A)C_\gamma,\qquad
        \mu\in k^\times,\quad \gamma\in\bigwedge^2 E .
\end{equation}
\end{proposition}
\begin{proof}
Let $g$ be such an automorphism. As in Lemma~\ref{lem:2.4}, some
$C_\gamma$ makes the scalar component of $g1$ nonzero. An exterior
exponential and a scalar then carry the resulting vector to $1$.
If $g$ already fixes the scalar line only the scalar is needed.
We may thus assume $g1=1$.

Since $g$ preserves the tangent space $z=0$ we have
\[
 g(x,Y,z)=(x+\lambda(Y)+\nu(z),\,T(Y)+Jz,\,Kz).
\]
By Lemma~\ref{lem:2.4} the quadratic relations with zero differential at
$1$ are spanned by the five entries of $Yz$. Hence
$T(Y)Kz=L(Yz)$ and $(Jz)Kz=0$ for some invertible $L$.
Thus $K^tLY=K^tT(Y)K$ is alternating for every alternating $Y$.
Taking the elementary pairs gives $K^tL=cI$, whence
$T=c\bigwedge^2 K^{-t}$. The other five relations give
$\Pf(T(Y))=K\Pf(Y)$ by comparison of the $xz$ and $Y^2$ terms.
Since the Pfaffians span the four-form space as $Y$ varies,
the diagonal blocks give exactly $D(c,K^{-t})$.

Remove this diagonal map and clear $\lambda$ by a contraction
exponential. Retaining the letters $J,\nu$ for the remaining
blocks, we have $(Jz)z=0$, and comparison
of the mixed $Y,z$ terms in the Pfaffian equations gives
$Y\wedge Jz=0$ whenever $Yz=0$. For $z\ne0$ these $Y$ fill
$\bigwedge^2\ker z$, which contains $Jz$ and has perfect wedge
pairing. Thus $J=0$, and the $z^2$ terms give $\nu=0$.
\end{proof}

\begin{lemma}\label{lem:2.8}
For $\oo=\Z$ or a discrete valuation ring with fraction field of
characteristic zero, the integral linear automorphisms of the cone
act transitively on primitive pure vectors of $\mathbb S_\oo$.
\end{lemma}
\begin{proof}
Over a discrete valuation ring toggle a unit coordinate into $x$.
Then $W_{-Y/x}$ followed by a unit scalar sends the vector to $1$.
Over $\Z$ move any nonzero coordinate into $x$ and use $W_\beta$
with integral $\beta$ to reduce all $Y_{ij}$ modulo $x$ to absolute
value at most $|x|/2$. If any is nonzero, toggle it into $x$ and
repeat with smaller $|x|$. Otherwise $z=0$ by \eqref{eq:2.13} and
primitivity gives $x=\pm1$.
\end{proof}

\subsection{Integral coordinates at all primes}
A lattice is \emph{standard in a spinor chart} if a chart over the
fraction field takes it to $\mathbb S_\oo$.

\begin{lemma}\label{lem:2.10}
Let $\oo=\Z_p$, $k=\Q_p$, and let $\oo'$ be the ring of integers of a
finite unramified extension $k'/k$ with group $\Sigma$. For a
$k$-space $V$, a $\Sigma$-stable lattice $\Lambda'$ in $V_{k'}$ is
the extension of $\Lambda=\Lambda'\cap V$. If $V=\mathbb S$ and
$\Lambda'$ is standard in a spinor chart over $k'$, then $\Lambda$
is standard in a spinor chart over $k$.
\end{lemma}
\begin{proof}
Since $k'/k$ is unramified, an $\oo$-basis $b_i$ of $\oo'$ and
its trace dual $b_i^*$ are both integral. For $v\in\Lambda'$ we have
\[
          v=\sum_i b_i\Tr_{k'/k}(b_i^*v),
              \qquad \Tr_{k'/k}(b_i^*v)\in\Lambda .
\]
Taking $b_1=1$, we have $\Tr_{k'/k}(b_1^*)=1$. Hence if
$a\in k'$ and all $\sigma a-a\in \oo'$, then
$a\equiv\Tr_{k'/k}(b_1^*a)\pmod {\oo'}$.

For the second assertion, scale a generator of $\Lambda\cap k1$ to $1$.
It remains primitive in $\Lambda'$ by the first assertion. Write
$\Lambda'=g'\mathbb S_{\oo'}$. By Lemma~\ref{lem:2.8} applied to
$(g')^{-1}1$ we may change $g'$ on the right so that $g'1=1$.
By \eqref{eq:2.23}, $g'=D(c,A)C_\gamma$. Intersecting with the
tangent space at $1$ and projecting modulo the scalar line gives the
stable lattice $c\bigwedge^2(AF_{\oo'})$. Since each $\sigma c/c$ is
a unit, $\bigwedge^2(AF_{\oo'})$ is stable. Two full lattices of rank
five with the same exterior square coincide, since their relative
elementary divisor exponents satisfy $a_i+a_j=0$ for all $i<j$.
Thus $AF_{\oo'}$ descends and equals $A_0F_{\oo'}$ for some $A_0$ over $k$.

Put $c_0=p^{v_p(c)}$. The map $D(c_0,A_0)^{-1}D(c,A)$ preserves the
exterior lattice and normalizes the contraction exponentials, by
functoriality of contraction. Moving it to the right gives
\[
        D(c_0,A_0)^{-1}\Lambda'=C_{\gamma'}\mathbb S_{\oo'} .
\]
Since $C_\gamma C_\delta=C_{\gamma+\delta}$ and $C_\gamma$ preserves
the exterior lattice exactly when $\gamma$ is integral, as one sees
on bivectors, all $\sigma\gamma'-\gamma'$ are integral. We may thus
replace $\gamma'$ by $\gamma_0$ over $k$ in the same integral coset.
This gives the desired chart, on undoing the initial scaling.
\end{proof}

\begin{proposition}\label{prop:2.11}
For rational $B$, let $\Gamma_p\subset\mathcal C_B(\Q_p)$ be
standard in local spinor charts and equal to a fixed rational
lattice extended to $\Z_p$ almost everywhere. Then one rational
chart takes every $\Gamma_p$ to $\mathbb S_{\Z_p}$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:2.5} choose a rational chart, in
which the lattices are standard almost everywhere. Multiplying
the chart by a product of prime powers we may assume that
$1$ generates the intersection of each lattice with $\Q_p1$.
As in Lemma~\ref{lem:2.10}, each lattice now has the form
$D(c_p,A_p)C_{\gamma_p}\mathbb S_{\Z_p}$, with trivial data
almost everywhere. Put $c=\prod_p p^{v_p(c_p)}$ and choose
a basis matrix $A$ for the lattice in $F$ with completions
$A_pF_{\Z_p}$. Such a lattice exists by the Chinese remainder theorem.
Applying $D(c,A)^{-1}$ leaves lattices
$C_{\delta_p}\mathbb S_{\Z_p}$ as in that lemma.
Choose $\delta\in\bigwedge^2 E$ congruent to $\delta_p$ modulo
$\bigwedge^2(F_{\Z_p}^*)$ at every prime, again by the Chinese
remainder theorem. Applying $C_{-\delta}$ completes the proof.
\end{proof}

\section{The integral spinor parametrization}\label{s:3}

To recover an integral shear class we specify an algebra acting
on the $p$-part of $R^\#/R$ at each $p$.

\subsection{The local data}\label{s:labels}

Let $\oo=\Z_p$, $k=\Q_p$, $\Lambda=\oo^4$, and let $B$ be a nonsingular
integral symmetric matrix of size four. Recall the perfect pairing
$\langle\bar v,\bar w\rangle=B(v,w)\bmod \oo$ on $M=\Lambda^\#/\Lambda$.

\begin{definition}
A \emph{label} for $B$ at $p$ is a commutative unital
subalgebra $\mathcal R$ of $\End_\oo(M)$ consisting of self-adjoint
endomorphisms, such that $M\simeq\mathcal R$ as an $\mathcal R$-module
and $\mathcal R$ becomes monogenic over a finite unramified extension
of $\oo$. If $M=0$ we allow just the zero algebra.
\end{definition}

Thus $|\mathcal R|=|M|$. For cyclic $M$ the scalars give the
unique label. Given a sextic ring $R$ over $\oo$ with a basis of
$R/\oo$ of middle form $B$, identify $M$ with $R^\#/R$ by
\eqref{eq:2.10}, independently of integral shears.

\begin{definition}
A label $\mathcal R$ is \emph{compatible} with $R$ in the given
basis if it contains the image of $R$ in $\End_\oo(M)$ and the
following congruence holds. For any
$r_1,r_2,r_3\in\mathcal R$ and $x_1,x_2,x_3\in M$, lift $r_i x_j$
to $u_{ij}\in R^\#$. We require
\begin{equation}\label{eq:labeldet}
                          \lambda(\det(u_{ij}))\in \oo ,
\end{equation}
where the determinant is taken in $R\otimes_\oo k$.
\end{definition}

The obstruction modulo $\oo$ is independent of lifts. Changing
one entry by $s\in R$ changes it up to sign by
\[
 \langle s r_i x_j,r_{i'} x_{j'}\rangle-
 \langle s r_i x_{j'},r_{i'} x_j\rangle=0 ,
\]
since the operators commute and are self-adjoint. If the image
of $R$ is a label, it is the unique compatible one by cardinality.
Indeed lifting the $r_i,x_j$ to $s_i\in R,v_j\in R^\#$ and taking
$u_{ij}=s_iv_j$ makes the determinant zero.

Over $\Z$ we require compatibility at every prime with a tuple
$\mathcal L=(\mathcal R_p)_p$. There is a choice only where $B$
has rank at most two modulo $p$. We shall obtain the lattice of
Theorem~\ref{thm:spinorpoints} with equations
\begin{equation}\label{eq:pfglobal}
            xz=\Pf(Y),\qquad Yz=0 .
\end{equation}

\subsection{The local lattices}

We impose analogous conditions on $C\in V_B(k)$ even before
associativity. Require $C(\Lambda,\Lambda)\subset\Lambda$ and
each $C_u$, $u\in\Lambda$, to commute with $\mathcal R$ on $M$. Indeed
$C_u$ preserves $\Lambda^\#$ by self-adjointness, and the
centralizer of $\mathcal R$ is $\mathcal R$ by regularity.
For $v_{ij}\in\Lambda^\#$ lifting $r_i x_j$ as above, require
\[
 \sum_{\pi\in S_3}\operatorname{sgn}(\pi)
       T(v_{1,\pi(1)},v_{2,\pi(2)},v_{3,\pi(3)})\in \oo .
\]
The same cancellation with $C_u$ in place of $s$ proves
independence of lifts. When the image of $R$ is in $\mathcal R$,
this is \eqref{eq:labeldet} in the middle lifts, since
$T(u,v,w)=\lambda(uvw)$.
Denote the resulting lattice by $\widetilde\Gamma_{\mathcal R}$
and its image in $\mathcal C_B(k)$ by $\Gamma_{\mathcal R}$.

By multilinearity it suffices to test generators of $\mathcal R$
and $M$ as $\oo$-modules. These finite linear tests commute with
unramified extension by flatness. After such
an extension choose a self-adjoint $X$ on $\Lambda$, cyclic
modulo $p$ and inducing a generator of $\mathcal R$ on $M$,
as justified below. Keeping the same notation after extension,
the tests become
\begin{equation}\label{eq:3.1}
 \begin{aligned}
 C(\Lambda,\Lambda)&\subset\Lambda,\\
 [X,C_u]\Lambda^\#&\subset\Lambda &&(u\in\Lambda),\\
 \operatorname{Alt}_{x,y,z} T(x,Xy,X^2z)&\in \oo
                                      &&(x,y,z\in\Lambda^\#),
 \end{aligned}
\end{equation}
where $\operatorname{Alt}$ is the signed sum over permutations.
Indeed the last test takes $(r_1,r_2,r_3)=(1,X,X^2)$. For any
$r_i=g_i(X)$ use the divisibility of $\det(g_i(t_j))$ by the
Vandermonde $\det(t_j^{i-1})$ over $\oo$. Substituting the action
of $X$ in argument $j$ for $t_j$, each monomial of the quotient
merely changes the inputs within $\Lambda^\#$.
Returning to $\oo=\Z_p$, we obtain the following local result.

\begin{theorem}\label{thm:3.1}
Every $B$ admits a label. For each label \eqref{eq:3.1} is
independent of the choices and commutes with unramified extension.
In integral trilinear coordinates $\widetilde\Gamma_{\mathcal R}$
has index $p^{10v_p(\det B)}$. Its kernel under projection is
$\{\mathcal S_b:b\in\Lambda\}$, and its image is standard in a spinor
chart over $k$.

The pure points of $\Gamma_{\mathcal R}$ correspond bijectively to
the isomorphism classes of sextic rings $R$ over $\oo$ equipped with
an ordered basis of $R/\oo$ modulo integral shears for which the
middle form is $B$ and the label $\mathcal R$ is compatible.
For a maximal order in an \'etale algebra each basis with middle
form $B$ occurs for just one label.
\end{theorem}

\vspace{-.2in}
\paragraph{Existence of labels.}
If $M$ has exponent $p^a>1$, split off a
cyclic summand generated by a vector with self-pairing of order
$p^a$, if possible. Otherwise two vectors pairing to order $p^a$
span $(\oo/p^a)^2$ with matrix $p^{-a}U$, $U$ invertible with
diagonal zero modulo $p$. In either case the summand splits
orthogonally. On successive summands take scalars in the cyclic
case and the algebra generated by $\diag(1,0)U$ in the binary
case. The latter operator is self-adjoint, and the second basis
vector is cyclic since $U_{12}$ is a unit. This gives the regular
representation.
The reductions of the algebras are the residue field and the dual
numbers. Translating their generators by distinct scalars after
extension gives a generator of the product by the Chinese remainder
theorem and Nakayama's lemma.

\vspace{-.1in}
\paragraph{Choice of $X$.}
For a self-adjoint $x$ on $M$, lift the values of
$\langle x\bar v,\bar w\rangle$ on a basis of $\Lambda^\#$ to a
symmetric form $B(Xv,w)$ over $k$. Then $Xv$ belongs to the
prescribed coset modulo $(\Lambda^\#)^\#=\Lambda$. Thus $X$
preserves both $\Lambda^\#$ and $\Lambda$. Its possible changes
are exactly the maps $HB$ with $H:\Lambda^*\to\Lambda$ integral
and symmetric, since $B$ identifies $\Lambda^\#$ with $\Lambda^*$.

Take $x$ to be a generator of the label after extension. Then
$M/pM$ is cyclic under $x$ since $M\simeq\mathcal R$. Its dual
$M[p]$ is also cyclic since transposition preserves the minimal
polynomial. But $v\mapsto v/p\bmod\Lambda$ identifies the radical
of $B$ modulo $p$ with $M[p]$, compatibly with $X$. In an adapted basis $HB$ permits
arbitrary self-adjoint changes on the nonsingular quotient. Split
this quotient orthogonally into lines and possibly alternating
planes. Use one Jordan block per summand (self-adjoint on a hyperbolic
plane in characteristic two), with distinct eigenvalues outside
the radical spectrum after further extension. The coprime minimal
polynomials now have degrees adding to four. Lifting a cyclic vector
gives a basis $w,Xw,X^2w,X^3w$.

\subsection{A basis for the lattice}

Identify the cyclic basis with the power basis of $A=\oo[t]/(f)$,
where $f$ is the characteristic polynomial of $X$. Then $X$ is
multiplication by $t$. Let $\omega$ extract the coefficient of $t^3$.
The pairing $\omega(vw)$ has ones on the antidiagonal and zeros
above it, hence determinant one. By self-adjointness of $X$ we
have $B(v,w)=B(1,vw)$, so there is a unique $r\in A$ with
\[
 B(v,w)=\omega(rvw),\qquad N=\det B=\det(v\mapsto rv).
\]
Work universally over $\oo_0=\Z[f_0,\ldots,f_3,r_0,\ldots,r_3]$
with $f=t^4+\sum_{i=0}^3f_it^i$, $r=\sum_{i=0}^3r_it^i$ and
$A=\oo_0[t]/(f)$. Here integral means defined over $\oo_0$.

Using $\omega$ in each factor we regard $T$ as a symmetric tensor
in $A^{\otimes3}$ over the fraction field. Write $t_i$ for $t$ in
the $i$th factor, $r^{(i)}=r(t_i)$, and put
\[
 F=\frac{T}{r^{(1)}r^{(2)}r^{(3)}},\qquad
 \delta=(t_1-t_2)(t_1-t_3)(t_2-t_3).
\]
Since $\Lambda^\#=r^{-1}A$, the tests \eqref{eq:3.1} become
\begin{equation}\label{eq:3.3}
 r^{(2)}r^{(3)}F,\qquad r^{(3)}(t_1-t_2)F,\qquad \delta F
 \quad\text{are integral}.
\end{equation}
Indeed contract the last two factors of the first tensor by
$\omega$ to obtain $C$, pair the commutator against a dual
input for the second, and alternate for the third.

With $d(s,y)=(f(s)-f(y))/(s-y)$ and copies $A_s,A_y$ of $A$, put
\begin{equation}\label{eq:3.4}
 J=A_y[s]/(d(s,y))=A_s[y]/(d(y,s)).
\end{equation}

\begin{proposition}\label{prop:3.2}
The module \eqref{eq:3.3} has a split filtration with successive
quotients, in order, $A,J,\bigwedge^3 A$. The last projection is
$F\mapsto\delta F$. Put $y=t_3$ and represent $a\in J$ by a
polynomial $a(y,s)$ of degree at most two in $s$. On the kernel
of the last projection the middle projection sends $F$ to the
unique $a\in J$ satisfying
\begin{equation}\label{eq:3.5}
 r^{(3)}(t_1-t_2)F=Q_a
   =d(t_1,y)a(y,t_2)-d(t_2,y)a(y,t_1).
\end{equation}
The kernel of the middle projection consists of the products
$C(v,w)=hvw$ for $h\in A$.
The translation $\mathcal S_b$ has zero last projection and middle projection
$(y-s)b(s)$. Thus modulo translations the three quotients become
\begin{equation}\label{eq:3.6}
 A,\qquad J/(y-s)A_s,\qquad \bigwedge\nolimits^3 A
\end{equation}
of ranks $4,8,4$. One can choose sections for which $C$, $T$, and the
three tensors in \eqref{eq:3.3} have polynomial entries in the
parameters over $\oo_0$.
The determinant from these sixteen parameters and $b$ to the
trilinear coordinates is $\pm N^{10}$. All assertions hold also
after specialization to a domain of characteristic zero with
$N\ne0$.
\end{proposition}

\begin{proof}
Identify exterior powers with alternating sums of tensors.
Over the fraction field, multiplication by $\delta$ takes
symmetric tensors to alternating tensors. The
elementary symmetric polynomials of degrees $0,1,2,3$ in $t_i$
give an integral section, since their products with $\delta$
are up to sign the four alternating determinants on triples of
powers chosen from $0,1,2,3$.

On the kernel, the alternating tensor $r^{(3)}(t_1-t_2)F$ is
killed by $(t_1-y)(t_2-y)$. Over $A_y$, multiplication by $t-y$
on $A_y[t]/(f(t))$ has kernel spanned by $d(t,y)$ by monic
cancellation and image the split kernel of evaluation at $y$.
Thus the kernel of its exterior square consists of $d(t,y)$
wedged with the span of $1,t,t^2$, giving exactly the $Q_a$ of
\eqref{eq:3.5}. The coefficient of $t_1^3$ recovers $a(y,t_2)$.

Since $r$ is invertible over the fraction field, $Q_a=0$
amounts by symmetry to $(t_i-t_j)F=0$ for all $i,j$, or
$tC(v,w)=C(tv,w)=C(v,tw)$. This gives precisely the products
$C(v,w)=hvw$ with $h=C(1,1)$. Hence the projection
to $J$ is onto by dimension, since $20-4-4=12$. Lift $a$
uniquely with $C(1,1)=0$. This lift is polynomial in trilinear
coordinates, for
\begin{equation}\label{eq:3.7}
 tC(v,w)-C(tv,w)=
 (1\otimes\omega\otimes\omega)
 \bigl(r^{(2)}Q_a v(t_2)w(t_3)\bigr).
\end{equation}
This gives $C(t^i,1)=C(1,t^i)$ successively, then all
$C(t^i,t^j)$, hence also $T$. Thus every integral $a$ lifts
integrally for all three tests. Conversely, subtracting the
section of $\delta F$ from a solution of \eqref{eq:3.3} leaves
$Q_a$ integral, hence $a$ integral. Subtracting its lift leaves
an integral $h$. This argument works over every indicated
specialization, even when $f$ has multiple roots.

Multiplication by $r^{(1)}r^{(2)}r^{(3)}$ on symmetric tensors
has determinant $N^{15}$, by diagonalizing generically and counting
the exponents in the twenty monomials. Relative to the filtration
for $r=1$ (integral $F$), the middle section divides by $r^{(3)}$ on the
free rank-three $A_y$-module $J$, and the first divides by $r^2$
on $A$. The determinant in trilinear coordinates is therefore
$\pm N^{15-3-2}$.

For the generic roots $\rho_i$ of $f$ let $p_i$ denote the
corresponding idempotents. We have $\omega(p_i)=1/f'(\rho_i)$
and $B_i=r(\rho_i)/f'(\rho_i)$. For $\delta F=0$, evaluating
\eqref{eq:3.5} at $(\rho_i,\rho_j,\rho_i)$ gives
\begin{equation}\label{eq:3.8}
 a(\rho_i,\rho_j)=(\rho_i-\rho_j)d_{ij},\qquad
 d_{ij}=T(p_i,p_i,p_j)/(B_iB_j)\quad(i\ne j).
\end{equation}
For $\mathcal S_b$, $T$ vanishes on distinct triples and $d_{ij}=b(\rho_j)$.
Thus its middle projection is $(y-s)b(s)$ by polynomial identity.
Put $U=2s^2+f_3s$, $z=y^2+(2s+f_3)y+s^2+f_3s+f_2$ and write
\begin{equation}\label{eq:3.9}
 a=a_0(s)+(y-s)b_0(s)+(z-U)c(s)
\end{equation}
in the indicated basis of $J$ over $A_s$. Subtracting $\mathcal S_{b_0}$
clears $b_0$ unimodularly. Thus $\mathcal S_b$ belongs to the module
precisely for integral $b$.
\end{proof}

\subsection{Integral spinor coordinates}

Use \eqref{eq:3.10}--\eqref{eq:3.12} in the generic splitting
field with $H=A$ in its power basis and $p_i$ as diagonal basis.
The coordinates descend by permutation invariance.

\begin{lemma}\label{lem:3.3}
In these coordinates the filtration \eqref{eq:3.6} is given by
$h$, then $(h,m,n)$, then $(h,m,n,u)$. On the three successive
quotients the resulting maps to $A$, $A^*\oplus A^*$, $A$ are
isomorphisms over $\oo_0$.
\end{lemma}

\begin{proof}
For the product $hvw$ we recover $h$ itself. At the other end
$u_i$ is the value of $F$ at the three roots different from $\rho_i$.
Our elementary symmetric sections thus give polynomials in $\rho_i$
of degrees $0,1,2,3$ with leading coefficients $1,-1,1,-1$, by
division of $f$ by $t-\rho_i$.

For $s=\rho_j$, $y=\rho_i$ we have $z=z_{ij}$ and in $J$
\begin{equation}\label{eq:3.13}
         (y-s)(z+U)=d(y,s)-f'(s)=-f'(s).
\end{equation}
Thus on the kernel of the last projection,
\eqref{eq:3.8}--\eqref{eq:3.9} give
\[
 d_{ij}=b_0(s)-\frac{(z+U)a_0(s)+(z^2-U^2)c(s)}{f'(s)} .
\]
Comparing with \eqref{eq:3.12} gives $m=\omega(-c\,\cdot)$ and
$n=\omega(-a_0\,\cdot)$, as desired by perfectness.
\end{proof}

\begin{proposition}\label{prop:3.4}
The sixteen coordinates in Proposition~\ref{prop:3.2} can be
changed to standard spinor coordinates by a matrix in $\GL_{16}(\oo_0)$.
The change of coordinates identifies the two cones in every
specialization of characteristic zero with $N\ne0$, including
those in which $f$ has multiple roots.
\end{proposition}

\begin{proof}
After the three identifications of Lemma~\ref{lem:3.3}, the
generic change of coordinates has the form
\[
 (h_0,m_0,n_0,u)\longmapsto
 (h_0+H_1(m_0,n_0)+H_2u,\ m_0+Pu,\ n_0+Qu,\ u)
\]
with linear maps $H_1,H_2,P,Q$. We may clear the strict upper
triangles of $P,Q$ by automorphisms of the cone. Indeed for
an alternating form $U$ on $H$ we may fix $n,u$ and set
\begin{equation}\label{eq:3.14}
       m\longmapsto m+\iota_u U,\qquad
       h\longmapsto h-\iota_n\star U .
\end{equation}
For $n(u)=0$ the identity
$(-\iota_n\star U)\wedge u=\star((\iota_u U)\wedge n)$
follows by taking $u$ first in a basis of volume one when $u\ne0$.
It preserves the bivector equation and the incidences with $u$.
The incidences with $h$ follow by contraction for $u\ne0$ and
then by density. Interchanging $m,n$ and reversing the sign of
the change in $h$ gives the second operation. Each strict upper
triangle prescribes an alternating matrix without division by two.
Finally, adding a scalar multiple of $u$ to $h$, we clear the
first diagonal entry of the resulting block~$H_2$.

We check integrality at each prime of height one of $\oo_0$.
Away from $\Disc(f)$ adjoin the roots, whose differences
are units. In the kernel of the last projection
the $d_{ij}$ are integral by \eqref{eq:3.8}. On its elementary
symmetric sections we have
$d_{ij}=B_iF(\rho_i,\rho_i,\rho_j)$, again integral. Also
$h_i^0$ is a coordinate of $C(p_i,p_i)$, and the interpolation
points in \eqref{eq:3.12} have unit differences. Thus the chart
and the normalization are integral there.

At a prime dividing $\Disc(f)$ the residue characteristic is
zero, since separable monic quartics exist over each
$\overline{\F}_p$. Moreover $N$ is a unit, as setting $r=1$
gives $N=1$. Test the chart on $T_v=B(v,\cdot)^{\otimes3}$ with
$v\in A$ indeterminate. Then $F=v^{\otimes3}$ is integral,
$C(x,y)=B(v,x)B(v,y)v$ is associative, and the point is pure
with $D=0$. Its last projection $u$ is $\adj(v)=\Nm(v)v^{-1}$
on units, since $u_i=\prod_{j\ne i}v_j$ generically.

If $P$ has a pole, clearing it in $m(u)=0$ and reducing gives
$(\overline P u)(u)=0$ for the nonzero leading matrix $\overline P$.
Since inversion is dominant on projective units, $\overline P$
is alternating, impossible for a nonzero triangular matrix.
Likewise $Q$ is integral. A pole in the block giving $h$ would
then yield, from $h\wedge u=\star(m\wedge n)$, a nonzero leading
map $J_0$ with $J_0(T_v)\wedge\adj(v)=0$.
The coordinates of $\adj(v)$ are coprime.
Any common irreducible factor would divide $\Nm(v)$, hence over
an algebraic closure be $v(\rho)$ for some root $\rho$ of $f$.
But multiplication by $t-\rho$ has corank one even at a multiple
root, so its matrix adjugate, multiplication by $\adj(t-\rho)$,
is nonzero. Equality of degrees gives $J_0(T_v)=c\adj(v)$ for
a constant $c$. Since $B$ is unimodular and the residue
characteristic is zero, the cubes $T_v$ span the space of
symmetric trilinear forms on reduction. As $N$ is a unit,
Proposition~\ref{prop:3.2} shows that their images span the
sixteen-dimensional quotient. Thus $J_0$ is $c$ times the last
projection, contrary to the normalization of $H_2$.

It follows from unique factorization that the matrix is defined over
$\oo_0$, and the inverse is integral by Lemma~\ref{lem:3.3}.
Use all differences between pairings in \eqref{eq:2.6} after
substituting $D$ from \eqref{eq:2.3}. In the new coordinates their
coefficients belong to $\oo_0[1/(6N)]$. Over the fraction field each
is a linear combination of \eqref{eq:2.13} with coefficients in
this same localization, since each spinor quadric has a monomial
with coefficient $\pm1$ occurring in none of the other nine.
These identities specialize, and the specialized differences
still span a space of dimension ten by Proposition~\ref{prop:2.5}.
\end{proof}

\subsection{Recovering the integral ring}

At every prime of height one in $\oo_0$, $B$ has residual rank
at least three. Indeed $N$ is monic in $r_0$ and setting
$r=r_0+t$ gives $f(-r_0)$, irreducible since monic and linear in
$f_0$. Each monic factor would retain its degree in $r_0$, so
$N$ is irreducible. Thus $\det B$ has valuation at most one
at every such prime, giving the rank assertion by Smith reduction.

\begin{lemma}\label{lem:3.5}
Take any of the sixteen charts obtained by toggling an even set of
indices in $(1,Y,Y\wedge Y/2)$. Multiply by a scalar $a$, lift by
the sections of Propositions~\ref{prop:3.2} and~\ref{prop:3.4}, and
add $\mathcal S_b$. In the universal power basis, with $\tau=D_{11}$ and
$D_0=D-\tau I$, the entries of
\begin{equation}\label{eq:3.16}
          D_0,\qquad 2\tau,\qquad q,\qquad
          \psi-\tau^2,\qquad [X,D_0]B^{-1}
\end{equation}
are polynomials in $Y,a,b$ with coefficients in $\oo_0$.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:2.1} and the integral Pfaffians these
are polynomials over $\oo_0[1/(6N)]$. Localize $\oo_0[Y,a,b]$ at any
extended height-one prime of $\oo_0$. Since the residual rank is
at least three, Lemma~\ref{lem:2.3} gives the first four assertions
and $M$ is cyclic by the elementary divisor theorem. Now $X,D_0$
preserve the dual lattice by self-adjointness and commute on $M$,
giving the last assertion. These valuations take the minimum
on the coefficients, so unique factorization proves the lemma.
We may thus specialize also at $2$ and $3$ and at forms of
arbitrary rank modulo $p$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:3.1}]
The index and translation assertions descend from
Proposition~\ref{prop:3.2} by unramified base change. In a chart
over $k$ from Proposition~\ref{prop:2.5}, the projected lattice
is standard after extension by Proposition~\ref{prop:3.4}, hence
also over $k$ by Lemma~\ref{lem:2.10}.

In the cyclic basis after extension toggle a coordinate of least
valuation of a nonzero pure integral spinor into $x$ and divide
by it. Then $Y$ is integral, so Lemma~\ref{lem:3.5} gives
\eqref{eq:3.16} integrally for all lifts in
$\widetilde\Gamma_{\mathcal R}$, including lifts of zero by taking $a=0$.
Under integral basis change $P$,
\[
 \tau'=\tau+(P^{-1}D_0P)_{11},\qquad
 [X',D'_0](B')^{-1}=P^{-1}[X,D_0]B^{-1}P^{-t}.
\]
Since $2\tau$ is integral, \eqref{eq:2.9} persists and descends
for $C$ over $k$. By \eqref{eq:2.10} the action is given by $C_u$
and $D_0+2\tau I$, commuting with the generator after extension.
The centralizer argument preceding \eqref{eq:3.1} and descent
therefore put the image of $R$ in $\mathcal R$, and the last
test gives compatibility. Conversely compatibility implies all
three tests. Since the translations in the lattice are precisely
the $\mathcal S_b$ with $b\in\Lambda$, Proposition~\ref{prop:integraltable}
gives the asserted bijection.

Finally let $R$ be maximal. Since its trace dual is principal on
each factor, we have $\lambda=\lambda_0(q_0\,\cdot)$, where
$\lambda_0$ induces a perfect pairing on $R$ and $q_0\in R$ is a
nonzerodivisor. Hence as $R$-modules
\[
       M\simeq R^\#/R=q_0^{-1}R/R\simeq R/q_0R .
\]
The image of $R$ therefore acts regularly and self-adjointly.
Moreover $R$ becomes monogenic after unramified extension.
Indeed each factor of $R/pR$ is a truncated polynomial ring in
a uniformizer over its residue field $\kappa$, lifted by
$x^{|\kappa|}=x$. Split the residue fields and translate the
uniformizers by distinct scalars. The Chinese remainder theorem
and Nakayama's lemma give the assertion. Thus the image is
itself a label, necessarily the unique compatible one. By
\S\ref{s:integraltable} the projected point already determines
the maximal order with its basis modulo integral shears, hence
also this label.
\end{proof}

\subsection{The test for maximality}
Let $R$ be the ring obtained from \eqref{eq:2.8} over $\oo=\Z_p$.
For each nonzero subspace of $R/pR$ let $V$ be its inverse image
in $R$. Then $p^{-1}V$ is a ring properly containing $R$ if and
only if
\begin{equation}\label{eq:overringtest}
                              V^2\subseteq pV .
\end{equation}

\begin{lemma}\label{lem:pmaxlevel}
The ring $R$ is maximal precisely when no such $V$ satisfies
\eqref{eq:overringtest}. For fixed $B$ and $\mathcal R$ this
condition on primitive pure points of $\Gamma_{\mathcal R}$ is
determined modulo $p^2\Gamma_{\mathcal R}$. To specify also the
isomorphism type of the maximal order, a modulus depending only
on $p$ suffices.
\end{lemma}
\begin{proof}
If the algebra is \'etale and $R$ is properly contained in its
maximal order $\OO$, let $k\ge1$ be least with $p^k\OO\subseteq R$
and take $R+p^{k-1}\OO$. In a nonreduced algebra take $R+p^{-1}(R\cap I)$ for a nonzero
square-zero ideal $I$. Either gives a larger ring in $p^{-1}R$.
The test \eqref{eq:overringtest} uses only the table modulo $p^2$,
since $p^2R\subset pV$.

Congruent primitive points modulo $p^r$, $r\ge1$, have lifts
congruent modulo $p^r\widetilde\Gamma_{\mathcal R}$. After unramified
extension use the cyclic basis and toggle a common unit coordinate
to the scalar position. The chart parameters $a,Y$ are congruent
modulo $p^r$ since we divide by a unit, and so are the translation
parameters by Proposition~\ref{prop:3.2}. Lemma~\ref{lem:3.5}
therefore gives congruent tables \eqref{eq:2.8}. This persists
on changing back and descending. Indeed $\tau$ changes by an
integral linear expression $z$ in $D_0$ and $\psi-\tau^2$ by
$-(2\tau)z-z^2$.

Finally there are only finitely many sextic \'etale $\Q_p$-algebras
up to isomorphism. The tables of each maximal order in bases
beginning with $1$ form an orbit of the compact subgroup of
$\GL_6(\Z_p)$ fixing the first basis vector. These finitely many
disjoint compact sets are separated modulo a fixed power of $p$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:spinorpoints}}\label{s:globalspinor}
We return to $\Lambda=\Z^4$ and put $\Lambda_p=\Lambda\otimes\Z_p$.
Let $\Gamma_{\mathcal L}$ be the set of rational classes in
$\mathcal C_B$ belonging to $\Gamma_{\mathcal R_p}$ for every $p$.
Define $\widetilde\Gamma_{\mathcal L}$ similarly before projection.

\begin{corollary}\label{cor:3.6}
The lattice $\widetilde\Gamma_{\mathcal L}$ has covolume
$|\det B|^{10}$ in trilinear coordinates. There is an exact sequence
\begin{equation}\label{eq:projseq}
 0\longrightarrow\Lambda\xrightarrow{\,b\mapsto \mathcal S_b\,}
 \widetilde\Gamma_{\mathcal L}\longrightarrow
 \Gamma_{\mathcal L}\longrightarrow0,
\end{equation}
and a rational spinor chart carries $\Gamma_{\mathcal L}$
onto $\mathbb S_\Z$.
\end{corollary}
\begin{proof}
At $p\nmid\det B$ we have $\Lambda_p^\#=\Lambda_p=\Z_p^4$ and
integral $T$ suffices. Thus Proposition~\ref{prop:2.11} applies
by Theorem~\ref{thm:3.1}. Multiplying the local indices gives the
covolume. For a rational lift $C$ of a point of $\Gamma_{\mathcal L}$,
the $b_p$ with $C-\mathcal S_{b_p}$ in the local lattice form one coset
of $\Lambda_p$, trivial almost everywhere. The Chinese remainder theorem supplies
a common $b\in\Q^4$, unique modulo $\Lambda$, as desired.
\end{proof}

By \eqref{eq:projseq}, each pure point has one integral shear
class of lifts. Theorem~\ref{thm:3.1} gives \eqref{eq:intC}
and \eqref{eq:2.9} locally everywhere. Thus
Proposition~\ref{prop:integraltable} gives the required bijection,
and Corollary~\ref{cor:3.6} gives \eqref{eq:pfglobal}.

A maximal order has unique labels by Theorem~\ref{thm:3.1}.
Divisibility of its point by $p$ would give, on division by $p$,
an integral ring in the same algebra with discriminant divided
by $p^{12}$, by \eqref{eq:2.7} with $U=p^{-1}I$, $s=p^2$.
This contradicts maximality, also locally. Lemma~\ref{lem:pmaxlevel}
now completes the proof of Theorem~\ref{thm:spinorpoints}.
\qed

For a primitive point giving a nonmaximal order, take
$\Z[2\theta]$ in the power basis for an integral generator
$\theta$ of a sextic field. Its index in $\Z[\theta]$ is $2^{15}$.
Since $B_{11}=0$, the coefficient of the second middle vector in
the square of the first is invariant under shears. This integral
linear functional takes the value one.

\subsection{The number of labels}
For upper bounds we may discard the determinant condition
\eqref{eq:labeldet} and count all suborders with labels containing
their actions. Fix a prime $p$, put $M=\Lambda_p^\#/\Lambda_p$,
and write $p^{e_i}$, $e_1\le\cdots\le e_4$, for the elementary
divisors of $B$ over $\Z_p$.

\begin{lemma}\label{lem:3.7}
For any subset $\Sigma$ of the self-adjoint endomorphisms of $M$
the number of labels contained in $\Sigma$ is $O(|\Sigma|/|M|)$,
with an absolute constant which may be taken to be $(1-6/p)^{-1}$
for $p>7$. In particular,
\begin{equation}\label{eq:3.18}
 \#\{\text{labels for }B\text{ at }p\}\ll p^{3e_1+2e_2+e_3},
\end{equation}
and there is exactly one for $e_3=0$. If $B$ is integral with
Smith factors $s_1\mid s_2\mid s_3\mid s_4$, the number of label
tuples is at most $C^{\omega(s_3)}s_1^3s_2^2s_3$, where $C$ is
absolute and $\omega$ counts distinct prime factors.
\end{lemma}
\begin{proof}
We may assume $M\ne0$. Let $d=\dim_{\F_p}\mathcal R/p\mathcal R
\le4$. Lift the unit and multiplication table in elementary
divisor coordinates to $\Z_p^d$. The determinant of the lifted
columns $1,x,\ldots,x^{d-1}$ is a polynomial of degree at most
six with a unit coefficient, since after residue extension some
$x$ generates the reduction. For $p>7$ it is nonzero modulo $p$
on a proportion at least $1-6/p$, and such elements generate
$\mathcal R$ by Nakayama's lemma.

For $p\le7$ interpolation on $\{0,\ldots,6\}^d$ has bounded
denominators, so some value has bounded valuation. This persists
on a ball of bounded precision mapping onto a positive proportion
of $\mathcal R$. Thus $[\mathcal R:\Z_p[x]]\ll1$ for that proportion
by the determinant bound. Each $x$ then allows boundedly many labels,
giving subgroups of bounded order in the additive quotient
$\End(M)/\Z_p[x]$. Indeed this quotient has at most sixteen
generators, so its subgroup killed by any bounded power of $p$
has bounded size. Counting the pairs $(x,\mathcal R)$ proves the
first assertion.

Self-adjoint endomorphisms correspond by perfectness to symmetric
bilinear pairings on $M$ into $\Q_p/\Z_p$. There are
$p^{\sum_{i=1}^4(5-i)e_i}$ such pairings, by evaluating on pairs
of cyclic generators. Dividing by $|M|$ gives \eqref{eq:3.18}.
For cyclic $M$ its endomorphisms are scalars. Multiplying over
the primes gives the stated bound.
\end{proof}

\subsection{Real bounds}

We shall need estimates uniform even as $\det B$ tends to zero.

\begin{corollary}\label{cor:3.8}
Let $B$ be real symmetric and nonsingular, $X$ self-adjoint,
and $P=(w,Xw,X^2w,X^3w)$ invertible. Suppose $B,X,P,P^{-1}$
are bounded. For the Euclidean unit ball $\mathbb B$ put
\begin{equation}\label{eq:3.19}
 \|C\|_X=\max\left\{\|C\|,\
      \sup_{u\in\mathbb B}\|[X,C_u]B^{-1}\|,\
      \sup_{x,y,z\in B^{-1}\mathbb B}
          |\operatorname{Alt}_{x,y,z}T(x,Xy,X^2z)|\right\}.
\end{equation}
Write $\sigma$ for the spinor coordinates of $[C]$ from
Proposition~\ref{prop:3.4} in the cyclic basis and $C(\sigma)$
for the polynomial section. Then
\[
          \|C(\sigma)+\mathcal S_b\|_X\asymp\|\sigma\|+\|b\|.
\]
Thus the quotient norm is comparable to $\|\sigma\|$. The
absolute Jacobian of $(\sigma,b)\mapsto T$ with $b$ in the
original basis is $|\det P|^4|\det B|^{10}$. For bounded pure
$\sigma$ and bounded $b$, all products in \eqref{eq:2.1} are
bounded and $\|[X,D]B^{-1}\|\ll1$.
\end{corollary}
\begin{proof}
In the cyclic basis $f,r$ are bounded by the characteristic
polynomial and the unimodular pairing for $\omega$. The three
norms in \eqref{eq:3.19} therefore measure the tensors in
\eqref{eq:3.3} up to bounded factors. The sections are polynomial.
Conversely recover $\delta F$ and subtract its section, read $a$
from the coefficient of $t_1^3$ in \eqref{eq:3.5}, subtract the
translation and middle section by \eqref{eq:3.9}, and evaluate
$C(1,1)$. The maps in both directions are linear in the tensor
coordinates, with coefficients polynomial in the bounded cyclic
data. This gives the two inequalities.

Changing the three inputs of $T$ by $P$ has absolute determinant
$|\det P|^{15}$. The cyclic Jacobian is $|\det(P^tBP)|^{10}$
by Proposition~\ref{prop:3.2}, and the translation parameter
there is $P^{-1}b$. This gives the asserted Jacobian. Finally,
toggle a largest absolute coordinate of a nonzero pure spinor to
the scalar position and divide by it. The parameters $Y,a$ of
Lemma~\ref{lem:3.5} are bounded. That lemma, allowing also $a=0$,
bounds \eqref{eq:3.16} and therefore $D,q,\psi$ over $\R$.
Changing back by $P$ preserves these bounds.
\end{proof}

\section{Reduction of the spinor lattice}\label{s:4}

We begin the proof of the linear upper bound for sextic fields.
The same induction on the discriminant bounds the contribution
of fields with very unequal basis lengths or short line directions
(Corollary~\ref{cor:tails}). Together with Lemma~\ref{lem:10.2}
this will allow us to remove the truncation of the count per form in
\S\ref{s:sieve}.

For fixed $B,\mathcal L$ we wish to count solutions of
\eqref{eq:pfglobal} in a ball for the real norm of \S\ref{s:3}.
We choose integral spinor coordinates in which the ball is
comparable to a box. Once we have chosen a shortest nonzero
pure vector, we need only reduce an ordinary lattice of rank five.

\subsection{The choice of integral coordinates}\label{s:reduction}

Give $\mathbb S_\R$ the Euclidean metric in which the monomials
$f_I$ indexed by even subsets of $\{1,\ldots,5\}$ are orthonormal,
with $f_\varnothing=1$.

\begin{proposition}\label{prop:4.1}
Let $\Gamma$ be a lattice carried onto $\mathbb S_{\Z}$ by some
rational spinor chart. Let $\theta$ be a real spinor chart, and
write $\|v\|=|\theta(v)|$ and $\covol(\theta\Gamma)\asymp M^{-16}$.
Then there is a rational spinor chart $\chi$ carrying $\Gamma$ onto
$\mathbb S_{\Z}$ and positive real numbers $A_1,\ldots,A_5$ satisfying
\begin{equation}\label{eq:4.1}
\begin{gathered}
 A_1\ge A_2\ge A_3\ge A_4\ge\max(A_5,A_5^{-1}),\qquad
 \prod_{i=1}^5 A_i=Z^2,\qquad Z\ge1,\\
 U=MZ,\qquad Q_I=U\prod_{i\in I}A_i^{-1},
\end{gathered}
\end{equation}
such that for every vector $v$ we have
\begin{equation}\label{eq:4.2}
 \|v\|\asymp\max_I\frac{|\chi(v)_I|}{Q_I}.
\end{equation}
Furthermore, $\chi^{-1}1$ is a shortest nonzero pure vector of
$\Gamma$, of length $\asymp 1/U$. The implied constants depend only
on those in the hypothesis on the covolume.
\end{proposition}

\begin{proof}
Start with any $\chi$ as in the hypothesis and put $g=\theta\chi^{-1}$.
We may multiply $g$ by integral cone automorphisms on the right
and orthogonal ones on the left. A shortest nonzero pure vector
is primitive, so by Lemma~\ref{lem:2.8} we may choose $\chi$
taking it to $1$.

On the left, maximize the scalar coordinate of $g1$ over the
compact orthogonal group preserving the cone. The maximum
$\lambda_0$ is positive by the even toggles and multiplication by
$-1$. For $i<j$ let $L$ be exterior multiplication by $f_i\wedge f_j$.
The rotations $\exp(t(L-L^*))$ preserve the cone since their
generators preserve the Clifford multiplications under commutation,
as in \eqref{eq:2.11}. Differentiating at the maximum gives
$-Y_{ij}=0$ for every $i<j$. By \eqref{eq:2.13} the four-form
vanishes too, so $g1=\lambda_0 1$.

By \eqref{eq:2.23} we have $g=\lambda_0 D(c,H)C_\gamma$.
Absorbing $\sqrt{|c|}$ into $H$ and removing the orthogonal
factor $D(\operatorname{sgn}c,I)$ on the left gives
$g=\lambda_0\rho(H)C_\gamma$, where $\rho(H)=D(1,H)$.
Reduce $H\Z^5$ by successively choosing a shortest nonzero vector
and projecting orthogonally modulo it. Each choice is primitive.
Lift the resulting basis in the order $5,4,\ldots,1$, reducing each
component along the earlier orthogonal directions in reverse order.
This gives, by integral and orthogonal changes on the right and left,
respectively,
\[
 H=D_0N,\qquad D_0=\diag(a_1,\ldots,a_5),\quad a_i>0,
 \qquad |N_{ji}|\le\tfrac12\quad(j>i),
\]
with $N$ lower unitriangular. Comparing column $i+1$ with the
reduced lift of column $i$ when $i+1$ was chosen gives
$a_{i+1}^2\le a_i^2+a_{i+1}^2/4$. Since $\rho(H)$ normalizes
the contractions, we can now arrange $|\gamma_{ij}|\le1/2$ by
an integral contraction on the right. All these right changes fix $1$.

The pure vector $f_4\wedge f_5$ has squared image length
$\lambda_0^2((a_4a_5)^2+\gamma_{45}^2)$. Minimality therefore
gives $a_4a_5\ge\sqrt3/2$. Thus $a_j/a_i\ll1$ for $j\ge i$ and
$a_ia_j\gg1$ for distinct $i,j$. Conjugating $\rho(N)C_\gamma$
by $\rho(D_0)$ replaces $N_{ji}$ by $a_jN_{ji}/a_i$ and
$\gamma_{ij}$ by $\gamma_{ij}/(a_ia_j)$. The resulting operator and
its inverse are bounded. Consequently
\[
 |g\sigma|\asymp\lambda_0|\rho(D_0)\sigma|,\qquad
 |\det g|=\lambda_0^{16}\Big(\prod_i a_i\Big)^8\asymp M^{-16},
\]
since each index occurs in eight even subsets. Since
$a_i/a_{i+1},a_4a_5\ge\sqrt3/2$, taking $A_i=2^{6-i}a_i$ gives
\eqref{eq:4.1} with only bounded changes in the factors.
The determinant formula gives $\lambda_0\asymp1/U$, proving
\eqref{eq:4.2}.
\end{proof}

In particular the widths of $x$, $Y_{ij}$ and $z_i$ are, respectively,
\[
 MZ,\qquad \frac{MZ}{A_iA_j},\qquad \frac{MA_i}{Z}.
\]
All widths are at most $U$ by \eqref{eq:4.1}. Thus every nonzero
lattice vector has length $\gg1/U$, and the first minimum is
comparable to the minimum over nonzero pure vectors.

\subsection{The discriminant of a short point}

Let $P_1,\ldots,P_5$ denote the scales of the five vectors in
a basis of $R/\Z$. We order the middle scales
$1\ll P_1\le\cdots\le P_4$ and allow the last scale $P=P_5\gg1$
to be arbitrary. Put
\[
 P_\Pi=\prod_{i=1}^4P_i,\quad X=(P\,P_\Pi)^2,\quad
 M=(P^4/P_\Pi)^{1/4},\quad J=\diag(P_1^{-1},\ldots,P_4^{-1}).
\]
Thus $M$ is the ratio of the last scale to the geometric mean
of the first four. We shall use both $P\ge P_4$ and $P\le P_1$.

Given a nonsingular integral form $B$ and a tuple $\mathcal L$ of
finite labels, consider the lattice $\Gamma_{\mathcal L}$ of
Corollary~\ref{cor:3.6}. Make the change of coordinates
\begin{equation}\label{eq:4.norm}
 B^*=PJ^tBJ,\quad C^\circ(u,v)=J^{-1}C(Ju,Jv),\quad
 T^*=P T(J\,\cdot,J\,\cdot,J\,\cdot).
\end{equation}
By \eqref{eq:2.7}, this preserves the cone and sends a translation
parameter $b$ to $J^{-1}b/P$. Suppose $\|B^*\|\ll1$. Choose a
$B^*$-self-adjoint operator $A$ and a cyclic vector satisfying
the bounds of Corollary~\ref{cor:3.8}. Write
$\|[C]\|_A$ for the Euclidean norm of the corresponding spinor
coordinates of $[C^\circ]$.

\begin{corollary}\label{cor:4.4}
The lattice $\Gamma_{\mathcal L}$ in these coordinates has
covolume $\asymp M^{-16}$. For a pure
lattice point of norm at most $\tau$, the associated sextic ring
$R$ satisfies
\begin{equation}\label{eq:4.7}
 |\disc R|\ll\tau^{12}X.
\end{equation}
These estimates are uniform as $B^*$ approaches a singular form.
\end{corollary}

\begin{proof}
Before projection the lattice in trilinear coordinates has covolume
$|\det B|^{10}$ by Corollary~\ref{cor:3.6}. The change to $T^*$
has determinant $P^{20}P_\Pi^{-15}$, since each index occurs
fifteen times with multiplicity. Dividing by the absolute Jacobian
in Corollary~\ref{cor:3.8} and the covolume of the normalized
translation lattice $J^{-1}\Z^4/P$ gives a covolume comparable to
\[
 \frac{|\det B|^{10}P^{20}P_\Pi^{-15}}
 {|\det B^*|^{10}P_\Pi P^{-4}}=M^{-16}.
\]

For $\tau>0$ divide the middle basis vectors by $\tau P_i$,
the last isotropic vector by $\tau^2P$, and multiply $\lambda$ by
$\tau^2P$. The middle pairing becomes $B^*$ and the middle
product $C^\circ/\tau$. Taking the real lifts of
Corollary~\ref{cor:3.8} gives a bounded table and hence bounded
discriminant. Restoring the scales multiplies the discriminant by
$(\tau^6 P\,P_\Pi)^2=\tau^{12}X$, proving \eqref{eq:4.7}.
The case $\tau=0$ follows by homogeneity.
\end{proof}

\section{The number of integral points representing a given order}\label{s:5}

How often does an order $R$ occur in Theorem~\ref{thm:spinorpoints}?
We must count primitive equations $\lambda$ of hyperplanes, bases of
their kernels, finite labels and real charts. The last vector is
determined modulo shears by $\lambda$.

\subsection{The choice of coordinates at the infinite prime}

The five scales of \S\ref{s:4} form a \emph{dyadic shape} at scale
$X_0$ if they are powers of two and $X\asymp X_0$. Put
\[
 t_i=P/P_i,\quad d=\prod_{i=1}^4t_i=M^4,\quad
 T=\prod_{1\le j<i\le4}P_i/P_j,\quad \rho=\frac{\max(P,P_4)}{\min(P,P_1)} .
\]
The $\asymp T$ triangular changes of basis in
\S\ref{s:bases} will cancel a factor of $T$ in Theorem~\ref{thm:5.5}.

Fix $B$ nonsingular, integral and symmetric, with $\|B^*\|\ll1$.
Write $\mathbb B_j$ for the Euclidean unit ball in dimension $j$.
A \emph{real chart} consists of a $B^*$-self-adjoint operator
$A$ on $W=\R^4$ and a unit vector $w$ with $A$ and
$(w,Aw,A^2w,A^3w)^{-1}$ bounded. Fix the bounds large enough for
the constructions below and for $A=\diag(1,2,3,4)$,
$w=(1,1,1,1)^t/2$ in an orthonormal eigenbasis of $B^*$.
By Corollary~\ref{cor:3.8},
$\|\sigma\|_A$ for $\sigma=[C]$ is comparable, uniformly even as
$\det B^*$ tends to zero, to the minimum over translations of
the maximum of
\begin{equation}\label{eq:5.1}
 \|C^\circ\|,\qquad
 \sup_{\|u\|\le1}\|[A,C^\circ_u](B^*)^{-1}\|,\qquad
 \sup_{x,y,z\in (B^*)^{-1}\mathbb B_4}
 \left|\operatorname{Alt}_{x,y,z}T^*(x,Ay,A^2z)\right|.
\end{equation}

For a pure point $\sigma$ with $\|\sigma\|_A\le\tau$, where $\tau>0$, put
\begin{equation}\label{eq:5.2}
 L_i=\tau P_i,\qquad N=\tau^2P,\qquad
 V=N\prod_{i=1}^4L_i=\tau^6\sqrt X .
\end{equation}
As in the proof of Corollary~\ref{cor:4.4}, the polynomial
section of Corollary~\ref{cor:3.8} gives real orthogonal lifts with
bounded multiplication table in the basis
\begin{equation}\label{eq:5.3}
 \Pi=(1,\widehat u_1/L_1,\ldots,\widehat u_4/L_4,\widehat h/N).
\end{equation}
The pairing $G$ defined by $N\lambda$ has middle block $B^*$ and
hyperbolic plane on the first and last coordinates. The middle
blocks $C'_u,D'$ of multiplication by $u\in W$ and by the last
basis vector satisfy
\begin{equation}\label{eq:5.4}
 \|[A,C'_u](B^*)^{-1}\|\ll1\quad(\|u\|\le1),\qquad
 \|[A,D'](B^*)^{-1}\|\ll1.
\end{equation}
For integral points the $\widehat u_i$ are integral modulo real
scalars. The last lift $\widehat h$ may differ from an integral
one by a real combination of $1,\widehat u_1,\ldots,\widehat u_4$.

\begin{lemma}\label{lem:5.1}
Let $R$ be an order in a sextic field. Suppose a basis of $R/\Z$
admits orthogonal lifts for which both
$(1,u_1/P_1,\ldots,u_4/P_4,h/P)$ and its inverse are bounded in
real embedding coordinates. Then the corresponding point has
bounded norm in a real chart with uniformly bounded parameters.
\end{lemma}
\begin{proof}
The last coordinate $\lambda_0=P\lambda$ in the normalized basis
ranges over a compact set away from zero. Choose a generator $t$
of the real algebra with $\lambda_0(t)=1$, $\lambda_0(t^2)=0$,
and power basis and inverse uniformly bounded. Indeed generators
are dense, and scaling and subtracting a scalar work continuously
near each $\lambda_0$, so compactness suffices.

Lift the middle space orthogonally to $t$ by bounded scalar
changes. Let $\pi$ be projection off $\langle1,t\rangle$ for
$G(x,y)=\lambda_0(xy)$. Then $Ax=\pi(tx)$ is self-adjoint.
For $w=\pi(t^2)$ the columns $w,Aw,A^2w,A^3w$ are the projections
of $t^2,t^3,t^4,t^5$ up to a bounded unitriangular change. Thus
$w$ is uniformly cyclic and may be normalized to length one.

For $x\in(B^*)^{-1}\mathbb B_4$ the functional $G(x,\cdot)$
is bounded. Since $Ax=tx-G(x,t^2)1$, we have $Ax=tx+O(1)$
and $A^2x=t^2x+O(1)$. In the last test of \eqref{eq:5.1} substitute
these expressions for $Ay,A^2z$. Terms with at most one error
vanish by symmetry in the other two inputs, and that with two
errors is bounded by the bound on $G(x,\cdot)$. Similarly in
$G([A,C^\circ_u]x,y)=G(ux,Ay)-G(uy,Ax)$ the main terms cancel,
and the errors are bounded for bounded $u$ and dual inputs $x,y$.
The first test follows from bounded multiplication.
\end{proof}

Which real charts give comparable norms? Consider
\begin{equation}\label{eq:5.5}
 A'=P_0(A)+HB^*,\qquad
 P_0(t)=t+\sum_{j=0}^3c_jt^j,\qquad H=H^t,\quad
 |c_j|,\|H\|\le\rho_0
\end{equation}
for $\rho_0>0$ sufficiently small. Then $A,A'$ give comparable
norms in \eqref{eq:5.1}. Indeed powers of $A$ preserve the dual
ball up to bounded factors by self-adjointness. Passing to $P_0(A)$
introduces bounded polynomial factors in the commutator and the
Vandermonde determinant as in \eqref{eq:3.1}. Conversely $A$ is
a bounded polynomial of degree at most three in $P_0(A)$, since
$w$ remains uniformly cyclic and a commuting operator is determined
by its value on $w$.

Adding $HB^*$ changes the first two powers by maps taking the
dual ball into a bounded set. Thus in the second test the error
is bounded by the first test, by self-adjointness of $C^\circ_u$.
In the third test the same holds for terms with two errors.
With one error, fix that input and alternate the other two,
giving a commutator controlled by the second test. The reverse
comparison follows by subtracting $HB^*$.

Choose a maximal family of charts whose quotient norms differ
pairwise by more than a sufficiently large fixed factor in some
direction. This family is finite by compactness, and every norm
is comparable to a selected one. For the chosen charts the sets
\begin{equation}\label{eq:5.6}
 \mathcal Y_A=\{P_0(A)(B^*)^{-1}+H:
                       P_0,H\text{ as in }\eqref{eq:5.5}\}
\end{equation}
are disjoint, since an intersection would give a common $A'$.

\begin{lemma}\label{lem:5.2}
The ten-dimensional volume of $\mathcal Y_A$ is
$\gg|\det B^*|^{-1}$, and $\|YB^*\|\ll1$ for $Y\in\mathcal Y_A$.
\end{lemma}
\begin{proof}
The last covector $v$ dual to $w,Aw,A^2w,A^3w$ is uniformly
cyclic for $A^t$, by triangularity in reverse order. Under
$Y\mapsto Yv$ the matrices $P_0(A)(B^*)^{-1}$ therefore sweep
out a region of volume $\gg|\det B^*|^{-1}$, since
\[
 P_0(A)(B^*)^{-1}v=(B^*)^{-1}P_0(A^t)v .
\]
The symmetric matrices $H$ supply a fixed ball in each
six-dimensional fiber. The second assertion follows from
\eqref{eq:5.5}.
\end{proof}

For every tuple $\mathcal L$ of finite labels,
Corollary~\ref{cor:4.4} gives, uniformly in the real chart,
\begin{equation}\label{eq:5.7}
           \covol_A(\Gamma_{\mathcal L})\asymp d^{-4}=M^{-16}.
\end{equation}

\subsection{The number of orders of given index}

For $R_p=R\otimes\Z_p$ let $w_p(R)$ be the supremum of $1$ and
the numbers of labels containing the action of $R_p$ on $R_p^\#/R_p$,
as the last coordinate varies with nonsingular middle form. Put
$w(R)=\prod_p w_p(R)$. For maximal $R_p$ its image is itself a
label by Theorem~\ref{thm:3.1}, so $w_p(R)=1$.

For counts of orders of given index see Brakenhoff~\cite{Brakenhoff}
and Kaplan, Marcinek and Takloo-Bighash~\cite{KMTB}. We require a
uniform weighted estimate, and an unweighted one in rank five
for \S\ref{s:11}.

\begin{proposition}\label{prop:5.3}
Let $\OO_L$ be the maximal order of a sextic \'etale algebra $L$
over $\Q$. There is a multiplicative function $a$, independent
of $L$, such that
\[
 \sum_{\substack{R\subseteq\OO_L\\ [\OO_L:R]=m}}w(R)\le a(m),
 \qquad
 \sum_{m\ge1}\frac{a(m)}{m^{2-\eta}}<\infty
 \quad(0<\eta<1/9).
\]
For absolute constants $C_1,C_2$ we may take
\begin{equation}\label{eq:5.9}
 a(1)=1,\qquad
 a(p^k)=C_1(1+k)^{C_2}p^{2k-\max(2,\lceil 2k/9\rceil)}
 \quad(k\ge1).
\end{equation}
The bound $a(p^k)$ holds also for the weighted count in any
sextic \'etale $\Q_p$-algebra. In the maximal order of
any quintic \'etale $\Q_p$-algebra, the number of suborders of
index $p^k$ is at most
\begin{equation}\label{eq:unweighted}
                         C_1(1+k)^{C_2}p^k .
\end{equation}
\end{proposition}

\begin{proof}
Work over $\Z_p$ in rank $n=5$ or $6$. For each order $R$ of
index $p^k$ in the maximal order $\OO$, we average over integral
linear functionals on $R$. For each functional the orders will
be counted by isotropic subgroups of a finite group.

Write $\nu$ for the trace against a generator of the codifferent,
and $\vee$ for duality under $\nu(xy)$. Thus $\OO^\vee=\OO$,
and with $\vol\OO=1$ the functionals $\nu(q\,\cdot)$ integral on
$R$ have parameters $q\in R^\vee$ of volume $p^k$. For the
conductor $J=\{x:x\OO\subset R\}$ put
$p^f=[\OO:J]$ and $\delta=2k-f$.
Since $(\OO R^\vee)^\vee=J$, we have $\OO R^\vee=J^{-1}$.
A fixed positive proportion of $q\in R^\vee$ satisfy
\begin{equation}\label{eq:5.10}
 [J^{-1}:q\OO]\ll1,
 \qquad [J^{-1}:q\OO]=1\ \text{if }p>7 .
\end{equation}
We may also exclude any one proper submodule of $R^\vee$. Indeed
on each factor the projection contains a generator of the ideal.
Failure to generate therefore costs at most a proportion $1/p$.
For $p\le7$ exclude instead membership in $p^6J_i^{-1}$
on each factor $i$, of relative measure at most $p^{-6}$.
Now $6p^{-6}+p^{-1}<1$, and the indices allowed are bounded.
Since $R$ is a ring, $qR\subset R^\vee$. Computing indices in
$J^{-1}$ gives
\begin{equation}\label{eq:5.11}
 [R^\vee:qR]=p^\delta[J^{-1}:q\OO].
\end{equation}

\vspace{-.1in}
\paragraph{The weight in rank six.}
Write the pairing as $\lambda(xy)=\nu(q_0xy)$, with $q_0\in R^\vee$
invertible in the algebra. Its discriminant module
$\mathcal M\simeq R^\vee/q_0R$ has at most four generators, since
the unit and an element of value one span a unimodular plane.
The case $k=0$ follows from maximality, so assume $k>0$.

For $\mathcal M\ne0$ choose $q$ as in \eqref{eq:5.10} whose
image $v$ in $\mathcal M$ lies outside $p\mathcal M$. Then
$\mathcal D=\mathcal M/Rv\simeq R^\vee/(q_0R+qR)$ has at most
three generators and order $\ll p^\delta$ by \eqref{eq:5.11}.
Two self-adjoint $R$-linear maps agreeing on $v$ differ by a
map killing $Rv$ with image perpendicular to $Rv$, hence by
a symmetric pairing on $\mathcal D$ into $\Q_p/\Z_p$. If the
cyclic summands have orders $p^{b_1}\ge p^{b_2}\ge p^{b_3}$,
allowing trivial summands, there are
$p^{b_1+2b_2+3b_3}\le|\mathcal D|^2$ such pairings.
Each label containing the action consists of $R$-linear
self-adjoint maps by commutativity. Their union therefore has
at most $|\mathcal M|\,|\mathcal D|^2$ elements.
By Lemma~\ref{lem:3.7},
\begin{equation}\label{eq:5.12}
 w_p(R)\ll p^{2\delta},\qquad
 w_p(R)\ll p^3\quad\text{if }p>7,\ \delta=2 .
\end{equation}
Indeed in the latter case $|\mathcal D|\le p^2$, giving at
most $p^3$ pairings. The bounds also cover $\mathcal M=0$
since $p^\delta\gg1$ by \eqref{eq:5.11}. In particular the supremum
defining $w_p(R)$ is finite.

\vspace{-.1in}
\paragraph{An isotropic subgroup bound.}
Let $G_0$ be an abelian group killed by $p^a$, with at most $n-2$
generators and a perfect symmetric pairing into $\Q_p/\Z_p$.
The number of totally isotropic subgroups of order $p^h$ is
\begin{equation}\label{eq:5.14}
                   \ll (1+a)^4 p^{(n-5)h+\min(2h,a)}.
\end{equation}
For $h>0$ fix the lengths $b_1\ge\cdots\ge b_4\ge0$ of the cyclic
summands of the subgroup, padding with zeros. There are at most
$p^{(n-2)h}$ homomorphisms to $G_0$, and the source has
$\asymp p^{\sum_i(2i-1)b_i}$ automorphisms. Indeed there are
$p^{\sum_{i,j}\min(b_i,b_j)}$ endomorphisms, and invertibility
requires only invertible diagonal blocks modulo $p$ on summands
of equal length.

For $b=b_1>0$, requiring the first image $x$ to be isotropic of
order $p^b$ saves a factor $p^{(2b-a)_+}$ up to a constant.
Assume $2b>a$. By perfectness some cyclic generator $e$ of order
$p^r$, $r\ge b$, has $(x,e)$ of order $p^b$. Fix the other
coordinates and one solution $x$. Any other solution
$x+p^{r-b}ze$ with $z\bmod p^b$ satisfies
\[
 z\big(2p^b(x,e)+p^r(e,e)z\big)\equiv0\pmod{p^{2b-r}},
\]
using lifts of the pairings to $\Q_p$. For odd $p$ the two factors
cannot both vanish modulo $p$, so this gives at most two classes
modulo $p^{2b-r}$. At $2$ group solutions by the
$e$-coordinate divided by $2^{r-b}$ modulo four, taking one $x$
per class. Then $4\mid z$ and the second factor has valuation one, giving
boundedly many classes. Thus there are $O(p^{r-b})$ choices for
$z$, proving the saving since $r\le a$.

Dividing by the automorphism count gives exponent at most
$(n-2)h-(3h-2b)-(2b-a)_+=(n-5)h+\min(2b,a)$.
Since $b\le h$, summing over types proves \eqref{eq:5.14}.
For $h=0$ the assertion is immediate.

\vspace{-.1in}
\paragraph{Counting the orders.}
Count pairs $(R,q)$ with $q$ as in \eqref{eq:5.10}. Put
\[
 I=q^{-1}\OO\cap\OO,\quad U=R+I,\quad
 p^g=[\OO:I],\quad p^j=[\OO:U],\quad p^a=\exp(\OO/I).
\]
Since $I^{-1}=q\OO+\OO$, we have $J\subset I$ with $[I:J]\ll1$.
Thus $g=f+O(1)$, $j=k+O(1)$ with equality for $p>7$,
and $[U:R]\ll1$ leaves boundedly many $R$ per $U$.

On $\OO/I$ the pairing $\nu(qxy)$ modulo $\Z_p$ is perfect by
definition of $I$, and $U/I$ is totally isotropic since
$\nu(qR^2)\subset\Z_p$ and $qI\subset\OO$. The unit generates a
subgroup $C$ of order $p^a$, as $I$ is an ideal. Put
\[
 G_0=C^\perp/C,\quad H_0=(U/I)/C,\qquad
 s=\log_p|G_0|=g-2a,\quad h=\log_p|H_0|=g-a-j .
\]
If $a>0$, pairing $1$ with an element giving $p^{-a}$ splits
off a nonsingular block of type $(p^a,p^a)$ with orthogonal
complement $G_0$. Thus $G_0$ has at most $n-2$ generators, also
clear for $a=0$. Its totally isotropic subgroup $H_0$ determines
$U$, and $2h\le s$ gives $g\le2j\le2k$.

For fixed $I,j$ apply \eqref{eq:5.14} for each admissible $q$.
Since $I^{-1}/\OO$ is dual to $\OO/I$, the condition $\nu(q)\in\Z_p$
cuts the volume of $I^{-1}$ to $p^{g-a}$. Dividing by the volume
$\gg p^k$ per order leaves a factor $O(p^{g-a-k})\ll p^h$.
There are polynomially many choices of $I,j$ in $1+k$, since
$g\le2k$ and $\OO$ has at most $n$ prime ideals. In rank five
the exponent is at most $h+a=g-j\le k$, proving \eqref{eq:unweighted}.

In rank six put $\delta'=2j-g\ge0$. We may replace $\delta$
by $\delta'$ in \eqref{eq:5.12} since they differ by a bounded
amount only at $p\le7$. Now $j=a+h+\delta'$ and
$2h+\delta'=s\le4a$. By \eqref{eq:5.14} and \eqref{eq:5.12}
the weighted exponent is at most
\[
 2h+\min(2h,a)+2\delta'=2j-\max(2a-2h,a)\le2j-2j/9.
\]
Indeed $j\le5a-h$, and $\max(2a-2h,a)\ge(10a-2h)/9$.
Since $j\le k$, taking integral parts gives \eqref{eq:5.9}
for $a\ge2$. For $p\le7$ a factor $p^2$ is bounded.

It remains to save two powers of $p$ when $p>7$ and $a=1$.
Then $j=k$ and $G_0$ is a nonsingular quadratic space of
dimension $s\le4$. It has $O(p^{h(s-1-h)})$ totally isotropic
$h$-planes. Indeed for $h>0$ the first basis vector is nonzero
and isotropic and the rest lie in its orthogonal complement,
giving $O(p^{h(s-1)})$ choices before division by $|\GL_h(\F_p)|$.
Including the factor $p^h$ and the weight gives exponent
$h(s-h)+2\delta\le2k-2$ since $s=2h+\delta\le4$ and
$k=1+h+\delta$, except when $(h,\delta)=(1,2)$. In that case
the second bound in \eqref{eq:5.12} saves the remaining power.

Finally the local estimates multiply since the completions determine
the order. For $0\le\eta<1/9$, grouping $k\ge1$ according to
$v=\max(2,\lceil 2k/9\rceil)$ gives
\begin{equation}\label{eq:5.sievelocal}
 \sum_{k\ge1}\frac{a(p^k)}{p^{k(2-\eta)}}
 \ll\sum_{v\ge2}(1+v)^{C_2+1}p^{-v(1-9\eta/2)}
 \ll_\eta p^{-2+9\eta}.
\end{equation}
The Euler product therefore converges.
\end{proof}

\subsection{The multiplicity of an order}

Fix the five scales of \S\ref{s:4} and take $\tau=\kappa^{-1}$ with
$\kappa\ge1$ in \eqref{eq:5.2}. We count
\[
 (B,\mathcal L,A,\sigma),\qquad
 \sigma\in\Gamma_{\mathcal L}\cap\cP_B,\quad
 \|\sigma\|_A\le \kappa^{-1},
\]
with $A$ a selected real chart. Each quadruple determines a ring
and a basis modulo shears by Theorem~\ref{thm:spinorpoints}.
To sum over orders we need an exponent less than two in the
volume ratio $K$ below.

\begin{proposition}\label{prop:5.4}
Let $R$ be a fixed order in a sextic \'etale algebra, and set
\[
 D_R=|\disc R|,\qquad K=V/\sqrt{D_R},\qquad
 \mathcal B=T\prod_{i=1}^4\max(1,\kappa/t_i).
\]
If $R$ occurs then $K\gg1$. The number of quadruples giving an
order isomorphic to $R$ is
\begin{equation}\label{eq:5.15}
 \ll w(R)\mathcal B K^{16/9}.
\end{equation}
\end{proposition}
\begin{proof}
Identify each occurrence with $R$, choose \eqref{eq:5.3}, and write
$F=R\otimes\R=\R^r\times\C^s$, using real and imaginary parts
at the complex places. Regard $\Pi$ as a matrix in these coordinates
and put $\Xi=\Pi\mathbb B_6$. Then
\begin{equation}\label{eq:5.16}
 |\det\Pi|=2^{-s}/K,\qquad \|\Pi\|\ll1,\qquad
 K\gg1,\qquad\|\Pi^{-1}\|\ll K .
\end{equation}
Indeed changes of lifts have determinant one, an integral basis
has absolute determinant $2^{-s}\sqrt{D_R}$, and the embeddings
of each column of $\Pi$ are eigenvalues of a bounded multiplication
matrix. We count bases giving comparable ellipsoids, then average
over trace pairings to count the ellipsoids and charts together.

\vspace{-.1in}
\paragraph{Counting bases modulo shears.}
Fix one $\Pi$. Modulo scalars the elements of $R$ have coordinates
$\big((m_j+nb_j)L_j\big)_{j=1}^4,\ nN$ with $m_j,n\in\Z$,
for fixed $b_j\in\R$ coming from an integral last vector.
If another ellipsoid is comparable to $\Xi$ up to fixed dilations,
its $i$th unscaled middle vector has norm $O(L_i)$ in these
coordinates. Choosing $n$ first gives
$O((1+L_i/N)\prod_j(1+L_i/L_j))$ possibilities. The product
over $i$ is $O(\mathcal B)$ since $L_i/N=\kappa/t_i$. There are at
most two completions modulo shears, one per sign of $\lambda$.
Each determines $B$, the projected point and the action on the
discriminant module, leaving at most $w(R)$ label tuples.

\vspace{-.1in}
\paragraph{Averaging trace forms.}
On the hyperplane $\Tr q=0$ in $F$ use Euclidean measure.
Write $e_0$ for the first coordinate vector and put
\[
 Q_q(x,y)=\Tr(qxy),\quad G'=\Pi^tQ_q\Pi,\quad v=G'e_0,\quad
 A_0=\max_i|q_i|,\quad F_q=|\Nm q|.
\]
A complex absolute value occurs twice in the norm. For each
$\Pi$ a set of $q$ of measure $\gg K$ satisfies
\begin{equation}\label{eq:5.17}
 \begin{aligned}
 &\|G'\|\ll1,\qquad \|v_W\|\gg1,\qquad
       |\det G'|\asymp F_q/K^2,\qquad F_q\ll K^2,\\
 &1\ll |q_i|\ll K,\qquad
       \|\Pi^{-1}\|\ll A_0,\qquad Q_q^{-1}\mathbb B_6\subset C\Xi ,
 \end{aligned}
\end{equation}
where $v_W$ denotes the four middle coordinates of $v$ and $C$ is
absolute.

Let the last five coordinates of $v$ vary in a unit cube about
zero. The map $q\mapsto v$ is trace duality followed by $\Pi^t$,
with absolute determinant $\asymp K^{-1}$ also on the hyperplane
since $v_0=\Tr q$. The entries of $G'$ are bounded by the
multiplication table and $v$, and its determinant follows from
the blocks of $Q_q$.

On each factor $i$ take a real coordinate vector $e$ maximizing
$A_i'=\|\Pi^{-1}e\|$. Its norm modulo $\R e_0$ is comparable,
since $\|\Pi^{-1}e-be_0\|\le u$ implies $\|e-b1\|\ll u$, hence
$|b|\ll u$ by looking at another factor. The linear form
$v^t\Pi^{-1}e=\Tr(qe)$ on our cube thus has norm $\asymp A_i'$.
Avoiding thin slabs for these forms and one middle coordinate
leaves a positive proportion with $|q_i|\asymp A_i'$ and
$\|v_W\|\gg1$. Now $1\ll A_i'\ll K$ by \eqref{eq:5.16}, and
$Q_q^{-1}$ on factor $i$ has norm $O(1/|q_i|)$, giving
$\|\Pi^{-1}Q_q^{-1}\|\ll1$ as required.

On any fixed dyadic ranges of the $|q_i|$, the measure of the
possible $q$ in the hyperplane is
\begin{equation}\label{eq:5.18}
 \ll F_q/A_0.
\end{equation}
Indeed the trace equation eliminates the real part of a largest
component, even when all the factors are complex.

\vspace{-.1in}
\paragraph{The real charts for a fixed trace form.}
Fix $q$, a family of mutually comparable ellipsoids, and a basis
of $R/\Z$ modulo shears. Count only those charts for which
\eqref{eq:5.17} holds. We claim that their number is
\begin{equation}\label{eq:5.19}
 \ll(K^2/F_q)^2.
\end{equation}
Take one contributing basis $\Pi$ as reference. For $u\in\R^6$
let $L_u$ denote multiplication by the element with coordinates
$u$ in that basis. Extend any $Y\in\mathcal Y_A$ by zero on the
first and last coordinates. Then in the reference basis
\begin{equation}\label{eq:5.20}
 \|YG\|\ll1,\qquad
 \|L_uY-YL_u^t\|\ll1\quad(\|u\|\le1).
\end{equation}
First use the basis belonging to the chart itself. For
$Y=A(B^*)^{-1}$ the middle block of the second inequality follows
from \eqref{eq:5.4} and self-adjointness of the middle blocks of
multiplication. The same follows for $P_0(A)(B^*)^{-1}$ by the
commutator identity for powers, and adding $H$ changes the bound by
a fixed factor. For the off-diagonal blocks, let $J$ denote the
hyperbolic block on the complementary plane $W'$. Then
$GL_u=L_u^tG$ gives
\[
 (L_u)_{W',W}Y=J^{-1}(L_u)_{W,W'}^t B^*Y,
\]
where $Y$ on either side denotes its middle block. The right side
is bounded since both $L_u$ and $B^*Y$ are bounded.

Any other contributing basis has the form $\Pi D$ with
$D,D^{-1}$ bounded by comparability. Since the bases agree modulo shears,
\eqref{eq:2.5} gives
$D(0,x,0)=(-B^*(b,x),x,0)$, where $b$ is the middle part
of the last column of $D$ and hence is bounded.
Transporting the second bound to the reference basis replaces
$Y$ by $DYD^t$ and $u$ by $Du$. Since $B^*Y$ is bounded, so is
$DYD^t-Y$, giving \eqref{eq:5.20}.

Rotate $W$ so that its first axis is along $v_W$. Since
$\|v_W\|\gg1$ and $\|B^*Yv\|\ll1$, the first column of the
middle block of $Y$ ranges over a set of volume
$O(|\det B^*|^{-1})$. Fix this column. A difference $E_1$ of
two such matrices satisfies $E_1v=0$. Thus for $\|u\|\le1$,
\[
 E_1 G'u=E_1 L_u^t v=(E_1L_u^t-L_u E_1)v=O(1)
\]
by \eqref{eq:5.20}, since $G'$ is a trace form and $v=G'e_0$.
The remaining symmetric three-by-three block $E_2$ therefore
satisfies $\|E_2 G_*\|\ll1$, where $G_*$ consists of the
corresponding three rows of $G'$. The singular values
$\lambda_1\ge\lambda_2\ge\lambda_3>0$ of $G_*$ satisfy
$\lambda_1\ll1$ and $\lambda_1\lambda_2\lambda_3\gg F_q/K^2$
by bounding the other rows in $\det G'$. In an orthonormal
eigenbasis of $G_*G_*^t$ we have
$|(E_2)_{ij}|\ll1/\max(\lambda_i,\lambda_j)$ by symmetry.
The six independent ranges thus have product
\[
 \ll\lambda_1^{-3}\lambda_2^{-2}\lambda_3^{-1}
 \le(\lambda_1\lambda_2\lambda_3)^{-2}.
\]
Integrating over the first column gives total volume
$\ll|\det B^*|^{-1}(K^2/F_q)^2$. Disjointness and
Lemma~\ref{lem:5.2} give \eqref{eq:5.19}.

\vspace{-.1in}
\paragraph{The ellipsoids for a fixed trace form.}
Fix $q$. To count ellipsoids up to comparability, take an
orthonormal basis beginning in the directions of $1,Q_q1$,
orthogonal since $\Tr q=0$. On their common perpendicular $U$ put $D_0=\Xi\cap U$.
We have
\[
 Q_q=\begin{pmatrix}
 0&b&0\\ b&c&w^t\\ 0&w&\widetilde Q
 \end{pmatrix},\qquad b\asymp A_0 .
\]
Let $e_1,e_2$ be the first two unit vectors of this basis. Since
$\Xi$ and $Q_q(1,\Xi)$ are bounded, the first two coordinates on
$\Xi$ are $O(1)$ and $O(1/A_0)$, respectively. Conversely $\Xi$
contains $1$ and a ball of radius $\gg1/A_0$ by \eqref{eq:5.17}.
Subtracting these two components from any point of $\Xi$ thus
leaves a point in a bounded dilate of $D_0$. Hence
\[
 \Xi\asymp [-1,1]e_1+[-A_0^{-1},A_0^{-1}]e_2+D_0,\qquad
 \vol D_0\asymp A_0/K.
\]
The $U$-block of $Q_q^{-1}$ is $\widetilde Q^{-1}$.
Projecting $Q_q^{-1}\mathbb B_6\subset C\Xi$ onto $U$ thus gives
$\widetilde Q^{-1}\mathbb B_4\subset C' D_0$. Also
$|\det\widetilde Q|\asymp F_q/A_0^2$. Hence the semiaxes
$a_1\ge\cdots\ge a_4$ of $\mathcal E=\widetilde QD_0$ satisfy
\begin{equation}\label{eq:5.22}
 1\ll a_4\le a_1\ll A_0,\qquad
 \prod_i a_i\asymp\frac{F_q}{A_0K},\qquad
 |x^t\widetilde Q^{-1}x|\ll1\quad(x\in\mathcal E).
\end{equation}

For fixed dyadic ranges of the semiaxes the number of orientations
up to bounded comparability is
\begin{equation}\label{eq:5.23}
 \ll\frac{a_1^3a_2}{a_3a_4^3}\min\left(1,\frac{A_0}{a_1^2}\right)
 \ll \frac{F_q}{K}\min\left(1,\frac{a_1^2}{A_0}\right).
\end{equation}
Indeed, attach to $\mathcal E$ the matrices with columns
$x_i\in\mathcal E$, $\|x_i\|\ll a_i$, and $|\det(x_i)|\gg\prod_i a_i$.
After mapping $\mathcal E$ to the unit ball such a matrix and its
inverse are bounded. Thus a maximal family with disjoint sets of
matrices suffices. In principal coordinates vary entry $ji$ about
$\delta_{ij}a_i/2$ by at most $c\min(a_i,a_j)$ with $c>0$ small.
This gives volume $\gg\prod_i a_i^{2i-1}$ per ellipsoid.
The total available volume is
$\ll(\prod_i a_i)^4\min(1,A_0/a_1^2)$. Indeed $\|x_1\|\asymp a_1$,
so in an eigenbasis of $\widetilde Q$ some partial derivative of
$x_1^t\widetilde Q^{-1}x_1$ has absolute value $\gg a_1/A_0$.
Integrate first in that coordinate using \eqref{eq:5.22}.
Division gives the first bound. The second follows since
$a_1^3a_2/(a_3a_4^3)\ll a_1^2\prod_i a_i$ by \eqref{eq:5.22}.

\vspace{-.1in}
\paragraph{Integration.}
For any finite set of quadruples, integrate the count satisfying
\eqref{eq:5.17} over $q$ and divide by the measure $\gg K$ per
quadruple. For fixed dyadic ranges of $|q_i|$ and $a_i$, after
removing $w(R)\mathcal B$ for labels and bases,
\eqref{eq:5.18}, \eqref{eq:5.19} and \eqref{eq:5.23} give
\[
 \ll\frac{F_q}{A_0K}\left(\frac{K^2}{F_q}\right)^2
     \frac{F_q}{K}\min\left(1,\frac{a_1^2}{A_0}\right)
 =\frac{K^2}{A_0}\min\left(1,\frac{a_1^2}{A_0}\right).
\]
To sum, fix instead the dyadic ranges of $A_0/|q_i|$ and
$a_2,a_3,a_4$. Their product, counting complex places twice, is
$D=A_0^6a_2a_3a_4/F_q$, so $a_1\asymp A_0^5/(KD)$ by
\eqref{eq:5.22}. Thus each dyadic $A_0$ determines the original
ranges up to bounded multiplicity. Splitting at $A_0=(KD)^{2/9}$
gives two geometric series,
\[
 \sum_{A_0\ {\rm dyadic}}
    \min\left(\frac{K^2}{A_0},\frac{A_0^8}{D^2}\right)
      \ll K^{16/9}D^{-2/9}.
\]
Each factor of $D$ is bounded below by a positive constant, so
the remaining dyadic sums converge. This proves \eqref{eq:5.15}.
\end{proof}

\subsection{Summation over orders}

\begin{theorem}\label{thm:5.5}
Let $N_\kappa$ count the above quadruples with \'etale rational algebra.
Suppose there are at most $C_*Y$ sextic fields up to isomorphism
of absolute discriminant at most $Y$ for $1\le Y\le C_0X/\kappa^{12}$,
where $C_0$ is a sufficiently large absolute constant. Then
\begin{equation}\label{eq:5.24}
 \frac{N_\kappa}{T}\ll X\kappa^{-8}
   \left(\prod_{i=1}^4\max(\kappa^{-1},t_i^{-1})\right)
     \left(C_*+(1+\log(2\kappa\rho))^2\right).
\end{equation}
The term with $C_*$ bounds the contribution of fields. The other
term bounds the contribution of all proper products of fields
unconditionally.
\end{theorem}

\begin{proof}
Put $L=R\otimes\Q$ and $m=[\OO_L:R]$. For each dyadic $K\gg1$
we have $|\disc\OO_L|=D_R/m^2\le Y$ with
$Y\asymp V^2/(mK)^2$ in the range of our hypothesis by
\eqref{eq:5.16}. Thus Propositions~\ref{prop:5.3} and~\ref{prop:5.4}
give a field contribution
\[
 \ll C_* \mathcal B V^2
 \sum_{K\ {\rm dyadic}}K^{-2/9}
 \sum_{m\ge1}\frac{a(m)}{m^2}
 \ll C_* \mathcal B V^2.
\]
There are $O(Y(1+\log Y)^2)$ proper products, by the linear bounds
through degree five~\cite{Quartic,Quintic,DH} and dyadic summation
over all but one of the at most three factors of degree at least two.

For such a product take a nontrivial idempotent $e\in\OO_L$.
Then $me\in R$ is nonscalar and $\|\Pi^{-1}(me)\|\ll mK$
by \eqref{eq:5.16}. The coordinates modulo scalars in the proof
of Proposition~\ref{prop:5.4} give $\min(L_1,N)\ll mK$, whence
\[
 \sqrt X\le\max(P,P_4)^5\ll(mK\kappa^2\rho)^5,\qquad
 (1+\log Y)^2\ll_\eta(1+\log(2\kappa\rho))^2(mK)^\eta .
\]
Both sums converge for $0<\eta<1/9$. The result follows
from $\mathcal B V^2/T=X\kappa^{-8}\prod_i\max(\kappa^{-1},t_i^{-1})$.
\end{proof}

If $P\ge P_4$ and $1\le \kappa\le M$, the product in \eqref{eq:5.24}
is at most $\kappa^{-1}$ since $t_1\ge M$. If $P\le P_1$, it is $1/d$,
and varying the hyperplane will supply $\gg T/d$ bases per field.

\begin{corollary}\label{cor:allorders}
Let $\mathcal F$ be a family of sextic fields, up to isomorphism,
with at most $CY$ members of absolute discriminant at most $Y$
for $1\le Y\le X$. For $J_0\ge1$ and $0<\eta<1/9$,
\[
 \sum_{L\in\mathcal F}
 \sum_{\substack{R\subseteq\OO_L,\ |\disc R|\le X\\
                 [\OO_L:R]\ge J_0}} w(R)
 \ll_\eta CX J_0^{-\eta}.
\]
For any prime $p$ we have
\begin{equation}\label{eq:5.sieveprime}
 \sum_{L\in\mathcal F}
 \sum_{\substack{R\subseteq\OO_L,\ |\disc R|\le X\\
                 p\mid[\OO_L:R]}} w(R)
 \ll CX/p^2.
\end{equation}
Thus the total weight for nonmaximality at some $p>z$ is
$O(CX/z)$ for $z\ge1$.
\end{corollary}
\begin{proof}
Since $|\disc L|\le X/m^2$ at index $m$, the weight is at most
$CXa(m)/m^2$ by Proposition~\ref{prop:5.3}. For $m\ge J_0$
use $m^{-2}\le J_0^{-\eta}m^{-2+\eta}$ and sum. For $p\mid m$
the local factor at $p$ is $O(p^{-2})$ by \eqref{eq:5.sievelocal}
with $\eta=0$. Finally sum over $p>z$.
\end{proof}

\subsection{The choice of bases for a sextic field}\label{s:bases}

For a sextic field $L$ with $|\disc L|\asymp X_0$, project
$\OO_L$ orthogonally modulo $\R$ in embedding coordinates.
The resulting rank-five lattice has minimum $\gg1$, since
otherwise rounding off the scalar component gives a nonzero
algebraic integer with all conjugates of absolute value below
one. Reduce as in \S\ref{s:reduction}. The orthogonal lengths
satisfy $r_{i+1}\ge\sqrt3\,r_i/2$, so we may take nondecreasing
dyadic $P_i\asymp r_i$. Integral lifts $x_i$ with bounded scalar
components give a basis $1,x_1,\ldots,x_5$ for which
$(1,x_1/P_1,\ldots,x_5/P_5)$ and its inverse are bounded.
Thus $X\asymp X_0$.

The hyperplane spanned by $x_1,\ldots,x_4$ modulo scalars misses
the six points by conjugacy. Leaving a vector of largest scale
last gives $\|\lambda\|\ll1/P$. Hence $B$ is nonsingular and
$|B_{ij}|=|\lambda(x_ix_j)|\ll P_iP_j/P$. The orthogonal lifts
\[
 u_i=x_i-\lambda(x_ix_5)1\quad(1\le i\le4),\qquad
 h=x_5-\tfrac12\lambda(x_5^2)1
\]
preserve the normalized bounds since the corrections are
$O(P_i)$ and $O(P)$, respectively.

Our \emph{original bases} of $L$ are given modulo integral shears
by fixing the last vector and replacing $u_i$ by
$u_i+\sum_{j<i}n_{ij}u_j$ for integers $|n_{ij}|\le P_i/P_j$.
These $\asymp T$ changes and their inverses are bounded in the
normalized coordinates. By Lemma~\ref{lem:5.1} and
Theorem~\ref{thm:spinorpoints} they give $\gg T$ distinct integral points
of bounded norm in the selected charts, since $|\Aut L|\le6$.
Weighting each by $1/T$ gives total weight $\gg1$ per field.

For a primitive field we shall also use the bounds
\begin{equation}\label{eq:generatorbounds}
               X^{1/30}\ll P_1,\qquad P\ll P_1^5.
\end{equation}
Indeed $x_1$ generates the field. Its polynomial discriminant
is $O(P_1^{30})$ and is a nonzero multiple of the field
discriminant. Also its powers of degrees one through five are
independent modulo scalars and have lengths $O(P_1^5)$.
Projection off the first four reduced directions gives the
second bound.

\section{Counting the quaternary forms}\label{s:6}

We count the quaternary forms $B$ with the multiplicities
arising from their finite labels and their real charts. In
particular we need a bound for the contribution of forms with
large third Smith divisor, uniformly in the shape of the box.

For an integral matrix $A$ denote by $D_j(A)$ the nonnegative gcd
of its $j$-rowed minors, with $D_0(A)=1$. When $A$ is nonsingular
its Smith divisors are $s_j(A)=D_j(A)/D_{j-1}(A)$. Write
$\sigma_j$ for the singular values in decreasing order. We recall
that $\|\bigwedge^j A\|=\prod_{i\le j}\sigma_i(A)$ is comparable
in fixed dimension to the largest absolute value of a $j$-rowed minor.

Let $\alpha\ge\beta\ge\gamma\ge1$, and put
\[
 D=\diag(\alpha,\beta,\gamma,1),\qquad B^\circ=DBD,\qquad
 (U,V,W,L)=(\sigma_i(B^\circ))_{i=1}^4 .
\]
For $H\ge1$ and nonsingular integral symmetric $B$ of size four put
\begin{equation}\label{eq:6.1}
 \mathcal W(B)=C^{\omega(s_3(B))}D_1(B)D_2(B)D_3(B),
 \qquad \mathcal R_H(B)=\frac{H^6}{U^3V^2W},
\end{equation}
where $\omega(m)$ denotes the number of distinct prime factors of $m$.
Since $D_1D_2D_3=s_1^3s_2^2s_3$, Lemma~\ref{lem:3.7} shows that
$\mathcal W(B)$ bounds the number of tuples of finite labels for
a suitable absolute $C$.
If $B^*=B^\circ/H$ has bounded norm, the number of selected
real charts is $O(\mathcal R_H(B))$. Indeed each of the disjoint
sets of Lemma~\ref{lem:5.2} has volume $\gg H^4/(UVWL)$, and on
their union $\|YB^*\|\ll1$. In an orthonormal eigenbasis ordered
by decreasing absolute eigenvalue, symmetry gives
$|Y_{ij}|\ll H/\sigma_i(B^\circ)$ for $i\le j$. The containing box
has volume $\ll H^{10}/(U^4V^3W^2L)$, proving the assertion.

\begin{proposition}\label{prop:6.1}
For $H,C,D_0\ge1$ we have, uniformly in $\alpha,\beta,\gamma$,
\begin{equation}\label{eq:6.2}
 \sum_{\substack{U\le H\\s_3(B)\ge D_0}}\mathcal W(B)\mathcal R_H(B)
 \ll_{C,\eps} \frac{H^{10}D_0^{-1+\eps}}{(\alpha\beta\gamma)^5}
  + \frac{H^{9+\eps}}{\alpha^2\beta^{3/2}\gamma^5},
\end{equation}
where $B$ runs over nonsingular integral symmetric matrices of size four.
\end{proposition}

For $d=s_3(B)\le W/\alpha^2$ we use volume in each residue class
modulo $d$. For larger $d$ we pass from four variables to three,
and then to two, by counting completions of a symmetric matrix.
The same divisibility of minors will give the saving at both steps.

\subsection{The volume estimate}

For $u_1\ge\cdots\ge u_n>0$, we have
\begin{equation}\label{eq:6.3}
 \vol\{A\in\Sym_n(\R):\sigma_i(A)\le u_i\ (1\le i\le n)\}
 \ll_n\prod_{i=1}^n u_i^{n+1-i}.
\end{equation}
Indeed, order the eigenvalues $\lambda_i$ by decreasing absolute
value. At a diagonal matrix the infinitesimal rotation in the
$ij$-plane contributes a factor $|\lambda_i-\lambda_j|$ to the
Jacobian in spectral coordinates. By orthogonal invariance the
Jacobian is thus proportional to $\prod_{i<j}|\lambda_i-\lambda_j|$.
Bound each factor by $2u_i$ and integrate over $|\lambda_i|\le u_i$
and the compact orthogonal group.

We next average the finite weight. For $d\ge1$ there is a
nonnegative function $f_d$ on
$\Sym_4(\Z/d\Z)$ such that
\begin{equation}\label{eq:6.5}
 \mathcal W(B)=f_d(B\bmod d)\quad\text{if }s_3(B)=d,\qquad
 d^{-10}\sum_{B\bmod d} f_d(B)\ll_{C,\eps}d^{-2+\eps}.
\end{equation}
For $p^a\Vert d$ put $t_j=\#\{i:p^j\mid s_i(B)\}$ for $1\le j\le a$,
using any nonsingular lift. Smith reduction modulo $p^a$ gives
independence of the lift.
Use the local weight $Cp^{\sum_{j=1}^a\binom{t_j}{2}}$
if $t_a\ge2$, zero otherwise, and multiply over $p\mid d$.
Indeed the valuation of $D_1D_2D_3$ is the sum over all pairs
of Smith divisors of the smaller valuation. When $s_3(B)=d$,
at most one divisor has valuation greater than $a$, so the
weight gives exactly the required $p$-part and the factor $C$.

The proportion of matrices with a given sequence is
$\ll p^{-\sum_j t_j(t_j+1)/2}$ with an absolute constant.
In dimension $r\le4$ a symmetric form over $\F_p$ has nullity
at least $t$ with probability $O(p^{-t(t+1)/2})$, by summing
over the $O(p^{t(r-t)})$ possible $t$-planes in its radical and
counting forms on the quotient. For $t=r$ the probability is
exactly $p^{-r(r+1)/2}$. Given a reduction of nullity $t$, lift
a basis splitting off a nonsingular block. Conditional on the
other blocks, the Schur complement divided by $p$ is uniform
symmetric of size $t$ modulo the next lower power of $p$, since
the last block is uniform in its residue class. Its Smith exponents
are the positive exponents diminished by one, truncated at that
lower power. Iteration costs a constant only at a strict drop in
dimension, hence at most four times. This works also for $p=2$.
After multiplication by the weight the exponent is $-\sum_j t_j$.
If the values four and three occur $x$ and $y$ times respectively,
this is $-2a-2x-y$. Summing the two geometric series gives
$O_C(p^{-2a})$. The Chinese remainder theorem now gives \eqref{eq:6.5}.

For $d=s_3(B)\le W/\alpha^2$, group $U,V,W$ in dyadic ranges
of sizes $u,v,r$, and impose $d\ge D_0\ge1$.
In each residue class modulo $d$ the boxes about $B^\circ$
with side lengths $dD_{ii}D_{jj}$ in the independent entries
have disjoint interiors and volume $d^{10}(\alpha\beta\gamma)^5$.
Each singular value varies by $O(\alpha^2d)=O(r)$ within a box.
Since $L\le W$, the volume available to these boxes is
$\ll u^4v^3r^3$ by \eqref{eq:6.3}. Multiplying by the real weight
and summing over residue classes by \eqref{eq:6.5} gives
\[
 \ll_{C,\eta}\frac{H^6}{(\alpha\beta\gamma)^5}\,
      uvr^2d^{-2+\eta}.
\]
Summing over dyadic $u,v,r\ll H$ and over all integers $d\ge D_0$,
with $0<\eta<\min(1,\eps)$, gives the first term of \eqref{eq:6.2}.

\subsection{Completing an integral symmetric matrix}

Let $Y$ in this subsection denote a nonsingular integral symmetric
matrix of size $n=3$ or $4$. Put $E=\diag(a_1,\ldots,a_n)$ with
$a_1\ge\cdots\ge a_n=1$, and $Y^\circ=EYE$. Consider the
$3^{n-1}$ bases
\[
 e_i+\lceil a_1/a_i\rceil y_i e_1\quad(2\le i\le n),\qquad
 e_1,\qquad y_i\in\{-1,0,1\},
\]
with the indicated vectors taken in order. In such a basis write
\[
 Y'=\begin{pmatrix}A&v\\v^t&z\end{pmatrix},\qquad
 A^\circ=E'AE',\quad E'=\diag(a_2,\ldots,a_n).
\]
The full matrix $Y'$ scaled on both sides by $\diag(E',a_1)$ is
obtained from $Y^\circ$ by a congruence bounded together with its
inverse.

\begin{lemma}\label{lem:6.2}
At least one of the indicated bases satisfies
\begin{equation}\label{eq:6.6}
 \sigma_i(A^\circ)\asymp\sigma_i(Y^\circ)\qquad(1\le i<n),
\end{equation}
with absolute constants. For such a basis fix $A$ and the divisors
$k=D_{n-3}(Y)$ and $m=D_{n-1}(Y)$. Put
\[
 j=D_{n-3}(A),\quad s=D_{n-2}(A),\quad g=\gcd(m,s),\quad q=m/g,
 \quad u_+=\sigma_1(A^\circ),\quad u_-=\sigma_{n-1}(A^\circ).
\]
Then $m\mid\det A$ and the completions satisfying \eqref{eq:6.6} obey
\begin{equation}\label{eq:6.7}
 k\#\{v\}\ll \frac{|\det A|j}{q\sqrt g}
   \left(\frac{a_2}{a_1}\right)^{n-2}
   +\left(\frac{u_+}{a_1}\right)^{n-3},\qquad
 \#\{z\text{ for fixed }v\}\ll 1+\frac{u_-}{a_1^2q}.
\end{equation}
\end{lemma}

\begin{proof}
Put $b_i=(a_i/a_1)\lceil a_1/a_i\rceil$, so $1\le b_i<2$.
Then $\det A^\circ$ is the adjugate quadratic form of $Y^\circ$
at $(1,-b_2y_2,\ldots,-b_ny_n)$, by expansion in complementary
minors. Interpolation on the indicated grid yields
$|\det A^\circ|\gg\|\adj(Y^\circ)\|$ for at least one choice, since
the coefficients of the quadratic polynomial recover the entries of
the adjugate with bounded multipliers. Each singular value of the
restriction is at most a constant times the corresponding singular
value of $Y^\circ$. Taking the product gives all the reverse bounds
in \eqref{eq:6.6}.

We have $m\mid\det A$. The key observation is that the square
of every $(n-2)$-rowed minor of $(A\mid v)$ is divisible by $g$.
Indeed, for the symmetric matrix $F=\bigwedge^{n-2} Y'$ we have
$D_2(F)=km$ by taking the exterior power of the Smith form.
In fact the first two Smith divisors of $F$ are $k s_{n-2}(Y)$
and $k s_{n-1}(Y)$. If $I$ omits the last index then $s\mid F_{II}$,
whence
\[
                  F_{IJ}^2\equiv F_{II}F_{JJ}\equiv0\pmod g .
\]
Thus $\ell=\prod_{p^e\parallel g}p^{\lceil e/2\rceil}\ge\sqrt g$
divides all these minors.

Take $P,Q$ unimodular with $PAQ$ in Smith normal form. The minors
of orders $n-1,n-2,n-3$ of $(PAQ\mid Pv)$ give
\[
 q\mid(Pv)_{n-1},\qquad \ell\mid j(Pv)_{n-2},\qquad
 k\mid(Pv)_1\quad(n=4\text{ only}),
\]
using the initial diagonal entries for the other columns.
These conditions define a lattice of index at least $q\ell k/j$
containing $A\Z^{n-1}$, since the same divisibilities hold on $A$.
Hence $A^{-1}v$ lies in a lattice containing $\Z^{n-1}$ with index
at most $J=|\det A|j/(q\ell k)$. By Cramer's rule
$\|a_1(E')^{-1}A^{-1}v\|\ll1$, since the numerators for
$(A^\circ)^{-1}(a_1E'v)$ are minors of the scaled matrix, hence
$O(|\det A^\circ|)$ by \eqref{eq:6.6}. Thus $\|A^{-1}v\|\ll a_2/a_1$.

If these points span a space of dimension $b\ge n-2$, their number
is $O(J(a_2/a_1)^b)$. Indeed the lattice in their span has
covolume at least $1/J$, since its integral sublattice has
covolume at least one and index at most $J$. Its last minimum
is $O(a_2/a_1)$, so the bound follows by counting fundamental
domains. Otherwise $v=0$ for $n=3$,
and for $n=4$ the columns $v\in k\Z^3$ lie on a line and have
length $O(u_+/a_1)$. Since $u_+\gg k a_1$ by the nonzero first row
of $Y$, this proves the first bound.

For fixed $v$ the $(n-1)$-rowed minors through the last row and
column are linear in $z$ with coefficients the $(n-2)$-rowed
minors of $A$. Thus $z$ lies in one class modulo $q$. In the
scaled matrix choose such a minor with largest coefficient on
$a_1^2z$. This coefficient has absolute value $\asymp
|\det A^\circ|/u_-$, while the minor is $O(|\det A^\circ|)$.
This proves the second bound.
\end{proof}

\subsection{From four variables to two}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:6.1}]
Apply Lemma~\ref{lem:6.2} to $Y=B$ and retain its notation.
Put $r=D_2(B)$ and $D_A=|\det A|$. For each ternary block $A$,
the values of $U,V,W$ are fixed up to bounded factors. Also
$k\mid j$, $r\mid s$ and $m\mid D_A$, so the choices of $k,r,m$
and the factor $C^{\omega(m/r)}$ together cost $O_{C,\eta}(H^\eta)$
for any $\eta>0$, by the divisor bound.

We have $r\mid g$ and are left with $m/r>W/\alpha^2$.
Thus \eqref{eq:6.7} gives $O(g/r)$ choices of $z$ per column.
Since $m^2/r\mid\det B$ by Smith normal form,
\[
 m\le \frac{W\sqrt{rUV}}{\alpha\beta\gamma},\qquad
 D_A\asymp \frac{UVW}{(\beta\gamma)^2}.
\]
Hence for fixed $k,r,m$, using $r\le g\le s$ and $\gamma\le\beta$,
\[
 krm\#\{(v,z)\}
 \ll \frac{D_Aj\beta^2}{\alpha^2} g^{3/2}+\frac{Umg}{\alpha}
 \ll \frac{D_Aj\beta^2}{\alpha^2}\sqrt{\frac UV}\,s^{3/2}.
\]
Multiplying by $\mathcal R_H(B)$ and summing, we reduce to bounding
\begin{equation}\label{eq:6.8}
 \frac{H^{6+\eta}}{\alpha^2\gamma^2}
       \sum_{A} j\left(\frac{s}{UV}\right)^{3/2},
\end{equation}
where now $U,V$ denote the first two singular values of $A^\circ$
and $U\ll H$.

Apply the lemma again to $Y=A$ with scales $\beta,\gamma,1$.
Let $T$ be the retained binary block, $h=D_1(T)$,
$g'=\gcd(s,h)$. We have $j\mid g'$, $s\mid\det T$ and
$s^2/j\mid\det A$, whence
\[
 |\det T|\asymp UV/\gamma^2,\qquad
 s\ll\frac{V\sqrt{jU}}{\beta\gamma}.
\]
For fixed $T,j,s$ the first term in the column bound is
$\asymp UV\sqrt{g'}/(s\beta\gamma)\gg\sqrt{Ug'/j}\gg1$.
Multiplying the bounds of \eqref{eq:6.7} gives
\[
 j\left(\frac{s}{UV}\right)^{3/2}\#\{(v,z)\}
 \ll\frac{j\sqrt{s g'}}{\beta\gamma\sqrt{UV}}
     +\sqrt{\frac VU}\frac{j(g')^{3/2}}{\beta^3\gamma\sqrt{s}}
 \ll\frac{h^2}{\beta^{3/2}\gamma},
\]
using the bound on $s$, $j\le U$, $j\le g'\le h$ and $g'\le s$.
The choices of $j,s$ again cost $O_\eta(H^\eta)$.

Finally take $(L_1,L_2,L_3)=c(H/\gamma^2,H/\gamma,H)$
with $c$ large enough to bound the three entries of $T$.
The first row is nonzero, so $h\le L_2$. Counting multiples of $h$ gives
\begin{equation}\label{eq:binarycontent}
 \sum_T h^2\ll\sum_{h\le L_2} h^2
       \left(1+\frac{L_1}h\right)\frac{L_2L_3}{h^2}
 \ll_\eta H^{3+\eta}/\gamma^2 .
\end{equation}
Thus \eqref{eq:6.8} gives the second term of \eqref{eq:6.2}
on taking $3\eta=\eps$.
\end{proof}

\subsection{Summation over the shapes of the fields}

We apply Proposition~\ref{prop:6.1} to the original bases of
\S\ref{s:bases}. The following bound allows for more than $M^8$
points per triple when the first vector is particularly short.

\begin{corollary}\label{cor:6.5}
For a dyadic shape with $P_4\le P\ll P_1^5$, let $N$ count
the triples $(B,\mathcal L,A)$ with $B$ nonsingular, integral
and symmetric, $\|B^*\|\ll1$, $\mathcal L$ a tuple of finite
labels and $A$ a selected real chart. Then
\begin{equation}\label{eq:6.9}
 \frac{M^8 N}{XT}\ll M^{-2/3},\qquad
 \frac{M^6t_1^{3/2} N}{XT}\ll M^{-1/3},\qquad
 \frac{t_1^4 N}{XT}\ll M^{-2/3}.
\end{equation}
In particular all three bounds are summable over such shapes at
fixed discriminant scale.
\end{corollary}

\begin{proof}
Put
\[
 b=t_4,\quad (\alpha,\beta,\gamma)=(t_1,t_2,t_3)/b,\quad
 H=P/b^2,\quad A_0=\alpha\beta\gamma .
\]

We have $B^*=B^\circ/H$ and
\[
 M^8=b^8 A_0^2,\qquad T=\alpha^3\beta/\gamma,\qquad
 X=H^{10} b^{12}/A_0^2,\qquad P=X^{1/10}M^{4/5}.
\]
Whenever such a matrix occurs we have
$H^4\gg|\det B^\circ|=A_0^2|\det B|\ge A_0^2$.
Thus $H\gg1$, and we may enlarge it by a fixed factor in
Proposition~\ref{prop:6.1}. Taking $D_0=1$ and $\eps=1/15$ gives
\[
 \frac{M^8 N}{XT}
 \ll \frac1{b^4\alpha^4\beta^2}
      +\frac{\beta^{3/2}}{b^4\alpha H^{14/15}}
 \ll \frac{t_2^{3/2}}{t_1^{13/6}},
\]
since $H=P/b^2\gg t_1^{5/4}/b^2$ by hypothesis.
Since $t_2\le\min(t_1,M^4/t_1)$, we obtain
\[
 \frac{M^8N}{XT}\ll\min(t_1^{-2/3},M^6t_1^{-11/3}).
\]
On $M\le t_1\le M^4$ this minimum multiplied by $1$,
$t_1^{3/2}/M^2$, or $t_1^4/M^8$ is largest at $M$, $M^2$,
or $M^4$, respectively. This gives \eqref{eq:6.9}.
Finally there are
$O((1+\log M)^4)$ shapes per dyadic range of $M$, since
$1\le t_i\le M^4$ and $P$ is determined up to bounded factors by
$X,M$. This proves the last assertion.
\end{proof}

\section{Counting integral points on the spinor cone}\label{s:7}

As in \S\ref{s:countintro}, we compare the number of integral points in a box with the
number in the box shrunk by $\kappa$, imposing no primitivity
condition. In the smaller box we exclude the zeros of a
homogeneous polynomial, either the discriminant or a trace
minor of size five. We call a cell or section \emph{good} if
$\Delta$ does not vanish identically on it, and \emph{bad} otherwise.

\subsection{The cells and their closures}

By \eqref{eq:4.1}--\eqref{eq:4.2} the box in reduced coordinates
is given, up to bounded factors, by
\begin{equation}\label{eq:7.1}
 |\sigma_I|\le Q_I=MZ\prod_{i\in I}A_i^{-1},\qquad
 A_1>\cdots>A_4>\max(A_5,A_5^{-1}),\quad
 \prod_i A_i=Z^2 .
\end{equation}
Here we use the strict inequalities supplied by $A_i=2^{6-i}a_i$
in the proof of Proposition~\ref{prop:4.1}.
Write the even subset $I\subset\{1,\ldots,5\}$ as an increasing
string $m$ omitting $5$, which belongs to $I$ precisely for $m$
of odd length. Thus $\emptyset,1,234,1234$ stand respectively
for $x,Y_{15},z_1,z_5$, up to signs. Write $I=I(m)$, $Q_m=Q_I$,
and denote by $m\triangle ij$ the string obtained by toggling
$i,j$ in $I$. Put
\[
 N(m)=\{m\triangle ij:i\in m,\ i<j\le5\},\qquad
 k_m=\#N(m)=\sum_{i\in m}(5-i).
\]
A move to a member of $N(m)$ decreases $k_m$ and multiplies
the width by $A_i/A_j$ or $A_i A_j$, both greater than one.
An \emph{immediate} step decreases $k_m$ by one, moving an
index one place to the right into a vacancy or deleting $4$.
The \emph{descendants} of $m$ are the strings $n$ reached by
zero or more immediate steps, equivalently those with
$\#(n\cap[1,j])\le\#(m\cap[1,j])$ for every $j$. Indeed, move
excess indices off the right end, then the remaining ones to
their destinations from right to left. Thus $N(m)$ consists
of descendants.

For a nonzero pure spinor choose as pivot a nonzero coordinate
of least width. Denote its cell by $\mathcal C_m$ or simply $m$.
Toggle $I(m)$ to make the pivot $x=q\ne0$. The free entries of
$Y$ are precisely $Y_{ij}$ with $i<j$ and $i\in m$, since any
other toggle reverses a move, giving a zero entry. The last
five coordinates are $\Pf(Y)/q$ by \eqref{eq:2.13}. Each nonzero
term there comes from two disjoint moves, hence gives a proper
descendant. Thus every other nonzero coordinate is strictly wider
and the pivot is unique. Any choice of $q\ne0$ and the free entries
gives a point of this cell, independently of the widths in
\eqref{eq:7.1}. In particular
$\mathcal C_m\simeq\mathbb G_m\times\mathbb A^{k_m}$.

The closure of $\mathcal C_m$ is the intersection of the cone
with the span of its descendant coordinates. Indeed
\[
 1+t\iota_{v_j}\iota_{v_i},\qquad f_i\longmapsto f_i+tf_j
 \quad(i<j)
\]
preserve each such span and its pivot coefficient, hence every
cell. Those corresponding to $N(m)$ become commuting elementary
exterior exponentials after the toggle, up to signs, and so
carry the punctured pivot line onto the whole cell. With just
one free entry nonzero, letting $q$ tend to zero gives the
corresponding next coordinate line. Iteration gives every
descendant cell in the closure. The reverse inclusion follows
from the description of the coordinates. In particular goodness
passes to ancestors.

\subsection{The graph of free entries}

For $I=I(m)$ put
\begin{equation}\label{eq:7.2}
 b_i=\begin{cases}A_i&i\in I,\\ A_i^{-1}&i\notin I,\end{cases}
 \qquad \prod_i b_i=M^2/Q_m^2,\qquad
 Q_{m\triangle ij}=Q_m b_i b_j .
\end{equation}
Draw the graph $G=G_m$ with an edge $ij$ for each free entry.
Then $b_i b_j>1$ on edges and $b_i b_j<1$ on other pairs.
Let $D_m$ be the dimension of the locus $\Pf(Y)=0$ in the space
of alternating matrices supported on $G$. Put
\begin{equation}\label{eq:7.3}
 c_m=k_m-D_m,\qquad h_m=1+D_m,\qquad
 P_G=\prod_{i<j}\max(1,b_i b_j),\qquad F_m=Q_m^{h_m}P_G .
\end{equation}
In the open cell $1234$ the graph is complete and the locus of
rank at most two is the cone over $\operatorname{Gr}(2,5)$,
so $D_m=7$ and $F_m=Q_m^8(\prod b_i)^4=M^8$.

\vspace{-.1in}
\paragraph{Eliminating one row.}
For $G$ nonempty delete the isolated vertices. The $n$ remaining
vertices begin in their original order with $a\ge1$ indices
in $m$, followed by an index $u$ outside $m$ (possibly $5$).
Its neighbors are precisely the first $a$ vertices, each joined
to every other vertex. Thus a change of basis among them
respects the prescribed zeros and reduces row $u$ to a single
entry $r$ in column $v$. Off rows and columns $u,v$ there
remain $\ell=k_m-a-(n-2)$ free entries $y$. The Pfaffian
equations become
\[
             ry=0,\qquad w\cdot y=0\ \ \text{if }n=5,
\]
where $w$ consists of $\ell$ distinct signed entries of row $v$.
Indeed only in dimension five can a Pfaffian omit row $u$.

Put $\delta=1$ if $n=5$ and $0$ otherwise. For $\ell>0$ the
codimension is $\ell$ where row $u$ is nonzero, by elimination
on each chart with a given row entry nonzero, and $a+\delta$
where the row vanishes. For $\ell=0$ there are no equations. Thus
\[
 c_m=\min(\ell,a+\delta),\qquad
 h_m=n-1+\max(a,\ell-\delta).
\]
Put $\eta_m=1$ if $\ell=a+\delta$ and $0$ otherwise. For the
empty graph put $c_m=\eta_m=0$ and $h_m=1$. Since
$\ell\le\binom{n-2}{2}$, we have $h_m\le7$ outside the open cell
and $h_m\le6$ whenever $\eta_m=1$. In fact $\eta_m=1$ only
for $24,13,124$, of heights $h_m=4,5,6$, respectively.

\subsection{Integral points in a cell}

\begin{lemma}\label{lem:7.1}
The number of integral points of $\mathcal C_m$ in the box is
zero if $Q_m<1$ and otherwise $\ll F_m(1+\log Q_m)^{\eta_m}$.
If a homogeneous polynomial $H$ of degree $d$ does not vanish
identically on $\mathcal C_m$ and $Q_m$ is sufficiently large
in terms of $d$, then $\gg_d F_m(1+\log Q_m)^{\eta_m}$ of the
points satisfy $H\ne0$. On shrinking the box by $\kappa$ replace
$Q_m,F_m$ by $Q_m/\kappa,F_m/\kappa^{h_m}$.
\end{lemma}

\begin{proof}
Write $k=k_m$, $c=c_m$, $\eta=\eta_m$ and $Q=Q_m$. In eliminating
row $u$ take the change of basis orthogonal over $\R$ and
unimodular over $\Z_p$. For fixed row $u$ the change in the
other entries preserves volume and takes a bounded real box
into a fixed larger one. The Pfaffians transform by the fourth
exterior power, preserving the Euclidean norm over $\R$ and
the maximum norm over $\Z_p$. The next two estimates are
immediate for $c=0$, so assume $\ell>0$.

\vspace{-.1in}
\paragraph{The real volume.}
In a fixed box the volume where the Pfaffians have absolute value
at most $s$, $0<s\le1$, is $\ll s^c(1+|\log s|)^\eta$. Indeed
group the row length $r$ dyadically down to $s$, including all
shorter rows in the last range. The row costs $O(r^a)$ and
$y$ costs $O((s/r)^\ell)$. When $n=5$ write $y=(s/r)y'$.
The condition $|w\cdot y'|\ll r$ costs $O(\min(1,r/\|y'\|))$
in $w$, giving $O(r)$ on integration if $\ell\ge2$ and
$O(r(1+|\log r|))$ if $\ell=1$. Thus we sum
$s^\ell r^{a+\delta-\ell}$ over the ranges, with an extra
logarithm only for $n=5$, $\ell=1$, when the exponent of $r$
is positive. This gives the assertion.

\vspace{-.1in}
\paragraph{The congruences.}
Let $N(q)$ count the solutions of $\Pf(Y)=0$ modulo $q$ in the
$k$ free entries. For every prime power $p^j$ we claim
\[
 (1-p^{-1})(j+1)^\eta
 \le \frac{N(p^j)}{p^{j(k-c)}}\le (1+C/p)(j+1)^\eta
\]
with $C$ absolute. For $i=\min(j,\ord_p r)$ the row has
probability $p^{-ai}(1-p^{-a})$ if $i<j$ and $p^{-aj}$ if $i=j$.
Write $y=p^{j-i}y'$ at cost $p^{-\ell(j-i)}$. For $n=5$ the
remaining probability that $p^i\mid w\cdot y'$ is
\[
       p^{-i}\left(1+(1-p^{-1})\sum_{b=1}^i p^{-(\ell-1)b}\right),
\]
by conditioning on the common valuation of the entries of $y'$.
Thus $p^{-jk}N(p^j)$ is a sum over $0\le i\le j$ of
$p^{-\ell j-(a+\delta-\ell)i}$ times factors between $1-p^{-1}$
and $1+O(1/p)$, with all $j+1$ powers equal precisely when
$\eta=1$. The only exception is the upper factor for $n=5$,
$\ell=1$, which is at most $1+i$. Since then
$\sum_{i\ge0}(1+i)p^{-ai}=1+O(1/p)$, summation proves the claim.

By the Chinese remainder theorem, with $\tau$ the divisor function,
\[
 \tau(q)^\eta\frac{\varphi(q)}q\le
 \frac{N(q)}{q^{k-c}}\le \tau(q)^\eta\prod_{p\mid q}(1+C/p).
\]
It follows that for $D\ge2$
\[
       \sum_{D/2<q\le D}\frac{N(q)}{q^{k-c}}
                    \asymp D(1+\log D)^\eta .
\]
Indeed for the upper bound expand the product over squarefree
$b\mid q$ and use $\tau(bm)\le\tau(b)\tau(m)$ and
$\sum_{b\ {\rm squarefree}}(2C)^{\omega(b)}/b^2<\infty$.
The same upper bound holds with $q/\varphi(q)$ in place of the
product. Cauchy--Schwarz and
$\sum_{D/2<q\le D}\tau(q)^\eta\asymp D(1+\log D)^\eta$
therefore give the lower bound.

\vspace{-.1in}
\paragraph{The lattice points.}
Fix $0<|q|\le Q$. In each allowed class modulo $|q|$ divide
the free entries by their widths $W_{ij}=Qb_i b_j$. The grid
spacings are $|q|/W_{ij}\le |q|/Q$. For each matching on four
indices the product of widths is $Q$ times the corresponding
four-form width by \eqref{eq:7.2}. Thus the normalized Pfaffians
have size at most $|q|/Q$, a bound preserved up to a constant
on thickening each grid point by its grid box. The real estimate
bounds the count for this pivot by
\[
 \ll N(|q|)\frac{\prod_{ij\in G}W_{ij}}{|q|^k}
 \left(\frac{|q|}Q\right)^c(1+\log(Q/|q|))^\eta
 =\frac{F_m}Q\,\frac{N(|q|)}{|q|^{k-c}}(1+\log(Q/|q|))^\eta .
\]
Summing over dyadic ranges of $|q|$ gives the upper bound.

For the lower bound take $D=Q/C_0$ with $C_0$ large in terms
of $d$, and $D/2<q\le D$. In each allowed class take entries
of absolute value at most $W_{ij}/\sqrt{12C_0}$, ensuring the
four-form bounds by the matching identity. There are
$\gg W_{ij}/(q\sqrt{C_0})\gg\sqrt{C_0}$ choices per entry.
For fixed $q$ the polynomial $H$ after substitution is nonzero
by homogeneity and has degree at most $2d$. Its fraction of
zeros on a product grid is at most the degree divided by the
smallest side length, by induction using the leading coefficient.
Thus at least half the choices remain, trivially also for $k=0$.
Summing over classes and pivots gives
$\gg_d (F_m/Q) D(1+\log D)^\eta$ as desired.
\end{proof}

\subsection{Comparison along a chain of cells}

An immediate step $m\to n$ deletes the edge $e=(i,i+1)$ from
$G_m$ and interchanges its endpoints. Let $d$ count the edges
meeting $e$, including $e$ itself. On the locus of rank at most
two with $Y_e\ne0$ these $d$ entries are free. Indeed the Pfaffians
through $e$ determine the rest, giving a decomposable bivector.
They respect the prescribed zeros since every neighbor of $i+1$
other than $i$ is an earlier index in $m$, hence joined to every
other neighbor of $i$.

The closed part $Y_e=0$ has dimension $D_n$, so $D_m=\max(d,D_n)$.
The hyperplane cuts the dimension by at most one since the locus
is a cone. Put $L=b_i b_{i+1}>1$. After interchanging the
endpoints their weights are each divided by $L$, so $Q_n=LQ_m$
and $P_{G_m}/P_{G_n}=L^d$. Thus $h_m-h_n\in\{0,1\}$ and
$F_m/F_n=Q_m^{h_m-h_n}L^{d-h_n}$, giving
\begin{equation}\label{eq:7.4}
 F_m=Q_m F_n\quad\text{if }h_m=h_n+1,\qquad
 F_m\le F_n\quad\text{if }h_m=h_n.
\end{equation}

Let $U_m$ count integral points of pivot $m$ in a fixed enlargement
of the box and $V_\kappa(H)$ integral points on the cone in the box
divided by $\kappa\ge1$ at which a homogeneous polynomial $H$ of
bounded degree does not vanish. Suppose $H$ is nonzero somewhere
on a descendant $n$ of $m$ with $Q_n\ge C_2 \kappa$ for a sufficiently
large constant $C_2$. Then
\begin{equation}\label{eq:chain}
 U_m\ll V_\kappa(H)
 \begin{cases}
 \kappa^7&(m\ne1234),\\
 \kappa^7\min(\kappa,Q_m)&(m=1234).
 \end{cases}
\end{equation}
Indeed along a chain of immediate steps to $n$ stop at the first
$p$ with $Q_p\ge C_2\kappa$. Since $\mathcal C_n$ is in its closure,
$H$ does not vanish identically on $\mathcal C_p$. By
\eqref{eq:7.4} and Lemma~\ref{lem:7.1},
\[
 F_m\le (C_2\kappa)^{h_m-h_p}F_p,\qquad
 F_p(1+\log(Q_p/\kappa))^{\eta_p}\ll \kappa^{h_p}V_\kappa(H).
\]
The logarithm in the upper bound costs $O(1+\log \kappa)$, since
either $Q_m<C_2\kappa$ or $p=m$ and we divide by the corresponding
factor in the lower bound. It occurs only when $h_m\le6$.
For $m=1234$ and $Q_m<\kappa$ the first step to $123$ drops $h_m$
from eight to seven and costs precisely $Q_m$, proving
\eqref{eq:chain}.

\subsection{The two binary quartics}\label{s:binaryquartics}

If $234$ contains a point giving a primitive field, why is $23$
good? To answer this and the analogous question for $134$ and
$13$, we use the two rulings of $B=0$, which occur again
in \S\ref{s:13}.

Over $\C$ take $B(X,X)=2\det X$ with $X=(X_{ij})_{0\le i,j\le1}$.
Putting $X_{ij}=x_i y_j$ in $T(X,X,X)$ gives a biform $H(x,y)$
of bidegree $(3,3)$. The kernel consists of the linear multiples
of $\det X$, precisely the translations by \eqref{eq:shear}.
Thus $\mathcal C_B$ is the sixteen-dimensional space of biforms.
In the \'etale case $H$ is obtained by evaluating the negative
of the linear term in \eqref{eq:homogeneousres} at $X$ on $(X,X)$.
Here and in the next subsection write $H_{ij}$ for the coefficient
of $x_0^{3-i}x_1^iy_0^{3-j}y_1^j$ and $H$ for the matrix $(H_{ij})$. The two binary groups $\SL_2$
and transposition preserve the cone and $\Delta$ by \eqref{eq:2.7}.

Every product of two separable binary cubics lies on the cone
and has nonzero discriminant. By changes of variables and
scaling it suffices to take $(x_0^3+x_1^3)(y_0^3+y_1^3)$.
In $\C^3\times\C^3$ take $\lambda$ to be the difference of
the two coordinate averages. For $w=(1,\zeta,\zeta^2)$ with $\zeta$
a primitive cube root of unity, put
\[
       X=(X_{00}w+X_{11}w^2,-X_{01}w-X_{10}w^2).
\]
These vectors span $\ker\lambda$ modulo scalars,
$\lambda(X^2)=2\det(X_{ij})$, and $\lambda(X^3)=\sum X_{ij}^3$,
as desired.

Thus by density every quadratic relation on the cone is a
linear combination of the $2$ by $2$ minors of $H$, since these
span the quadrics vanishing on all products. For the two spaces
$U,U'$ of binary cubics the minors span
$\bigwedge^2 U^*\otimes\bigwedge^2(U')^*$. Each exterior square
is the sum of the binary quartics and a trivial line, as is seen
from the weights $4,2,0,0,-2,-4$. The four irreducible summands
therefore have dimensions $25,5,5,1$. By Lemma~\ref{lem:2.4}
the relations have dimension ten, so they are exactly the two
spaces of binary quartics.

Explicitly the invariant alternating pairing $\Omega$ on cubics
has antidiagonal $(1,-1/3,1/3,-1)$ from the top, since
$\Omega(f^3,g^3)=[f,g]^3$ for linear forms of determinant $[f,g]$.
Contracting on either side and projecting off the invariant
line on the other gives the equations
\begin{equation}\label{eq:7.5}
 L=H\Omega H^t\in\C\Omega^{-1},\qquad
 L'=H^t\Omega H\in\C\Omega^{-1}.
\end{equation}

\subsection{The ten partitions of the decic resolvent}\label{s:decicsections}

For $\sigma\in\mathcal P_B$ of nonzero discriminant write the
algebra over $\C$ as $A=\C^6$ with $\lambda(u)=\sum q_i u_i$,
$\sum q_i=0$, $\prod q_i\ne0$ and $W=\ker\lambda/\C$. Recall that
the decic resolvent sends the ten points $[\bar e_I]=[\bar e_{I^c}]$,
where $e_I=\sum_{i\in I}e_i$ and $|I|=3$, to the coordinate
points modulo scalars.

Let $\Phi$ be a nonzero quadratic relation whose differential
vanishes at $\sigma$, and put $K=\operatorname{rad} \Phi$. The pure
spinors in $\PP(K)$ form a nonsingular quadric $\mathcal Q_\Phi$
of dimension six. Indeed, take $\sigma$ to the scalar point by
toggles and \eqref{eq:2.11}. Differentiating \eqref{eq:2.13} there gives
\begin{equation}\label{eq:radicalquadric}
 \Phi=z^tYr,\qquad K=\{(x,Y,z):Yr=0,\ z\in\C r\}
\end{equation}
for some $r\ne0$. In a basis with $r=v_1$ the only equation on
$K$ is $xz_1=\Pf(Y_{\widehat1})$. Thus $\mathcal Q_\Phi$ spans
$\PP(K)$ and determines $\Phi$ up to scale, since projecting $K$
onto the last five coordinates recovers the line of $r$.

\begin{proposition}\label{prop:decicsections}
The quadrics $\mathcal Q_\Phi$ through $[\sigma]$ having a bad
hyperplane section correspond bijectively to the partitions
$I\mid I^c$ for which $[\bar e_I]\in\PP(W)$, i.e.,
\begin{equation}\label{eq:triplesum}
                    \sum_{i\in I}q_i=0 .
\end{equation}
\end{proposition}

\begin{proof}
Suppose $\mathcal Q_\Phi$ has a bad hyperplane section. We may take
projective limits under the two binary groups, carrying along
$[\sigma]$ and the hyperplane. Indeed the limiting relation is
still singular at a pure point, so $K$ still has dimension eight
and the quadric on it has rank eight by \eqref{eq:radicalquadric}.
On the hyperplane the quadric has rank at least six and hence
is irreducible. Badness persists, since it means divisibility of
the restricted discriminant by this quadric, a closed condition
as multiplication by the quadric on forms of degree ten has
constant rank.

Identify $\Phi$ with a pair of binary quartics by the determinant
pairing. Scaling $x_0,x_1$ in $H$ by $t,t^{-1}$ gives, under
inverse substitution on relations, the weight lines $4,2,0,-2,-4$
on the first side spanned respectively by
\[
       L_{23},\quad L_{13},\quad 3L_{03}+L_{12},\quad
       L_{02},\quad L_{01}.
\]
If either quartic has a simple root, take it to $(1:0)$ on
the first side, interchanging rulings if necessary. The leading
weight is now two, so $t\to\infty$ gives $L_{13}$ projectively.
If there are no simple roots but some quartic has two double
roots, take a double root to $(1:0)$ on each such side and
any fourth power to weight $-4$. Dilating both sides leaves
a combination of $3L_{03}+L_{12}$ and $3L'_{03}+L'_{12}$.

In either case both diagonal tori now fix the projective
relation. Their sixteen weights on $H$ are distinct, so a
further generic diagonal limit makes the hyperplane a coordinate
hyperplane. For $L_{13}$ the radical contains rows $\{0,2\}$
with either column pair $\{0,3\}$ or $\{1,2\}$. In the second
case partition both index sets into $\{0,3\}$ and $\{1,2\}$.
On each of the four blocks the polar form is a scalar multiple
of the nonsingular restriction of $\Omega\otimes\Omega$, with
distinct blocks orthogonal. Rank eight leaves two blocks in the
radical. In either case the hyperplane contains a whole block,
hence a product of separable cubics, a contradiction.

Thus each nonzero quartic is a fourth power. A single such
power, say $L_{23}$, would leave only the first two rows in
$K$, contracted to zero by a diagonal subgroup, contrary to
$\Delta(\sigma)\ne0$. Normalize $\Phi$ to $L_{23}-L'_{23}$.
Differentiation gives the equations of $K$,
\begin{equation}\label{eq:fourthradical}
 \begin{gathered}
 H_{22}=H_{23}=H_{32}=H_{33}=0,\qquad H_{13}=H_{31},\\
 H_{02}=H_{20},\qquad H_{21}=3H_{03},\qquad H_{12}=3H_{30}.
 \end{gathered}
\end{equation}
For any pure point of $\PP(K)$ denote the middle basis
$00,01,10,11$ by $a,b,c,e$. The vanishing of $H_{33},H_{23},H_{32}$
gives $C(e,e)\in\langle e\rangle$. A shear makes $C(e,e)=0$
by \eqref{eq:2.5}, so $e^2=d1$ and $T(a,e,e)=0$.
Now $H_{22}=3T(a,e,e)+6T(b,c,e)=0$ gives $T(b,c,e)=0$. Hence
\[
 \Tr(e)=\operatorname{tr}C_e=2T(a,e,e)-2T(b,c,e)=0 .
\]
At $\sigma$ we have $d\ne0$, so $e$ takes the values $\pm\sqrt d$
three times each, giving \eqref{eq:triplesum} since
$\lambda(e)=\lambda(1)=0$. Moreover $H_{13}=3T(b,b,e)=0$
cuts out a bad section. Indeed then $eb$ is orthogonal to
$\langle1,e,b,c\rangle$ for $g$, hence belongs to $\langle1,e\rangle$.
Thus $db=e^2b\in\langle1,e\rangle$, forcing $d=0$.

Conversely, given \eqref{eq:triplesum}, the identities $1_+,1_-$
of the two cubic factors are isotropic. In each factor complete
$1_\pm$ to a hyperbolic pair $1_\pm,k_\pm$ for $g$ and take a
perpendicular vector $p_\pm$ of norm squared one. Put
\[
 a=(k_+-k_-)/2,\quad b=(p_++i p_-)/\sqrt2,\quad
 c=(-p_++i p_-)/\sqrt2,\quad e=1_+-1_- .
\]
Then $h=(k_++k_-)/2$ is isotropic with $\lambda(h)=1$, and
the displayed vectors give $2\det X$ on $\langle1,h\rangle^\perp$.
Since $b^2=c^2$, $e^2=1$ and $T(a,b,e)=T(a,c,e)=T(b,c,e)=0$,
expansion gives \eqref{eq:fourthradical} with $H_{13}=H_{31}=3$.
Thus $\mathcal Q_{L_{23}-L'_{23}}$ has the required property.

Finally the two fourth powers specify a point of each ruling,
hence the class of $e$ on $B=0$. The two values of a lift recover
the partition independently of translation and scale. Conversely
the partition specifies this class by $e=1_I-1_{I^c}$. In
coordinates taking it to $11$ we have $\Phi=\alpha L_{23}+\beta L'_{23}$.
Differentiating in $H_{22}$ gives $\alpha H_{31}+\beta H_{13}=0$
at $\sigma$. Both entries are nonzero, so the ratio is determined.
\end{proof}

Condition \eqref{eq:triplesum} is equivalent to the decic coordinate
$\tfrac12\Psi_\lambda(\bar e_I)$ of \S\ref{s:affine} admitting a
representative of rank one. Indeed, if the sum vanishes take $\tfrac12 B(\bar e_I,\cdot)^2$.
Otherwise the kernels of $\lambda$ in the two cubic factors
give an orthogonal splitting $B=B_+\oplus B_-$ into nonsingular
binary forms. Then $\Psi_\lambda(\bar e_I)$ is represented by
$-\lambda(e_I)B_+\oplus0$, of rank at least two even after
adding any multiple of $B$.

\begin{proposition}\label{cor:descendants}
If $\mathcal C_{234}$ contains a point giving a primitive
field, then $\mathcal C_{23}$ is good. If $\mathcal C_{134}$
contains such a point, then $\mathcal C_{13}$ is good.
\end{proposition}
\begin{proof}
For a primitive field, summing \eqref{eq:triplesum} over the powers
of a $5$-cycle fixing $i\in I$ (Lemma~\ref{lem:absolute}) gives
$5q_i+2\sum_{j\ne i}q_j=3q_i=0$ by conjugacy, a contradiction.

Write the field point in reduced coordinates as $(x_*,Y_*,r)$,
so $r\ne0$. By \eqref{eq:2.13} it lies in the radical of $z^tYr$.
By Proposition~\ref{prop:decicsections} the section $z=0$ of
the corresponding quadric is good. For $234$ we have
$r\in\langle v_1\rangle$, so by \eqref{eq:radicalquadric} its
affine cone is the closure of $23$. For $134$ we have
$r\in\langle v_1,v_2\rangle$, so $Yr=0$ implies $Y_{12}=0$,
putting the section in the closure of $13$.
\end{proof}

\section{Comparison along a line by varying the hyperplane}\label{s:10}

We now vary the hyperplane in $\PP(L/\Q)$. The six points and
the nine quadrics of the decic resolvent stay fixed, while $B$,
the spinor lattice and the field point change. The fifteen
secants will identify the line directions for all these choices,
allowing us to turn a short direction into a short integral point.

\subsection{Line directions on the spinor variety}

Let $L$ be a primitive sextic field, $R=\OO_L$, $E=R/\Z$ and
$E_\Q=L/\Q$. A basis of $E$ modulo shears gives a last coordinate
$\lambda=\Tr(y\,\cdot)$ and a primitive point $\sigma_\lambda$
in $\Gamma_{\mathcal L}$ by Theorem~\ref{thm:spinorpoints}. Put
$W=\ker\lambda/\Q$ and
$\Gamma_\lambda^{\rm tan}=
(\Gamma_{\mathcal L}\cap T_{\sigma_\lambda}\mathcal P_B)/\Z\sigma_\lambda$.

Write $q_i=\sigma_i(y)$ for the six conjugates of $y$. The squares
of the fifteen forms $H_{ij}(u)=u_i-u_j$ of \cite[(3)]{HCLIV} give
the decic resolvent by \eqref{eq:secantsquares}. We now use
their cubes. For $a\in\bigwedge^2 L$ with split coordinates
$a_{ij}=-a_{ji}$ put
\begin{equation}\label{eq:10.1}
                  T_q(a)=\sum_{i<j}q_iq_j a_{ij}H_{ij}^{\otimes3}.
\end{equation}
Write $[T_q(a)]$ for the class of its restriction to $W$ modulo
shears, using $B^{-1}$ to raise the last index. Its image modulo
$\Q\sigma_\lambda$ gives a tangent direction.

\begin{proposition}\label{prop:10.1}
The map $a\mapsto[T_q(a)]$ induces an isomorphism
\[
 d_\lambda:\bigwedge\nolimits^2 E_\Q
       \longrightarrow T_{\sigma_\lambda}\mathcal P_B/\Q\sigma_\lambda .
\]
Under $d_\lambda$ the directions of the lines on the projective
spinor variety through $[\sigma_\lambda]$ correspond to the
common zeros of five quadrics in $\PP(\bigwedge^2 E_\Q)$
independent of $\lambda$ and the basis.

There is a lattice $\widetilde{\mathcal A}\subset\bigwedge^2 L$,
also independent of the basis, for which $T_q(\widetilde{\mathcal A})$
satisfies \eqref{eq:3.1}. Its image $\mathcal A$ in $\bigwedge^2 E_\Q$
has covolume $\asymp|\disc R|$ in the embedding norm and
$d_\lambda(\mathcal A)\subset\Gamma_\lambda^{\rm tan}$.
\end{proposition}

\begin{proof}
Add a multiple of $q_iq_j(u_i-u_j)^3$ to $\lambda(u^3)$ in split
coordinates, keeping $\lambda(uv)$ fixed. Raising the last index
changes the product only on factors $i,j$ and preserves their
identity $e_i+e_j$. Every commutative unital product in dimension
two is associative, and we may vary disjoint pairs simultaneously.
Restriction to $W$ thus gives linear families on the cone through
$\sigma_\lambda$.

The fifteen cubes are linearly independent on $W$. Indeed, if
a linear combination vanishes there, on the full space it equals
$\lambda(u)P(u)$ for a quadratic form $P$. Write the coefficient
of $u_i u_j$ in $P$ as $q_iq_j c_{ij}$ for $i<j$. The coefficients
of $u_i u_j u_k$ for distinct indices give
\[
                     c_{ij}+c_{ik}+c_{jk}=0
\]
with $c_{ji}=c_{ij}$. For fixed $k,r$ any two of the four
differences $c_{ik}-c_{ir}$, $i\ne k,r$, therefore sum to zero.
All the $c_{ij}$ are equal and hence zero. The diagonal form $P$
is invariant under $u\mapsto u+s1$, since both the cubes and
$\lambda$ are. Thus $P=0$, and comparison of the coefficients
of $u_i^2u_j$ proves independence.

The tangent space to the cone at $\sigma_\lambda$ has dimension
eleven. The fifteen tensors therefore span its full inverse image
before quotienting by the four shears. For $a=b\wedge1$,
expansion of \eqref{eq:10.1} gives
\[
 T_q(b\wedge1)(u,v,w)=B(\mathcal S_{P_W b}(u,v),w)-\lambda(b)T(u,v,w)
 \qquad (u,v,w\in W),
\]
where $P_W$ denotes orthogonal projection onto the middle space.
Thus $L\wedge1$ maps onto the translations and the line of the
field point. Factoring these out gives the isomorphism $d_\lambda$.

\vspace{-.1in}
\paragraph{Independence of the hyperplane.}
Put $p_{ij}=\bar e_i\wedge\bar e_j$, the Pl\"ucker coordinates
of a secant of $X_R$. Taking $\sigma_\lambda$ to $1$ as in
\S\ref{s:2}, we see that the directions are cut out by the
five independent Pfaffians of \eqref{eq:2.13}, since a line
$[s:tY:0]$ lies on the variety precisely when $\Pf(Y)=0$.
By the disjoint pair construction, the pullbacks of these
quadrics vanish on the span of $p_{ij},p_{kr}$ for every four
distinct indices.

These conditions characterize the space of five quadrics.
Write $Q$ for the polar form of any quadric satisfying them.
Pairing $p_{ij}$ with $\sum_r p_{kr}=0$ for $k\ne i,j$
gives $Q(p_{ij},p_{ik})=Q(p_{ji},p_{jk})$. Thus the only
remaining polar coefficients depend just on the unordered triple.
Polarizing against $\sum_k p_{ik}=0$ gives
$\sum_{k\ne i,j}Q(p_{ij},p_{ik})=0$. These fifteen relations on
twenty coefficients are independent by the calculation with
$c_{ij}$ above. This leaves precisely five dimensions, independently
of the hyperplane.

\vspace{-.1in}
\paragraph{Integral directions.}
At each prime, after finite unramified extension take $t$ generating $R_p$
with $\lambda(t)=1$. Indeed generation modulo $p$ and nonvanishing
of $\lambda$ are nonempty open conditions by \S\ref{s:3}. Lift
and scale by a unit. Put
\[
 \Delta=t\otimes1-1\otimes t,\qquad
 \widetilde{\mathcal A}_p=\Delta^{-2}\bigwedge\nolimits^2 R_p ,
\]
where $u\wedge v=u\otimes v-v\otimes u$. Multiplication by
$\Delta^2$ is invertible on alternating tensors over the fraction
field, with determinant the discriminant of the power basis.
Replacing $t$ by another generator $F(t)$ multiplies this
operator by the square of the divided difference of $F$. The
latter square is integral and its determinant is a unit, the
ratio of the two discriminants. Comparison over common extensions
thus gives by descent a lattice $\widetilde{\mathcal A}$
containing $\bigwedge^2 R$ with index $|\disc R|$.

For the trace dual $R^\vee$ we also have
$\widetilde{\mathcal A}\subseteq\bigwedge^2 R^\vee$. Indeed for
$\tilde a\in\widetilde{\mathcal A}$ and $u,v\in R$ the pairing
$\sum_{i<j}\tilde a_{ij}(u_iv_j-u_jv_i)$ is rational and integral
at each prime. Locally $\tilde a_{ij}=b_{ij}/(t_i-t_j)^2$
with $b\in\bigwedge^2 R_p$. Both $b_{ij}$ and $u_iv_j-u_jv_i$
are divisible by $t_i-t_j$ by divided differences.

To verify \eqref{eq:3.1}, identify $W$ with $\langle1,t\rangle^\perp$
and write $W^\#$ for the dual of $W\cap R_p$ after extension.
The compression $A$ of multiplication by $t$ to $W$ is cyclic
with vector $P_W(t^2)$, since its iterates give $P_W(t^j)$ for
$2\le j\le5$ modulo earlier terms. For $x\in W^\#\subset R_p^\#$,
$Ax=tx-\lambda(t^2x)1$ with $\lambda(t^2x)$ integral. Thus on
$M=W^\#/(W\cap R_p)=R_p^\#/R_p$ it realizes the generator of
the given label.

Write $a=\Delta^{-2}b$ with $b\in\bigwedge^2 R_p$, and for
$w\in R_p$ let $\partial w$ be the divided difference of its
representative of degree at most five in $t$. Raising the last
index of $T_q(a)$ on the full algebra gives the integral product
$(w,z)\mapsto(1\otimes\lambda)(b\,\partial w\,\partial z)$,
proving the first test. For $x,y\in W^\#$,
\[
 T_q(a)(x,ty,w)-T_q(a)(tx,y,w)
    =(\lambda\otimes\lambda)\bigl(b(x\otimes y)\partial w\bigr),
\]
since the difference supplies the factor
$(t_i-t_j)(x_iy_j-x_jy_i)$ for each pair $i,j$. This is integral
by duality, giving the second test since the tensor kills $1$.
For the third, $A^2z\equiv t^2z-\lambda(t^2z)t$ modulo scalars.
The term with $x,ty,t^2z$ vanishes on alternation, each summand
factoring through two coordinates. The rest is integral by the
displayed identity with $w=t$.

Finally, if $b\wedge1\in\widetilde{\mathcal A}$ then
$[T_q(b\wedge1)]=-\lambda(b)\sigma_\lambda$ is integral for
every basis. By primitivity of $\sigma_\lambda$ we have
$\lambda(b)\in\Z$. Taking each of the five coordinate forms in
turn gives $b\in R+\Q$, so projection preserves the index
$[\mathcal A:\bigwedge^2 E]=|\disc R|$. Since
$\covol(\bigwedge^2 E)=\covol(E)^4\asymp|\disc R|^2$,
this proves the proposition.
\end{proof}

\subsection{The size of a tangent vector}

Let $\ell(L)$ be the least length in the quotient embedding norm
of a nonzero element of $\mathcal A$ giving a line. This depends
only on $L$ by Proposition~\ref{prop:10.1}. Such elements exist
by clearing denominators in a rational spinor chart centered
at the field point.

Suppose the normalized basis of Lemma~\ref{lem:5.1} and its
inverse are bounded, so $|\disc L|\asymp(P\,P_\Pi)^2$. Take a real
chart comparable to that of the lemma. Recall that $U=MZ$ is
comparable to the reciprocal of the shortest length of a nonzero
integral pure spinor. Put
$I_\lambda=[\Gamma_\lambda^{\rm tan}:d_\lambda(\mathcal A)]$.

\begin{lemma}\label{lem:10.2}
We have $\|\sigma_\lambda\|\asymp1$.
On the tangent quotient with its induced norm, the map $P d_\lambda$
has bounded norm and bounded inverse norm, and $I_\lambda\ll1$.
Moreover
\begin{equation}\label{eq:line-minimum}
                 U\ll 1+(P/\ell(L))^2 .
\end{equation}
\end{lemma}
\begin{proof}
In the chart of Lemma~\ref{lem:5.1}, $Pd_\lambda$ is given by
\eqref{eq:10.1} on the normalized middle space with bounded weights
$\widehat q_i=Pq_i$ by \eqref{eq:4.norm}. They may approach zero.
Raising the last index of $H_{ij}^{\otimes3}$ introduces
$\overline{e_i/\widehat q_i-e_j/\widehat q_j}$ by \eqref{eq:secants}.
Thus for $|a_{ij}|\le1$ the first test in \eqref{eq:5.1} is bounded
since the normalized basis has bounded inverse. For a dual input
$x\in(B^*)^{-1}\mathbb B_4$ we have $|x_i|\ll1/|\widehat q_i|$
since the full pairing against $x$ is bounded. For $k=0,1,2$,
$A^kx$ is $x$ times a bounded element up to bounded error by
Lemma~\ref{lem:5.1}. The second and third tests alternate two
and three such inputs, respectively. For the summand $i,j$ each
row of the resulting determinant is a bounded combination of
$x\mapsto x_i,x\mapsto x_j$ plus a bounded form. The two possibly
large forms occur at most once each, and $\widehat q_i\widehat q_j$
cancels their denominators. Take lifts of least norm modulo
$(L\otimes\R)\wedge1$ to obtain the upper bound.

The upper bound for $\|\sigma_\lambda\|$ follows from
Lemma~\ref{lem:5.1} and the lower bound from \eqref{eq:4.7}.
Take an integral chart sending $1$ to $\sigma_\lambda$ by
Lemma~\ref{lem:2.8}. In the real chart take $\sigma_\lambda$ back
to $1$ by toggling a largest coordinate, normalizing and using an
exterior exponential. This change and its inverse are bounded.
The transition now fixes $1$ and by \eqref{eq:2.23} has
successive blocks in positive degrees
\begin{equation}\label{eq:10.blocks}
              c\bigwedge^2 G,\qquad c^2\bigwedge^4 G .
\end{equation}
Both blocks have determinant $c^{10}(\det G)^4$. The first
is the map on the tangent quotient, whose covolume is comparable
to the square root of the full covolume, hence to $M^{-8}$ by
\eqref{eq:5.7}. Also $\covol(P^{-1}\mathcal A)\asymp
|\disc R|/P^{10}\asymp M^{-8}$. Thus
\[
 1\le I_\lambda
 =|\det(Pd_\lambda)|\frac{\covol(P^{-1}\mathcal A)}
                          {\covol(\Gamma_\lambda^{\rm tan})}
 \asymp|\det(Pd_\lambda)|\ll1,
\]
which bounds the index and the inverse norm of $Pd_\lambda$.

In \eqref{eq:10.blocks} let $s_1\le\cdots\le s_5$ be the lengths of a
reduced basis of $|c|^{1/2}G\Z^5$. In exterior degree $j$ the
shortest length is comparable to $s_1\cdots s_j$, since rescaling
the basis vectors to unit length gives a matrix with bounded inverse.
If a nonzero integral vector has norm $\eta$ sufficiently small
in the centered real chart, its last nonzero degree cannot be zero,
the scalar line having primitive length one. Hence
$s_1s_2\ll\eta$ or $s_1s_2s_3s_4\ll\eta$. Since
$(s_1s_2)^2\le s_1s_2s_3s_4$, in either case the first two
reduced vectors give a decomposable integral tangent direction
of norm $\ll\eta^{1/2}$.
Multiplying by $I_\lambda$ and applying $d_\lambda^{-1}$ gives
a line direction in $\mathcal A$ of length $\ll P\eta^{1/2}$.
Taking $\eta\asymp1/U$ for large $U$ proves
\eqref{eq:line-minimum}.
\end{proof}

\subsection{The trace rank on a line}

Fix a rational lift $a\in\bigwedge^2 L$ of a nonzero line
direction. By the proof of Proposition~\ref{prop:10.1} over a
splitting field, $[T_q(a)]$ gives an algebra for all $q$ with
$\sum q_i=0$ and $\prod q_i\ne0$.
We claim that for general $q$ this algebra has at least five
geometric points. To see this, specialize
\[
       q_1=1,\qquad q_2=-1-4t,\qquad q_k=t\quad(3\le k\le6).
\]
With $h=e_1-\tfrac12 1$ the middle space has basis
$u_k=e_k-(t/q_2)e_2$ for $3\le k\le 6$. In this basis
$B=tI+O(t^2)$, and substitution in $T_q(a)$ gives
\[
 C(u_k,u_r)=\delta_{kr}d_k u_k+O(t),\qquad d_k=a_{k1}-a_{k2}.
\]
Only the pairs $k1,k2$ contribute to the first-order term of
the tensor. If $d_k=0$, a $5$-cycle fixing $k$ carries the equality
$a_{k1}=a_{k2}$ around a pentagon by Lemma~\ref{lem:absolute},
since the array is Galois equivariant. Then all entries in row
$k$ off the diagonal coincide. This holds in every row by
transitivity, so alternation gives $a=0$, a contradiction.

The limiting middle product is associative, so $G_C=O(t)$ and
$D=O(1)$ by \eqref{eq:2.3}. Taking traces of the multiplication
matrices in \eqref{eq:2.1} and their products gives
\[
 \Tr(u)=\operatorname{tr}C_u,\qquad
 \Tr(uv)=\operatorname{tr}(C_uC_v)+4B(Du,v).
\]
Thus the trace minor on $1,u_3,\ldots,u_6$ tends to
\[
 \det\begin{pmatrix}6&d^t\\d&\operatorname{diag}(d_k^2)\end{pmatrix}
      =2\prod_{k=3}^6d_k^2\ne0 .
\]
This proves the claim, since the trace rank in characteristic
zero is the number of geometric points.

Scaling $q$ by $s\ne0$ replaces $(B,C)$ by $(sB,sC)$, giving an
isomorphic algebra by \eqref{eq:2.7} with $U=sI$ and functional
multiplier $s^{-1}$. For any basis $\omega_1,\ldots,\omega_5$ of
$E$ we may therefore impose $\lambda(\omega_1)=1$, taking middle
basis $\omega_j-c_j\omega_1$, $c_j=\lambda(\omega_j)$, $2\le j\le5$.
Clearing denominators in a nonvanishing trace minor then gives
a nonzero polynomial of bounded degree in $c_2,\ldots,c_5$.

\begin{remark}\label{rem:rankfive}
Why allow trace rank five? Let $x$ generate $L$ with conjugates
$\xi_i$, and take $a_{ij}=1/(\xi_i-\xi_j)$. For $u,v\in\ker\lambda$
raising the last index in \eqref{eq:10.1} gives the middle product
represented by
\[
 C(u,v)_i=\sum_{j\ne i}q_j a_{ij}(u_i-u_j)(v_i-v_j).
\]
Put $F_u(t)=\sum_i q_i u_i/(t-\xi_i)$. Pairing $ij$ and $ji$
gives $F_{C(u,v)}=F_1 F_{uv}-F_u F_v$. By interpolation
$F_1(t)\prod_i(t-\xi_i)$ ranges over all polynomials of degree
at most four. Thus for general $q$ it has four distinct roots. Evaluating $-F_u$ at these roots
identifies the middle product with multiplication in $\C^4$.
Indeed the formula proves multiplicativity, and vanishing forces
$F_u$ proportional to $F_1$ by degree, so $u$ is scalar.
Thus $D=0$ satisfies \eqref{eq:2.2} and $hW=h^2=0$ by
\eqref{eq:recovery}. Modulo $\C h$ we have $\C^4$ with a new
identity adjoined, giving trace rank five. This pure tangent
point therefore spans a line with the field point since the
cone is cut out by quadrics.
\end{remark}

\subsection{Putting a shortest vector last}

Return to the basis $1,x_1,\ldots,x_5$ of \S\ref{s:bases}.
We now put $x_1$ last and vary the hyperplane complementary to it.
Write $L_0$ for the new last scale and $H_i$ for the four middle
scales, and put
\begin{equation}\label{eq:scalesnew}
\begin{gathered}
 L_0=P_1,\qquad (H_1,H_2,H_3,H_4)=(P_2,P_3,P_4,P),\\
 V=\prod H_i,\qquad D=V/L_0^4,\qquad
 T'=\prod_{1\le i<j\le4} H_j/H_i .
\end{gathered}
\end{equation}
Thus $L_0^2V^2=X$, $DT'=M^4T$, and the new value of $M$ is
$D^{-1/4}\le1$. Here $X$ is the discriminant scale of the basis.
All starred forms and chart norms below use the new scales.

\begin{proposition}\label{prop:manyhyp}
Suppose $\ell(L)\le L_0/F^6$, with $F\ge2$.
For each fixed $\zeta>0$ there are $\gg_\zeta DT'$ bases modulo
shears for which
\begin{equation}\label{eq:controlB}
 \|B^*\|+\|(B^*)^{-1}\|\ll_\zeta1,\qquad
                 D_3(B)\ll_\zeta X^\zeta .
\end{equation}
For each such basis the field point $\sigma$ and a projectively
distinct integral point $\tau$ on a line through it satisfy
\begin{equation}\label{eq:twopoints}
  \|\sigma\|\asymp_\zeta1,\qquad
  0<\|\tau\|\ll_\zeta F^{-1},\qquad \rank\Tr_\tau\ge5 .
\end{equation}
We may take one selected real chart for each $B$.
\end{proposition}
\begin{proof}
Let $y_j$ be trace dual to $x_j$ and put
\[
 y(c)=y_1+\sum_{j=2}^5 c_jy_j,\qquad
 \lambda_c=\Tr(y(c)\,\cdot),\qquad q_i=\sigma_i(y(c)).
\]
The middle vectors are $x_j-c_jx_1$ for $2\le j\le5$.
Take an integer $N$ sufficiently large in terms of $\zeta$ and
partition the grid
\[
     1\le c_j\le N m_j,\qquad m_j=\lceil P_j/L_0\rceil
                  \quad(2\le j\le5)
\]
into cubes $c=d+t$, with $t\in\{1,\ldots,N\}^4$.
We shall use one lift of a short direction on each cube.

\vspace{-.1in}
\paragraph{The real bounds.}
The normalized basis and its inverse remain bounded in terms of $N$,
since $c_jL_0/P_j\ll N$. This holds also after the orthogonal
corrections of \S\ref{s:bases}. We restrict to points with
$|L_0q_i|\ge\eta$ for all six embeddings, where $\eta>0$ is a small
absolute constant. Indeed the normalized dual basis $P_jy_j$ of the
trace-zero space gives $\max_j|P_j\sigma_i(y_j)|\asymp1$ for each $i$.
In the variables $c_j/(Nm_j)$ each $L_0q_i$ is therefore affine
with some coefficient of absolute value at least $c_0>0$,
independently of $N$. If all slopes have absolute value less
than $c_0/8$, then $|L_0q_i|\ge c_0/2$. Otherwise fix all but
one variable with slope of absolute value at least $c_0/8$.
The proportion of the grid where $|L_0q_i|<\eta$ is then
$O(\eta+1/N)$.

At the remaining points $|L_0q_i|\asymp_\zeta1$. Hence the full
pairing $L_0\lambda_c(uv)$ in the normalized basis and its inverse
are bounded, giving the first bound of \eqref{eq:controlB}.
All real chart norms are then comparable by \eqref{eq:5.1}, and
$\|\sigma\|\asymp_\zeta1$ by Lemma~\ref{lem:10.2}.

\vspace{-.1in}
\paragraph{The short point.}
Lift a shortest line direction $a_0\in\mathcal A$ to
$\widetilde a\in\widetilde{\mathcal A}$ and write
$\widetilde a=a_*+b\wedge1$ with $a_*$ perpendicular to
$(L\otimes\R)\wedge1$. Thus $\|a_*\|\le L_0/F^6$.
At the corner $d$ the coordinates of $b$ modulo scalars are
$\lambda_d(b),\Tr(y_2b),\ldots,\Tr(y_5b)$. By simultaneous
approximation modulo $\Z$ with $\lfloor F\rfloor$ subdivisions
in each direction, there are $1\le k\le F^5$ and $b'\in R$
for which all five coordinates of $kb-b'$ are $O(F^{-1})$.
Thus throughout the cube
\[
 |\lambda_c(kb-b')|\le|\lambda_d(kb-b')|
       +\sum_{j=2}^5|t_j\Tr(y_j(kb-b'))|\ll_N F^{-1}.
\]
Only this scalar needs to be small. Estimating it via the
embedding norm of $kb-b'$ would cost a factor of $P/L_0$.

The array $a=k\widetilde a-b'\wedge1$ lies in
$\widetilde{\mathcal A}$ and projects to $ka_0\ne0$.
By Proposition~\ref{prop:10.1} and its proof the integral point
\[
      \tau=[T_q(a)]=k[T_q(a_*)]-\lambda_c(kb-b')\sigma
\]
is projectively distinct from $\sigma$ and lies on the indicated
line. By \eqref{eq:10.1} and \eqref{eq:4.norm} we have
$\|[T_q(a_*)]\|\ll_\zeta\|a_*\|/L_0$, since
$L_0q_iq_j\ll_\zeta L_0^{-1}$ and $(B^*)^{-1}$ is bounded.
Hence $\|\tau\|\ll_\zeta F^{-1}$. For this fixed $a$ the
trace calculation above excludes at most $O(N^3)$ points of the
cube, the zeros of a nonzero polynomial of bounded degree in $t$.

\vspace{-.1in}
\paragraph{The determinantal divisor.}
Write $G(c)$ for the matrix of $\lambda_c(uv)$ in the original
integral basis. Splitting off the unimodular plane on $1,x_1$
gives $D_3(B)=D_5(G(c))$. The polynomial $\det G(c)$ is primitive.
Indeed over $\overline{\F}_p$ the algebra is a product of rings
$\overline{\F}_p[u]/(u^e)$ by maximality. On each the pairing is
nonsingular precisely when $\lambda_c(u^{e-1})\ne0$, by inspection
of the antidiagonal. Each such element extended by zero is
nonscalar, and the $\lambda_c$ span the functionals killing $1$.

Fix a cube. For $v\in\{1,\ldots,7\}^4$ write
\[
        \det G(c+tv)=h_v(c)f_{c,v}(t)
\]
with $h_v(c)$ the positive content and $f_{c,v}$ primitive.
On any subset of $N$ consecutive integers the Lagrange
denominators divide $(N-1)!$, since at position $j$ starting
from zero they divide $j!(N-1-j)!$. Thus the gcd of the $h_v(c)$
divides $C=(6!)^4$. Indeed it divides every $\det G(c+v)$,
so interpolation in the four variables shows that it divides
$C$ times every coefficient of this primitive polynomial in $v$. Since $D_5(G(c))$ divides the determinant
and every first derivative by cofactor expansion, we obtain
\[
 D_3(B(c))\mid C\prod_v\gcd(f_{c,v}(0),f'_{c,v}(0)).
\]
Indeed at each prime use a direction of least content valuation.

For fixed $v$ the cube meets $O(N^3)$ cosets of $\Z v$, since
the first point of each lies within seven steps of a face.
Extend each progression to $c=c_0+jv$, $0\le j<N$,
starting at its first point in the cube, and put $f=f_{c_0,v}$.
Then $f_{c,v}(t)=f(t+j)$ since integral translation preserves
content. Up to a nonzero constant $f$ is the norm of
$y(c_0)+t\sum_{i=2}^5v_i y_i$. The ratio of these two coefficients
is nonrational by their $y_1$-coordinates, so it generates $L$.
Thus $f$ has six simple roots. Its resultant with $f'$ is
$\ll_N(2+X)^{O(1)}$, since the entries of $G(c_0+tv)$ have
coefficients $O_N(P^2/L_0)$ by the normalized basis bounds.

At most six values $f(j)$ can have $p$-adic valuation greater
than $v_p((N-1)!)$ for any fixed $p$, since interpolation at
seven such integers would contradict primitivity. As each gcd
divides the resultant,
\[
 \prod_{0\le j<N}\gcd(f(j),f'(j))
       \mid ((N-1)!)^N|\operatorname{Res}(f,f')|^6 .
\]
Multiplying over the progressions and directions gives
$\prod_c D_3(B(c))\ll_N (2+X)^{O(N^3)}$ with absolute implied
exponent. Hence $D_3(B)\ll_N(2+X)^\zeta$ except at $O(N^3/\zeta)$
points of the cube.

Taking $\eta$ small and $N$ large in terms of $\zeta$, a positive
proportion of the grid survives all three tests. This gives
$\gg_\zeta D$ distinct functionals. For each one use the triangular
changes of \S\ref{s:bases} with scales $H_i$. These preserve the
determinantal divisors, the trace rank and the normalized bounds
up to constants. The functional and the ordered middle vectors
modulo scalars distinguish the bases modulo shears, giving
$\gg_\zeta DT'$ bases as asserted.
\end{proof}

\subsection{Comparison along a line}

\begin{lemma}\label{lem:line}
Suppose two distinct projective points on a line of the spinor
variety have pivots $m,n$ in the same reduction. If $Q_n>Q_m$,
then $n$ is a descendant of $m$.
\end{lemma}
\begin{proof}
By the triangular transformations of \S\ref{s:7}, take the
first point to its coordinate point preserving every cell.
Toggling $I(m)$, we find the second in the tangent space at $1$,
consisting of the scalar and bivectors. Thus $n$ differs from
$m$ by a single two-index toggle, necessarily forward since
$Q_n>Q_m$.
\end{proof}

Fix $\zeta>0$ and take $F=K\kappa$, with $K$ a sufficiently large
constant depending only on $\zeta$. For a fixed triple
$(B,\mathcal L,A)$ in Proposition~\ref{prop:manyhyp} we claim that
\begin{equation}\label{eq:compare}
 \#\{\text{field points under consideration}\}
 \ll_\zeta \kappa^7\,
 \#\{\rho:\|\rho\|\ll 1/\kappa,\ \rank\Tr_\rho\ge5\},
\end{equation}
where $\rho$ runs over integral pure spinors in the same lattice.

Choose one pair $\sigma,\tau$ in \eqref{eq:twopoints} for each
occupied field cell $m$, and let $n$ be the pivot of $\tau$.
By integrality $Q_n\gg_\zeta K\kappa$, so we may take $Q_n\ge C_2\kappa$
as in \eqref{eq:chain}. Use $m$ itself if $Q_m\ge C_2\kappa$, and
otherwise its descendant $n$ by Lemma~\ref{lem:line}. Fix a linear section $[C]\mapsto C$. On the
chosen cell some trace minor of size five is nonzero at $\sigma$
or $\tau$. It is homogeneous of degree at most twelve by
\eqref{eq:2.7}. Thus \eqref{eq:chain} with this minor bounds the
entire cell $m$. Even for the open cell the cost is $O(\kappa^7)$,
since $Q_{1234}=D^{-1/4}A_5/Z\le1$ by \eqref{eq:7.1}.
Summing over $m$ proves \eqref{eq:compare}.

\section{The linear upper bound and the contribution from the cusp}\label{s:11}

Write $N_6(X)$ for the number of isomorphism classes of sextic
fields of absolute discriminant at most $X$.

\begin{theorem}\label{thm:linear}
We have $N_6(X)\ll X$. The number of isomorphism classes of
orders $R$ in sextic fields satisfying $|\disc R|\le X$ is also
$O(X)$.
\end{theorem}

We prove the bound together with the cusp estimate needed to
remove the cutoff in the equidistribution argument. In
\eqref{eq:compare} Theorem~\ref{thm:5.5} counts the points of
trace rank six. We first treat the points of rank five.

\subsection{The contribution of a double point}

In characteristic zero trace rank five leaves one double point,
necessarily rational, and four simple points. We count first
the lattice in the quartic factor and then the trace forms and
bases that can occur on it.

\begin{proposition}\label{prop:double}
Let $1\ll L_0\le H_1\le\cdots\le H_4$, and put
\[
 V=\prod_i H_i,\qquad D=V/L_0^4,\qquad T'=\prod_{i<j}H_j/H_i .
\]
Use \eqref{eq:4.norm} with middle scales $H_i$ and last scale $L_0$.
Let $R$ range over sextic rings with
$R\otimes\Q=\Q[t]/(t^2)\times E$, where $E$ is any quartic
\'etale algebra. Among bases of $R/\Z$ for which
\[
 \|B^*\|,\quad \|(B^*)^{-1}\|,\quad
 \inf_{b\in\R^4}\|(C-\mathcal S_b)^\circ\|\ll1,
\]
the number of distinct pairs $(B,[C])$ is
$\ll DT'V^2(\log(2+V))^{O(1)}$.
\end{proposition}

\begin{proof}
Write $\lambda$ for the last coordinate and $\chi$ for the
character at the double point. Nonsingularity of $\lambda(xy)$
forces $\lambda$ to be nonzero on the nilpotent line and its
restriction to $E$ to be $\Tr(q\,\cdot)$ for some invertible
$q\in E$. Projection to $E$ and $\lambda$ identify $\ker\chi$ with
$E\oplus\Q$ with product $(v,r)(w,s)=(vw,\Tr(qvw))$. Hence
\[
 R\cap\ker\chi=\{(v,r)\in\Lambda\oplus\Z:r\equiv z(v)\pmod\nu\},
 \qquad z(vw)\equiv\Tr(qvw)\pmod\nu ,
\]
where $\Lambda$ is the image of $R\cap\ker\chi$ in $\OO_E$,
$\nu$ is the positive generator of the image under $\lambda$ of
the integral nilpotent line, and $z:\Lambda\to\Z/\nu\Z$ is additive.
In particular $\Lambda$ is a full multiplicatively closed lattice,
possibly without unit. Since $\chi(R)=\Z$, subtracting $\chi(x)1$
from $x\in R$ shows that $z$ is onto and identifies
$\ker\lambda/\Z$ with $U=\ker z$. Taking $(0,1)$ as rational last
vector gives $B(v,w)=\Tr(qvw)$ and $C(v,w)=vw$ in $E$.
Thus $q$ and the ordered basis of $U$ determine $(B,[C])$.

Let $P$ have as columns the basis of $U$ divided columnwise by
$H_i$ in real embedding coordinates. Then $\|P\|\ll1$. Indeed
choose real lifts by \eqref{eq:2.5} attaining the infimum above.
Divide the middle vectors by $H_i$ and the last vector by $L_0$,
and multiply $\lambda$ by $L_0$. The recovery formulas
\eqref{eq:recovery} now bound the whole multiplication table.
The character values are eigenvalues of multiplication, and their
differences from $\chi$ on the scaled middle vectors give the
entries of $P$. Put
\[
 D_E=|\Disc E|,\quad m=[\OO_E:\Lambda],\quad
 K_0=\frac{V}{\nu m\sqrt{D_E}},\quad t(\Lambda)=[\Lambda:\Lambda^2],
\]
where $\Lambda^2$ is the additive span of products.

\vspace{-.1in}
\paragraph{The local weight.}
At $p$ write $p^k=[\OO_{E,p}:\Lambda_p]$ and
$p^i=[\OO_{E,p}:\Lambda_p\OO_{E,p}]$. As in \eqref{eq:5.10},
some $v\in\Lambda_p$ has $[\OO_{E,p}:v\OO_{E,p}]\ll p^i$,
so $[\Lambda_p:\Lambda_p^2]\le[\Lambda_p:v\Lambda_p]\ll p^i$.
The order $\Z_p(1,1)+(0\times\Lambda_p)$ of index $p^k$ in
$\Z_p\times\OO_{E,p}$ determines $\Lambda_p$, giving
$O((1+k)^C p^k)$ possibilities by \eqref{eq:unweighted}.
Alternatively choose the ideal $\Lambda_p\OO_{E,p}$ and any
sublattice of index $p^{k-i}$ in it, giving
$O((1+k)^C p^{3(k-i)})$ possibilities by Hermite normal form.
Since $i+\min(k,3(k-i))\le5k/3$, the sum of $t(\Lambda)$ at
fixed $m$ has a multiplicative majorant $a_4$ with
$a_4(p^k)=C(1+k)^C p^{\lfloor5k/3\rfloor}$ for $k\ge1$. Hence
\[
 \sum_{m\le T}\frac{a_4(m)}{m^2}
 \ll\prod_{p\le T}\Big(1+\sum_{k\ge1}C(1+k)^Cp^{-\lceil k/3\rceil}\Big)
 \ll(\log(2T))^{C'} .
\]

\vspace{-.1in}
\paragraph{The trace forms.}
Fix $E,\Lambda,\nu$. Using trace duals, let $z_0\in\Lambda^\vee$ lift $z$.
The congruence on products gives $q-z_0=\nu w$ with
$w\in(\Lambda^2)^\vee$.
There are $t(\Lambda)$ possibilities for $w$ modulo $\Lambda^\vee$.
Each class restricts $q$ to one coset of $\Lambda^\vee$ and,
given $q$, determines $z$ by reduction of $q-\nu w$ modulo
$\nu\Lambda^\vee$.

Let $Q$ be the trace form of $L_0q$ and $s_1\ge\cdots\ge s_4$
the square roots of its absolute eigenvalues. We have
\[
 |\det P|\asymp K_0^{-1},\quad B^*=P^tQP,\quad
 s_4\gg1,\quad \prod_i s_i\asymp K_0 ,
\]
since $[\OO_E:U]=\nu m$ and $Q^{-1}=P(B^*)^{-1}P^t$.
In particular $1\ll K_0\le V$ and $s_2^2\ll K_0$.

Group the absolute values of the conjugates of $L_0q$ dyadically.
They lie between constant multiples of $1$ and $V^2$ by the
preceding bounds. In each occupied range fix one solution
$q_0,P_0,Q_0,B_0^*$ and write $u_j$ for the columns of $P_0$
before division by the scales $H_j$.
Write $q=q_0v$, so $\|v\|\ll1$. In each coset of $\Lambda^\vee$
the vector
\[
  (\Tr(q u_j))_{j=1}^4=Z_0v,\qquad Z_0=\diag(H_j/L_0)P_0^tQ_0 ,
\]
lies in a translate of $\Z^4$ since $u_j\in\Lambda$, even when
$U$ varies. But $|\det Z_0|\asymp DK_0$ and
$Z_0^{-1}=P_0(B_0^*)^{-1}\diag(L_0/H_j)$ is bounded since $L_0\le H_j$.
The disjoint half-open unit cubes centered at these vectors lie
in the image under $Z_0$ of a ball of bounded radius, giving
$O(DK_0)$ choices of $q$.

\vspace{-.1in}
\paragraph{The bases.}
For fixed $q,U$ diagonalize $Q$ orthogonally and multiply the rows
of the transformed $P$ by $s_i$ to obtain $G$ with $G^tJG=B^*$
for a sign matrix $J$. Then $\|G\|\ll s_2$, since the square
of the first entry of each column is bounded by the sum of the
other squares plus the absolute value of its $J$-norm.
Write $g=Gk$ with $k,k^{-1}$ bounded and $g^tJg=J$, using
the bounds on $B^*$ and its inverse. Attach to each basis the set
$g\mathcal U$, where $\mathcal U$ is a small fixed ball about $I$
in the space of real $4\times4$ matrices. These sets have constant
volume and overlap at most $O(T')$ times. Indeed, intersection
gives $\|(P^{(1)})^{-1}P^{(2)}\|\ll1$. Undoing the column divisions gives
an integral transition matrix with entries $O(H_j/H_i)$, and
there are $O(T')$ such matrices.

We claim that the region
\[
              \|Z\|\le T,\qquad \|Z^tJZ-J\|_{\rm op}\le1/2
\]
has volume $O(T^2\log(2T))$ for $T\ge1$. Take
$J=\diag(I_p,-I_{4-p})$ with $p\le2$, changing sign if necessary.
For fixed first $p$ columns $L$ the remaining columns cost bounded
volume. Indeed, complete $L$ by a $J$-orthonormal basis $N$ of
its negative orthogonal complement. Then $|\det(L,N)|\asymp1$.
Writing the remaining columns as $LA+NC$, the cross terms bound
$A$ and the last block then bounds $C$.

This suffices for $p=0$. Otherwise write
$L=\left(\begin{smallmatrix} A\\ U\end{smallmatrix}\right)$
with $A$ square. For fixed $U$ we have $A^tA=I+U^tU+E$ with
$\|E\|_{\rm op}\le1/2$. Under $A\mapsto W=A^tA$ Lebesgue measure
pushes forward to a constant times $(\det W)^{-1/2}dW$. For $p=1$ this is immediate,
and for $p=2$ use polar coordinates on the first column and
resolve the second parallel and perpendicular to it.
Thus the volume in $A$ is $O(\det(I+U^tU)^{-1/2})$. For $p=1$
integrating over $U\in\R^3$ gives $O(T^2)$. For $p=2$ write
$U=(u,v)$. The integrand is
$\ll(1+|u|)^{-1}(1+|v_\perp|)^{-1}$, where $v_\perp$ is the
projection perpendicular to $u\ne0$. Integration over $u$ and
the two components of $v$ gives $O(T^2\log(2T))$ as claimed.

The sets $g\mathcal U$ lie in this region for $T\asymp s_2$.
We obtain $O(T'K_0\log(2+V))$ bases per $q,U$, and hence
$O(DT't(\Lambda)K_0^2)$ pairs at fixed $E,\Lambda,\nu$ up to
logarithms. For fixed $\nu,m$ and dyadic $K_0$, the linear
field counts through degree four give $O(Y\log(2+Y))$ choices of
$E$ with $D_E\le Y\asymp V^2/(\nu m K_0)^2$, the logarithm
allowing for two quadratic factors. This cancels $K_0^2$ and
leaves, up to logarithms,
$DT'V^2\sum_{\nu\ge1}\nu^{-2}\sum_{m\ll V}a_4(m)m^{-2}$.
The local estimate proves the proposition.
\end{proof}

\subsection{Measuring the cusp}\label{s:measurecusp}

It suffices to count primitive sextic fields, since the imprimitive
groups contribute $O(X)$ by \cite[Table~2]{ALWW}. In applying
Theorem~\ref{thm:5.5} inductively we allow all groups at smaller
discriminants. For each primitive field $L$ in the shell
$X/2<|\disc L|\le X$ fix the reduced basis and dyadic shape of
\S\ref{s:bases}. The scale $(P\,P_\Pi)^2$ there is comparable
to $X$. Put
\begin{equation}\label{eq:cuspheight}
            J(L)=\max\{M,P_1/\ell(L)\}.
\end{equation}
By the trace-dual inclusion in the proof of
Proposition~\ref{prop:10.1}, every $a\in\mathcal A$ pairs
integrally with the wedges of the five trace-zero elements
$6x_i-\Tr(x_i)1$. These wedges span the dual over $\Q$, and
each has norm $O(P^2)$. Thus by \eqref{eq:generatorbounds}
\begin{equation}\label{eq:trianglebound}
            \ell(L)\gg P^{-2},\qquad
            J(L)\ll P_1P^2\ll P_1^{11}.
\end{equation}

\begin{proposition}\label{prop:cuspshell}
Assume $N_6(Y)\le C_*Y$ for $1\le Y\le X/2$. Fix a dyadic
shape and a sufficiently large $J$. The number of primitive
fields of this shape in the shell with $J\le J(L)<2J$ is
\begin{equation}\label{eq:cuspshell}
              \ll XJ^{-1/48}\big(C_*+(1+\log J)^2\big).
\end{equation}
\end{proposition}

\begin{proof}
Take
\[
            \kappa=J^{1/48},\qquad F=K\kappa,\qquad \zeta=1/2000,
\]
with $K$ as in \eqref{eq:compare}. We compare with boxes
shrunk by $\kappa$ up to fixed factors. All discriminants needed
in the induction are thus $O(X/\kappa^{12})\le X/2$ for $J$
sufficiently large. Fix one reduction for each triple
$(B,\mathcal L,A)$ of middle form, finite labels and selected
real chart.

\vspace{-.1in}
\paragraph{Fields with a short direction.}
If $\ell(L)\le P_1/F^6$, put a shortest vector last.
By Proposition~\ref{prop:manyhyp} each field supplies
$\gg DT'$ points, since its automorphism group has bounded
order. Give each point weight $1/(DT')$ and use \eqref{eq:compare}.
For trace rank six apply \eqref{eq:5.24} with the scales
\eqref{eq:scalesnew}, reducing $\kappa$ by a fixed factor if necessary.
The ratio of the extreme scales is $P/P_1\le M^4\ll J^4$.
The product in \eqref{eq:5.24} is now
$\prod_i(H_i/L_0)=D$, cancelling the multiplicity of hyperplanes.
Thus the contribution after comparison is
\begin{equation}\label{eq:aftercompare}
 \ll \kappa^7 X\kappa^{-8}\big(C_*+(1+\log J)^2\big),
\end{equation}
as desired.

For trace rank five, \eqref{eq:controlB} and the first test in
\eqref{eq:5.1} give the bounds on the middle form and product
in Proposition~\ref{prop:double}. We have one chart per form.
By Lemma~\ref{lem:3.7} the number of label tuples is at most
\[
 C^{\omega(s_3)}s_1^3s_2^2s_3\ll D_3(B)^4\ll X^{4\zeta}.
\]
Hence by Proposition~\ref{prop:double} the weighted contribution
after comparison is
\[
 \ll \kappa^7 X^{4\zeta}V^2(\log(2X))^{O(1)}
 \ll \frac{X}{\kappa}\,P_1^{11/6+120\zeta-2}(\log(2X))^{O(1)}
 \ll X/\kappa .
\]
Indeed $V^2\asymp X/P_1^2$, $X\ll P_1^{30}$ and
$\kappa^8=J^{1/6}\ll P_1^{11/6}$ by \eqref{eq:trianglebound}.

\vspace{-.1in}
\paragraph{Fields without a short direction.}
Suppose $\ell(L)>P_1/F^6$. Then $P_1/\ell(L)<F^6<J$, so that
$J\le M<2J$. Use the original bases of \S\ref{s:bases} with
weight $1/T$. If the pivot $m$ has any good descendant of width
at least $C_2\kappa$, including $m$ itself, apply \eqref{eq:chain}
with the discriminant. The comparison costs $O(\kappa^8)$, but the
product in \eqref{eq:5.24} is at most $\kappa^{-1}$ since
$\kappa\le M\le t_1$. This gives \eqref{eq:aftercompare} once again.

\vspace{-.1in}
\paragraph{The narrow pivots.}
Every occupied field cell is itself good. Hence it remains to
count points with
\begin{equation}\label{eq:narrow}
  1\ll Q_m\ll \kappa,\qquad Q_n\ll \kappa
     \quad\text{for every good descendant }n\text{ of }m.
\end{equation}
Write $Q=Q_m$. Reorder the weights of \eqref{eq:7.2} so that
$b_1\ge\cdots\ge b_5$, permuting the vertices with them, and put
\[
       W=b_1b_2,\qquad b_\Pi=\prod_i b_i=M^2/Q^2 .
\]
We have $W>1$ since $b_\Pi\gg J^2/\kappa^2$. The pair $12$ in this
ordering is therefore an edge. In the toggled coordinates
$(q,Y,\Pf(Y)/q)$ replace $Y$ by $Y+s q E_{12}$, where $E_{12}$
is the elementary bivector. This gives a line with integral direction
\[
                (0,q E_{12},d\Pf_Y(E_{12})).
\]
Its norm is $O(1/W)$, since each nonzero entry of the derivative
is a signed $Y_{kl}$ of width $Q b_k b_l$ and the corresponding
four-form has width $QW b_k b_l$. The direction is nonzero
modulo the field point. Multiplying by the bounded index $I_\lambda$
and applying $d_\lambda^{-1}$ as in Lemma~\ref{lem:10.2} gives
\begin{equation}\label{eq:widthline}
                   W\ll P/\ell(L)\ll t_1 \kappa^6 .
\end{equation}

By Lemma~\ref{lem:7.1} the count is $O(Q^8P_G)$, and even
$O(Q^7P_G)$ outside the open cell, since the logarithm occurs
only for $h_m\le6$. We estimate $P_G$ according as the two
largest weights pair with all the others or not.

If $b_2b_5\ge1$, multiply first the seven pairs meeting the
first two vertices. We obtain
\[
 P_G=W^2 b_\Pi^2
       \max\{1,b_3b_4,b_3^2 b_4 b_5,(b_\Pi/W)^2\}.
\]
Both middle terms are at most $b_\Pi/\sqrt W$, since
$1/b_5,b_3\le\sqrt W$. Substituting $b_\Pi=M^2/Q^2$ gives
\[
               Q^8P_G\le\max\{Q^4M^4W^2,Q^2M^6W^{3/2},M^8\}.
\]

If $b_2b_5<1$, the fifth vertex contributes at most $W$.
Group the six pairs on the other four vertices into three
matchings. Each matching contributes at most
$W\max(1,b_3b_4)$, since the product when both pairs contribute
is $b_1b_2b_3b_4$. Hence
\[
                      P_G\le W^4\max(1,b_3b_4)^3.
\]
We claim $b_3b_4\ll \kappa/Q$. We need only consider $b_3b_4>1$.
Then the first four vertices form a complete graph, with at most
one further edge. In the original ordering the three smallest
indices of this complete graph must lie in $m$. Thus $m=234$
or $134$, since $123,124,1234$ each give at least eight edges.
The four weights are respectively $A_2,A_3,A_4,A_5$ or
$A_1,A_3,A_4,A_5$. In both cases deleting $4$ multiplies the
pivot width by $b_3b_4=A_4A_5$. By Proposition~\ref{cor:descendants}
the resulting cell is good. Thus \eqref{eq:narrow} proves the
claim, giving $Q^7P_G\ll \kappa^7W^4$ in this case.

Combining the two bounds, using $M^4W^2\le\max(M^8,W^4)$
and \eqref{eq:widthline}, gives a count per triple of
\[
 \ll \kappa^4 M^8+\kappa^2 M^6W^{3/2}+\kappa^7 W^4
 \ll \kappa^4 M^8+\kappa^{11}M^6t_1^{3/2}+\kappa^{31}t_1^4 .
\]
By \eqref{eq:generatorbounds} we may use Corollary~\ref{cor:6.5}.
Summing over triples and dividing by $T$, the contribution is
\[
 \ll X\big(\kappa^4M^{-2/3}+\kappa^{11}M^{-1/3}+\kappa^{31}M^{-2/3}\big)
 \ll X/\kappa ,
\]
since $M\asymp \kappa^{48}$ gives the three powers $\kappa^{-28}$,
$\kappa^{-5}$ and $\kappa^{-1}$, respectively. This proves the proposition.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:linear}}

Assume as above that $N_6(Y)\le C_*Y$ up to $X/2$, with
$C_*\ge1$. At fixed dyadic $J$ there are $O((1+\log J)^4)$
possible shapes, since $1\le t_i\le M^4\le(2J)^4$ and
$X,t_1,\ldots,t_4$ determine $P$ up to bounded factors.
Summing Proposition~\ref{prop:cuspshell} over shapes and dyadic
$J>J_0/2$ gives, for $J_0$ sufficiently large,
\begin{equation}\label{eq:shape-tail}
 \#\{L\text{ primitive}:X/2<|\disc L|\le X,\ J(L)>J_0\}
          \ll (1+C_*)XJ_0^{-1/50}
\end{equation}
since the difference $1/48-1/50$ absorbs the logarithms.

For $J(L)\le J_0$ we have $M\le J_0$ and
$P/\ell(L)\le t_1 J_0\le J_0^5$. Thus the original bases
have $U\ll 1+J_0^{10}$ by Lemma~\ref{lem:10.2}. Each of
the sixteen cells has at most eleven parameters, all bounded
by $O(U)$, so there are $O_{J_0}(1)$ points per triple.
Corollary~\ref{cor:6.5} and the multiplicity $\gg T$ now give
$O_{J_0}(X)$ fields.

Fix $J_0$ so large that \eqref{eq:shape-tail} contributes at
most $C_*X/4$. Including the imprimitive fields, we have for
some absolute $C_2$
\[
       N_6(X)\le N_6(X/2)+C_2 X+\tfrac14 C_*X
                \le (C_2+\tfrac34 C_*)X .
\]

Choosing $C_*\ge\max(1,4C_2)$ now proves the field bound by
induction on successive dyadic intervals, starting with
$N_6(Y)=0$ for $Y<1$. The assertion for orders follows from
Corollary~\ref{cor:allorders}, proving Theorem~\ref{thm:linear}.
\qed

Let $\Lambda_L$ denote the orthogonal projection of $\OO_L$ modulo
$\R$ in real embedding coordinates, rescaled to covolume one.
Its shape is its class up to orthogonal transformations.

\begin{corollary}\label{cor:tails}
The number of primitive sextic fields in the shell
$X/2<|\disc L|\le X$ with $J(L)>J_0$ is $O(XJ_0^{-1/50})$,
uniformly for $X\ge1$ and $J_0$ sufficiently large.
Outside this set their shapes lie in a compact set
$\mathcal K(J_0)$ and $\ell(L)\gg_{J_0}X^{1/10}$.
\end{corollary}
\begin{proof}
We may now take $C_*$ absolute in \eqref{eq:shape-tail}.
For $J(L)\le J_0$ we have $P/P_1\le J_0^4$ and $\ell(L)\ge P_1/J_0$,
so the assertions follow from the normalized basis bounds
of \S\ref{s:bases}.
\end{proof}

\section{A mean value formula and the local masses}\label{s:12}

We turn to the main term. To count primitive pure spinors
in a given region we prove an analogue of Siegel's mean value
formula, averaging over the spin group. In
\S\S\ref{s:13} and~\ref{s:14} this average will arise as $B$
varies. To evaluate it, we pass from $(B,[C])$ to bases modulo
shears. The Jacobian and the size of the fiber give the
discriminant and automorphism factors in each local mass.

\subsection{A mean value formula for pure spinors}

Write $\Lambda=\mathbb S_{\Z}$ and let $\mathcal P^\circ$ be the
pure cone with its vertex removed. On the open set $x\ne0$ of
\eqref{eq:2.13}, put
\begin{equation}\label{eq:coneform}
 \omega=x^{-3}\,dx\wedge\bigwedge_{i<j}dY_{ij}.
\end{equation}
The order of the ten entries is fixed. The factor $x^{-3}$
gives $\omega$ degree eight under dilation, the same exponent
as in the integral point count of \S\ref{s:7}. We shall see that
$\omega$ extends to a nowhere vanishing form on $\mathcal P^\circ$
and that every linear automorphism $g$ of the cone satisfies
\begin{equation}\label{eq:halfjac}
             (g^*\omega)^{\otimes2}=\det(g)\,\omega^{\otimes2},
\end{equation}
with determinant taken on the ambient space of dimension sixteen.
Write $d\omega_v=|\omega|_v$, taking Lebesgue measure at infinity
and giving $\Z_p$ volume one at $p$.

Let $G$ be the split spin group of $E\oplus F$ over $\Q$, acting
on the even half-spin representation. Put
$\Gamma_G=G(\R)\cap\SL(\Lambda)$, and denote by $\Gamma_G(N)$
the kernel of reduction modulo $N$ in $\Gamma_G$.
Let $\mathcal P_p^{\rm prim}$ denote the pure integral vectors over
$\Z_p$ with at least one unit coordinate.

\begin{theorem}\label{thm:mean}
For any nonnegative Borel function $f$ on $\mathcal P^\circ(\R)$
we have, with invariant probability on the left,
\begin{equation}\label{eq:mean}
 \int_{G(\R)/\Gamma_G}
 \sum_{\substack{v\in\Lambda\ {\rm primitive}\\v\ {\rm pure}}}
    f(gv)\,dg
 =
 \int_{\mathcal P^\circ(\R)} f\,d\omega_\infty
 \prod_p (1-p^{-8})(1+p^{-3}).
\end{equation}
\end{theorem}

\begin{proof}
Pair exterior vectors $s,t$ by the top coefficient of
$\operatorname{rev}(s)\wedge t$, where reversal in degree $j$
has sign $(-1)^{j(j-1)/2}$. This pairs opposite parities
perfectly and symmetrically. Clifford vectors are self-adjoint
(for contraction use the product rule on a vanishing six-form),
so Clifford reversal is adjunction. The exterior and contraction
exponentials and even products of toggles have Clifford norm one.
For $A\in\GL(F)$, the operator $\bigwedge A$ normalizes Clifford
multiplication and scales the pairing by $\det A$. Hence
$\mu\bigwedge A\in G$ if $\mu^2\det A=1$. Taking
$A=\diag(\mu^{-2},1,1,1,1)$ gives any multiplier on the scalar
line, integrally for a unit $\mu$. Toggling a nonzero coordinate
into $x$ and applying $W_{-Y/x}$ thus proves transitivity on
$\mathcal P^\circ$ over any field of characteristic zero.

The stabilizer of $1$ is $H=\SL(F)\ltimes\bigwedge^2 F^*$.
Indeed, it preserves the annihilator $F^*$ of $1$, so on
$F^*\oplus F$ it acts by a change of basis and a skew shear.
These lift to an exterior action and a contraction exponential.
The lift is unique up to scalars since Clifford multiplication
generates the full matrix algebra. Fixing $1$ determines the
scalar, and the norm condition gives $\det A=1$. The action
on even spinors is faithful, since in its kernel the contraction
vanishes and $\bigwedge^2 A=I$, whence $A=\pm I$ and $\det A=1$
forces $A=I$.

Both $G$ and $H$ are unimodular. The quotient of rational
invariant differentials gives an invariant volume form on
$G/H=\mathcal P^\circ$. On $x\ne0$, invariance under
$Y\mapsto Y+x\beta$ makes it $a(x)\,dx\wedge dY$. The element
$\mu\bigwedge A$ above multiplies $x$ by $\mu$ and
$dx\wedge dY$ by $\mu^{11}(\det A)^4=\mu^3$. Thus $a(x)$ is
a constant times $x^{-3}$, giving \eqref{eq:coneform}. This
also proves \eqref{eq:halfjac} on $G$, which has no nontrivial
characters. For the remaining generators of
Proposition~\ref{prop:2.7}, scalars act on $\omega$ with degree
eight and $D(c,A)$ acts by $c^{10}(\det A)^4$, as required.

Let $K_p$ be the stabilizer of $\Lambda_p=\Lambda\otimes\Z_p$
in $G(\Q_p)$. Toggling a unit coordinate as above gives
$\mathcal P_p^{\rm prim}=K_p\cdot1$. Each residue class in
this set modulo $p^r$ has measure $p^{-11r}$. Indeed by toggling
we may take $x$ to be a unit, and the eleven coordinates in
\eqref{eq:coneform} then determine the others integrally. The number of classes modulo $p$ is
\[
 (p-1)\sum_m p^{k_m}=(p-1)\prod_{i=1}^4(1+p^i),
\]
by the cells of \S\ref{s:7}, whose Pfaffian formulas lift every
such class, also at $2$. Hence
\begin{equation}\label{eq:spinlocal}
 \nu_p^0:=\omega_p(\mathcal P_p^{\rm prim})
      =(1-p^{-1})\prod_{i=1}^4(1+p^{-i})
      =(1-p^{-8})(1+p^{-3}).
\end{equation}

Over the adeles $\mathbb A$ of $\Q$, the simply connected
semisimple groups $G$ and $\SL(F)$ have Tamagawa number one
by \cite{Kottwitz}. The same holds for $H$, since its unipotent
radical is a vector group on which $\SL(F)$ acts with determinant
one and $\vol(\mathbb A/\Q)=1$.
Put $\widetilde f=f\prod_p{\bf1}_{\mathcal P_p^{\rm prim}}$.
Unfolding the sum over $\mathcal P^\circ(\Q)=G(\Q)/H(\Q)$
and integrating out $H(\mathbb A)/H(\Q)$ gives
\[
 \int_{G(\mathbb A)/G(\Q)}\sum_{v\in\mathcal P^\circ(\Q)}
            \widetilde f(gv)\,dg
   =\int_{G(\mathbb A)/H(\mathbb A)}\widetilde f(g1)\,d\dot g .
\]
By local transitivity the right side gives the right side of
\eqref{eq:mean}, the rational multiple of $\omega$ canceling by
the product formula. On the left, since $G$ is simply connected
and $G(\R)$ noncompact, strong approximation
\cite[Theorem~7.12]{PR} identifies
$(\prod_p K_p)\backslash G(\mathbb A)/G(\Q)$ with
$G(\R)/\Gamma_G$, with invariant probability. At the finite
identity the sum selects precisely the primitive integral
vectors, proving \eqref{eq:mean}.
\end{proof}

\subsection{Change of variables to a basis of a sextic algebra}

Let $L$ be an \'etale sextic algebra over $k=\Q_v$. A basis of
$L/k$ modulo shears depends on $25-4=21$ parameters, accounted
for by the ten entries of $B$ and the eleven dimensions of
$\mathcal P_B$.

For nonsingular $B$, write $dT$ and $db$ for product measure
in the twenty trilinear entries and the four translations of
\eqref{eq:2.5}. In a spinor chart $\chi$ put
\[
  d\nu_B=|\det B|_v^{-10}\,dT/db=j_\chi\,d\sigma,\qquad
  d\mu_B=j_\chi^{1/2}d\omega_v .
\]
Here $d\sigma$ is product measure in sixteen variables, so the
measure $d\mu_B$ on the cone is independent of $\chi$ by
\eqref{eq:halfjac}. For a chart taking the projected lattice of
a label onto $\Lambda_p$, we have $j_\chi=1$, since the
unprojected lattice has measure $|\det B|_p^{10}$ and the
translation lattice has measure one by Theorem~\ref{thm:3.1}.
For a rational chart of Corollary~\ref{cor:3.6} the product
formula then gives $j_\chi=1$ also at infinity.

For future use, under $B'=sV^tBV$ and the simultaneous change
\eqref{eq:2.7}, we obtain
\begin{equation}\label{eq:scalemeasure}
 dB'=|s|_v^{10}|\det V|_v^5\,dB,\qquad
 d\mu_{B'}=|s|_v^{-8}|\det V|_v^{-2}\,d\mu_B .
\end{equation}
Here $dB$ is product measure on the ten independent entries. Indeed
$T'=sT(V\,\cdot,V\,\cdot,V\,\cdot)$ and $b'=s^{-1}V^{-1}b$,
so the multiplier on $d\nu_B$ is
$|s|_v^{-16}|\det V|_v^{-4}$.

Fix a basis of $L/k$ and let $D_L$ be its discriminant upon
adjoining $1$ to any lifts. Write a second basis as the columns
of $M\in\GL_5(k)$. For the last row $\lambda$ of $M^{-1}$
put $q_i=\lambda(\bar e_i)$ in split coordinates. Thus
$\det B\ne0$ precisely when $\prod_i q_i\ne0$ by \S\ref{s:affine}.
Modulo right shears we use the quotient measure
\[
 \mathcal U=\left\{n(b)=
  \begin{pmatrix}I_4& b\\0&1\end{pmatrix}\right\},
 \qquad d^\times M=\frac{dM}{|\det M|_v^5},\qquad
 d\dot M=d^\times M/db .
\]

\begin{proposition}\label{prop:jac}
On the open set $\det B\ne0$, the map from bases modulo
shears to pairs $(B,[C])$ has fibers of size $|\Aut_k(L)|$
over its image and Jacobian
\begin{equation}\label{eq:jac}
          dB\,d\mu_B=|c|_v^{1/2}|D_L|_v|\det M|_v^2\,d\dot M,
\end{equation}
where $c\in\Q^\times$ is independent of $v$ and $L$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:2.1} two bases give the same $(B,[C])$
if and only if they differ by a shear and an automorphism of $L$.
Such an automorphism is unique, since an automorphism inducing
a shear on $L/k$ is unipotent of finite order, hence trivial.

Since $\Delta_B([C])\ne0$, the cone is smooth at $[C]$. An
infinitesimal variation fixing $B,[C]$ can be adjusted by a
shear to fix $C$ by \eqref{eq:2.5}. The recovery formulas then
fix the entire table \eqref{eq:2.1} to first order, so the
variation of the lifted basis is a derivation of $L$, hence
zero by separability. The differential is therefore nonsingular.

Take first the split algebra with the first five idempotents as
basis modulo scalars, so $D_L=1$. We compare the tensor squares
of rational differentials in \eqref{eq:jac}. In a chart obtained
by local diagonalization with nonzero pivots and fixed distinct
interpolation points as in \S\ref{s:2}, put
$J_\chi=(\det B)^{-10}(dT/db)/d\sigma$ before taking absolute
values. The tensors $J_\chi(dB\wedge\omega)^{\otimes2}$ are
regular and nowhere zero and agree by \eqref{eq:halfjac}, since
wedging with $dB$ removes terms from variation of $B$. Dividing
their pullback by $((\det M)^2 d\dot M)^{\otimes2}$ gives a
regular unit on $\GL_5$ where $\prod_i q_i\ne0$.
Under inversion the $q_i$ become the five entries of the last row
and the negative of their sum. Thus they are pairwise nonassociate
primes in $\Q[\GL_5]$. By unique factorization and symmetry in
the six letters the ratio is
\[
                  c\,(\det M)^j\Big(\prod_i q_i\Big)^k
\]
for some $j,k\in\Z$, $c\in\Q^\times$. Right multiplication by
$\diag(V,s^{-1})$ scales $d\dot M$ by
$|s|_v^4|\det V|_v$, since it changes the shear parameter to
$s^{-1}V^{-1}b$. Thus both measures in \eqref{eq:jac} have
multiplier $|s|_v^2|\det V|_v^3$ by \eqref{eq:scalemeasure}.
Taking first $s=1$ and then $V=I$ shows that $j=k=0$,
since the $q_i$ are multiplied by $s$.

For a general $L$, pass to the splitting field. Left multiplication
by the embedding matrix on the quotient preserves the Haar
differential and the right shear, and its determinant squared is
$D_L$. The resulting identity of tensor squares descends to $k$,
giving \eqref{eq:jac}.
\end{proof}

\subsection{The local factors}

For a set $\Sigma_p$ of sextic \'etale algebras over $\Q_p$ up to
isomorphism, integrate $dB\,d\mu_B$ over all integral points
$(B,[C])$ corresponding to maximal orders in the members of $\Sigma_p$,
summing over the finite labels at $p$. Denote this volume by
$m_p(\Sigma_p)$. We claim
\begin{equation}\label{eq:pmax}
 m_p(\Sigma_p)=|c|_p^{1/2}
 \prod_{i=1}^5(1-p^{-i})\,
 \sum_{L\in\Sigma_p}\frac{|\disc\OO_L|_p}{|\Aut_{\Q_p}L|}.
\end{equation}
Indeed the integral bases form $\GL_5(\Z_p)$ relative to a
basis of $\OO_L/\Z_p$. Off the null set $\prod_i q_i=0$ each
gives a unique label by Theorem~\ref{thm:3.1}. The fiber size
in Proposition~\ref{prop:jac} is unchanged since automorphisms
preserve $\OO_L$ and shears between integral bases are integral.
Now apply \eqref{eq:jac} with $\vol(\mathcal U(\Z_p))=1$ and
$\vol(\GL_5(\Z_p))=\prod_{i=1}^5(1-p^{-i})$.

For the unrestricted set $\Sigma_p$ the sum in \eqref{eq:pmax}
is, by the mass formula for \'etale algebras \cite{Mass},
\begin{equation}\label{eq:masspoly}
              1+p^{-1}+2p^{-2}+3p^{-3}+3p^{-4}+p^{-5}.
\end{equation}
The coefficients are the numbers of partitions of $j$ into at
most $6-j$ parts, for $0\le j\le5$.

At the infinite place the pushforward of $d^\times M$ on
$\GL_5(\R)/\GL_5(\Z)$ by $t=|\det M|$ is
\begin{equation}\label{eq:archmass}
                 \left(\prod_{i=2}^5\zeta(i)\right)\frac{dt}{t}.
\end{equation}
Indeed choose the positive determinant representatives. Dividing
$d^\times M$ by $dt/t$ gives the rational Haar differential on
$\SL_5$, whose volume on $\SL_5(\Z_p)$ is
$\prod_{i=2}^5(1-p^{-i})$ by reduction modulo $p$. Strong
approximation and Tamagawa number one give \eqref{eq:archmass}.
On $a\le |D_L|t^2\le b$ the integral of $|D_L|t^2$ is therefore
$\tfrac12(b-a)\prod_{i=2}^5\zeta(i)$.

\section{Joint equidistribution of the two lattices}\label{s:13}

Bounding the entries of a form $B$ of signature $(2,2)$
restricts the bases of a lattice of rank four, while the points
we count belong to a spinor lattice of rank sixteen. To apply
the mean value formula we prove joint equidistribution of these
two lattices along the orbits of $\operatorname{SO}(B)$ as the
squareclass of $\det B$ leaves every finite set. In both factors
the same pair of rulings detects this squareclass. They give two
spaces of binary quadratics in the first factor and the two
spaces of binary quartics of \S\ref{s:7} in the second.

\subsection{The two group actions}

Write $A=\SL_4(\R)$ and henceforth $G=\operatorname{Spin}(5,5)(\R)$
in the half-spin representation. The space $\mathcal V$
of the ten quadrics \eqref{eq:2.13} is the vector representation of
$G$. Indeed, under the pairing of opposite spinors in \S\ref{s:12},
the map
\[
       a\longmapsto \big(\sigma\longmapsto
                            \langle c(a)\sigma,\sigma\rangle\big)
\]
is equivariant, since Clifford vectors are self-adjoint and an
element of the spin group has inverse equal to its reversal.
For $a\in F$ the map gives the coefficients of $2x\alpha-Y\wedge Y$,
and for $a\in E$ those of $2Yz$, up to signs. Thus it identifies
$E\oplus F$ with $\mathcal V$, on which we use the action by inverse
substitution.

The group $G$ is connected, since it covers the identity component
of $\operatorname{SO}(5,5)$ and a rotation in a definite two-plane
joins $1$ to $-1$. By Proposition~\ref{prop:2.7} every real change
of spinor chart is a positive scalar times an element of $G$,
possibly followed by the integral involution $\iota=D(-1,I)$.
Indeed $D(c,U)=D(1,\sqrt c\,U)$ for $c>0$, and
$D(1,U)=D(1,-U)$, so we may take $\det U>0$ and use
$(\det U)^{-1/2}D(1,U)\in G$ by \S\ref{s:12}. Over $\C$,
$\iota=D(1,iI)$ is a scalar times an element of the complex spin
group. Hence the real involution $\iota$ normalizes $G$.

Put $B_0=\diag(1,1,-1,-1)$, $J=\operatorname{SO}(B_0,\R)^\circ$,
and fix a chart $\chi_0$ of Corollary~\ref{cor:3.6} for $B_0$.
Given $B=d\,g^t B_0g$ with $d>0$ and $g\in A$, put
\[
 r(g)[C]=[gC(g^{-1}\cdot,g^{-1}\cdot)]\in\mathcal C_{B_0}
                  \qquad([C]\in\mathcal C_B).
\]
This is an isomorphism of cones by \eqref{eq:2.7}. The same formula
gives the action $r_B$ of $\operatorname{SO}(B)$ on $\mathcal C_B$.
By connectedness and the triviality of characters,
$\rho(h)=\chi_0r_{B_0}(h)\chi_0^{-1}$ maps $J$ into $G$.
For $B$ integral with labels $\mathcal L$ take $\chi_B$ carrying
$\Gamma_{\mathcal L}$ onto $\mathbb S_\Z$ as in Corollary~\ref{cor:3.6}.
Replacing $\chi_B$ by $\iota\chi_B$ if necessary we have
\begin{equation}\label{eq:periodnorm}
              y=d^{-1}\chi_0 r(g)\chi_B^{-1}\in G.
\end{equation}
Indeed $j_\chi=1$ in both charts, and \eqref{eq:scalemeasure}
with $s=d^{-1},V=g^{-1}$ gives the multiplier $d^8$ on the cone.
Division by $d$ cancels this multiplier since $\omega$ has degree
eight. Thus for $h\in J$
\begin{equation}\label{eq:period}
   y^{-1}\rho(h)y=\chi_B r_B(g^{-1}hg)\chi_B^{-1}.
\end{equation}

Let $J$ act by $h\mapsto(h,\rho(h))$ on the left on
\[
 \mathcal X=(A/\Gamma_4)\times(G/\Gamma_G(N)),\qquad
 \Gamma_4=\SL_4(\Z).
\]
Here $N$ is any fixed positive integer. The product lattice is
a congruence subgroup, since the half-spin representation is
rational and faithful.

\begin{theorem}\label{thm:equid}
The $J$-orbit of $(g\Gamma_4,y\Gamma_G(N))$ in $\mathcal X$ is
closed and has finite invariant volume. As the class of $\det B$
in $\Q^\times/\Q^{\times2}$ leaves every finite set, the invariant
probability measures on these orbits tend to the product of the
invariant probability measures on the two factors. This holds for
all choices of the label tuple and of the rational chart $\chi_B$
of Corollary~\ref{cor:3.6} satisfying \eqref{eq:periodnorm}.
\end{theorem}

\subsection{Proof of Theorem~\ref{thm:equid}}

Conjugating the image of $J$ by $(g,y)^{-1}$ gives, by
\eqref{eq:period}, the real identity component of the graph
of $s\mapsto\chi_B r_B(s)\chi_B^{-1}$ on $\operatorname{SO}(B)$.
This is a semisimple group defined over $\Q$, since the map is
rational and takes values in the spin group by Zariski density.
Thus the orbit is closed of finite volume by Borel and
Harish-Chandra~\cite{BHC}.

Consider the two orthogonal representations
\[
    U_3=\bigwedge\nolimits^2\R^4,\qquad U_5=\mathcal V
\]
of $A$ and $G$, respectively, using the exterior product on
$U_3$. Their Lie algebras are the full orthogonal Lie algebras
in these representations, by simplicity and dimension. Under
the two binary groups covering $J$, in both cases we have
\begin{equation}\label{eq:twoquartics}
 U_m=V_{m,1}\oplus V_{m,2}
     \simeq \Sym^{m-1}E_1\oplus\Sym^{m-1}E_2,\qquad m=3,5,
\end{equation}
where $E_i$ is the standard representation of the $i$th
$\SL_2$. For $m=3$ take the exterior square of $E_1\otimes E_2$,
and for $m=5$ use \eqref{eq:7.5}. The summands are inequivalent
and self-dual, hence orthogonal and nonsingular. Thus the Lie
algebra centralizer of $J$ is zero in both factors, since a
skew-adjoint endomorphism scalar on each summand vanishes.

In the rational coordinates obtained by applying $(g,y)^{-1}$,
each summand in \eqref{eq:twoquartics} has field of definition
$\Q(\sqrt{\det B})$. Indeed, it is the subspace killed by one
of the two simple ideals of $\mathfrak{so}(B)_{\overline\Q}$.
Identify this Lie algebra with $\bigwedge^2 W$ by $B$ and put
\[
      u\wedge *v=(\bigwedge\nolimits^2 B)(u,v)\,\omega_W ,
\]
where $\omega_W$ is the exterior product of the basis vectors.
The operator $*$ commutes with $\operatorname{SO}(B)$ and has
trace zero and square $(\det B)I$, as a diagonal basis shows.
Its eigenspaces are therefore the two ideals. Galois interchanges
them precisely when it interchanges the two square roots, proving
the assertion for both representations by \eqref{eq:period}.

Every orbit of a proper intermediate group $K$ between $J$
and $A\times G$ thus gives at most one squareclass. To see this,
at least one Lie algebra projection is proper, since a subalgebra
surjecting onto two nonisomorphic simple factors is their direct
sum (its intersections with the factors are ideals).
In that projection we have
\[
 \mathfrak{so}(U_m)=\mathfrak{so}(V_{m,1})\oplus
 \mathfrak{so}(V_{m,2})\oplus(V_{m,1}\otimes V_{m,2}).
\]
The last summand is irreducible and is the only one on which
both binary groups act nontrivially. A nonzero projection to it
would give the entire summand by complete reducibility, and its
brackets span both diagonal blocks by fixing a nonisotropic vector
on one side and varying the vectors on the other. Hence $K^\circ$
preserves the two summands of \eqref{eq:twoquartics}. They are
its only irreducible subspaces, as this already holds for $J$.
Thus $K$ permutes them. The transported pair is fixed on the
orbit up to the rational lattice group. Hence the field of
definition of either member is fixed, as claimed.

We may now apply Einsiedler, Margulis and Venkatesh~\cite{EMV}
after inversion, since $J$ is connected semisimple without
compact factors and its Lie algebra centralizer is zero.

For sufficiently large $V$, their Theorem~1.3 approximates
our measure on each $f\in C_c^\infty(\mathcal X)$ to within
$O_f(V^{-\delta})$, $\delta>0$, by invariant probability on a
closed intermediate orbit \emph{containing} ours and of volume
at most $V$. By \cite[Lemma~3.4.1 and (1.3)]{EMV}, only finitely
many intermediate groups and such orbits occur. Outside the
finitely many squareclasses arising from proper ones the
approximating measure is product Haar probability, uniformly in
the labels and chart. Letting $V\to\infty$ proves the theorem,
also for bounded continuous tests since the limit has mass one.

\section{The main term for the count in a bounded region}\label{s:14}

As in \S\ref{s:countintro}, put $H=X^{1/10}$, $b=B/H$ and
$s=[C]/H$. By \eqref{eq:coneform} and \eqref{eq:scalemeasure},
\[
     d\mu_{Hb}(Hs)=H^{-8}H^8\,d\mu_b(s)=d\mu_b(s),
           \qquad dB=H^{10}\,db .
\]
We truncate the contribution of each labelled form to apply
Theorem~\ref{thm:equid} to bounded functions. Theorem~\ref{thm:mean}
removes the truncation in the integral and Corollary~\ref{cor:tails}
will allow us to remove it in the field count.

\subsection{Averaging the forms}

At a prime $p$ let $n_p(B)$ count the labels and put
\[
       m_p^0=\nu_p^0\int_{\Sym_4(\Z_p)} n_p(B)\,dB
\]
with $\nu_p^0$ as in \eqref{eq:spinlocal}. For a finite set $P$
of primes prescribe at each $p\in P$ maximality in a member of a
set $\Sigma_p$ of sextic \'etale $\Q_p$-algebras. For a label
$\mathcal R_p$ let $r_p(B,\mathcal R_p)$ be the fraction of
primitive pure points meeting this test, measured with
$d\mu_B/\nu_p^0$ in its lattice. Put $w_p(B)=\sum_{\mathcal R_p}
r_p(B,\mathcal R_p)$ at these primes and $w_p(B)=n_p(B)$ elsewhere.
Thus by \S\ref{s:12}
\[
       \nu_p^0\int w_p(B)\,dB=
       \begin{cases}m_p(\Sigma_p)&p\in P,\\m_p^0&p\notin P.\end{cases}
\]

For any continuous compactly supported $f_0$ on the real
nonsingular forms we have
\begin{equation}\label{eq:weightedforms}
 H^{-10}\sum_B f_0(B/H)\prod_p w_p(B)
    \ \longrightarrow\ \int f_0(b)\,db\prod_p\int w_p(B)\,dB ,
\end{equation}
summing over nonsingular integral symmetric forms. Indeed the local weights
are locally constant at nonsingular forms by invariance under
integral change of basis. For $B'$ close to $B$, the binomial
series for $(I+B^{-1}(B'-B))^{1/2}$ gives such a change, also
at $2$. With $e_j=v_p(s_j(B))$ the $p$-part $W_p$ of the
majorant $\mathcal W$ of \eqref{eq:6.1} satisfies
\[
         \int_{e_3=a}W_p(B)\,dB\ll p^{-2a}\quad(a\ge1)
\]
by the proof of \eqref{eq:6.5}. On $e_3=0$ there is one label,
so $m_p^0=1+O(p^{-2})$. Retain only $p\le T$ and require
$p^{e_3}\le T$ at these primes, taking $T$ larger than all primes
in $P$. The truncated formula follows by Riemann sums and the
Chinese remainder theorem, since the bounded local factors are
continuous off null sets. The local products converge by the
displayed bound. The change on the left is supported on
$s_3(B)>T$ and is majorized in absolute value by the sum with
$2|f_0(B/H)|\mathcal W(B)$ there. Its upper limit is $O_{f_0}(T^{-3/4})$
by \eqref{eq:6.2} with $\alpha=\beta=\gamma=1$ and $\eps=1/4$.

Consequently there are $O(H^{10})$ labelled forms in any such
compact region, and $o(H^{10})$ in each fixed determinant
squareclass $d$. Indeed, with all labels allowed we may insert
the further conditions $\det B\bmod p\in d\{t^2:t\in\F_p\}$ at arbitrarily
many fixed odd primes not dividing a squarefree representative
of $d$. Each reduces the local integral by a factor at most
$1/2+O(1/p)$. The determinant is linear in $B_{44}$ with
nonzero slope except where the leading ternary minor vanishes
modulo $p$, a set of measure $O(1/p)$, and the total weight
where $e_3>0$ is $O(p^{-2})$.

\subsection{Averaging the spinors}

Let $F(b,s)\ge0$ be continuous of compact support where
$b$ has signature $(2,2)$ and the algebra is \'etale, extended
by zero. For each $(B,\mathcal L)$ sum $F(B/H,[C]/H)$ over
all primitive pure points in $\Gamma_{\mathcal L}$, obtaining
$W_F$. Give each point its indicated weight times
\[
                   k_D=\min(1,D/W_F)
\]
with $k_D=1$ when $W_F=0$. Thus the total is at most $D$.
Only now impose the local tests at $P$, and denote the resulting
sum over all labelled forms by $\mathcal N_D(F,\Sigma;H)$.
We prove
\begin{equation}\label{eq:compactavg}
 \lim_{D\to\infty}\lim_{H\to\infty}H^{-10}\mathcal N_D(F,\Sigma;H)
   =\int F(b,s)\,db\,d\mu_b(s)
                \prod_{p\in P}m_p(\Sigma_p)\prod_{p\notin P}m_p^0 .
\end{equation}

Use the notation of \S\ref{s:13}. For $b=au^t B_0u$ with
$a>0$, $u\in A$, put $L_{a,u}=a\,r(u)^{-1}\chi_0^{-1}$.
This takes $d\omega_\infty$ to $d\mu_b$ by
\eqref{eq:scalemeasure} with scalar $a^{-1}$ and $V=au$. For $z\in G$
write
\[
 W(a,u,z)=\sum_{v\in\Lambda}^{*} F(b,L_{a,u}zv),\qquad
 J_D(b)=\int_{G/\Gamma_G}\min(D,W(a,u,z))\,dz ,
\]
where the star requires primitivity and purity and $dz$ is
invariant probability. This average is independent of $u$, since
the action of $\operatorname{SO}(B_0,\R)$ takes values in $G$
by Zariski density of $J$. The sum is locally finite, so local
sections and bounded convergence give continuity of $J_D$, which
has compact support. By Theorem~\ref{thm:mean},
\begin{equation}\label{eq:spinavg}
       J_D(b)\ \uparrow\
         \int F(b,s)\,d\mu_b(s)\prod_p\nu_p^0 .
\end{equation}

For an integral $B=d g^tB_0g$ take $a=d/H$ and $y$ as in
\eqref{eq:periodnorm}. Then $L_{a,g}y=H^{-1}\chi_B^{-1}$.
In this chart the local tests select a set of classes of $v$
modulo a fixed $N$ by Lemma~\ref{lem:pmaxlevel}. To form
$f(a,u,z)$, multiply each summand of $W(a,u,z)$ by $k_D$
computed from the unrestricted sum, and retain the prescribed
classes. This gives a bounded continuous function of $z$ on
$G/\Gamma_G(N)$ with average
\[
            J_D(b)\prod_{p\in P}r_p(B,\mathcal R_p).
\]
Indeed $k_D$ is constant on each fiber over $G/\Gamma_G$.
By strong approximation and the local transitivity of \S\ref{s:12},
$\Gamma_G$ acts transitively on primitive pure classes modulo $N$.
Averaging the indicator of the local tests over the fiber therefore
gives the same factor $\prod_{p\in P}r_p(B,\mathcal R_p)$ for every
primitive pure $v$.

\subsection{Passing from an orbit to the sum}

Subtract this average from $f$ to get $E(a,u,z)$. We show that
its total contribution is $o(H^{10})$. We need only consider
$\Gamma_4$-orbits of labelled forms for which some $B/H$ lies
in the projection of $\operatorname{supp} F$. Thus $a^4=\det(B/H)$
stays in a compact subset of $(0,\infty)$.
For $\gamma\in\Gamma_4$ transport the labels to $\gamma^tB\gamma$
and take the chart $\chi_B r(\gamma)$. Since $r(g\gamma)=r(g)r(\gamma)$,
both $y$ in \eqref{eq:periodnorm} and the residue test are unchanged.
Write $\Delta=\operatorname{Stab}_{\Gamma_4}(B,\mathcal L)$.

Choose $\eta\ge0$ continuous of compact support on $A$ such that
\[
             \int_J\eta(hu)\,dh=w(u^tB_0u),
\]
where $w$ is nonnegative, continuous of compact support and one on the forms
in the projection of $\operatorname{supp}F$ normalized to
determinant one. This is possible by local sections on the finite
cover $J\backslash A$ of the space of these normalized forms.
Periodize by putting
\[
       P_\eta E(a,u,z)=\sum_{\gamma\in\Gamma_4}
                              \eta(u\gamma)E(a,u\gamma,z).
\]
The sum is locally finite with bounded overlap, since
$(\operatorname{supp}\eta)^{-1}\operatorname{supp}\eta$ meets
$\Gamma_4$ in a finite set. For the orbit probability $\mu$ of
Theorem~\ref{thm:equid}, unfolding gives
\begin{equation}\label{eq:unfoldB}
 \frac{\sum_{\gamma\in\Delta\backslash\Gamma_4}E(a,g\gamma,y)}
      {\sum_{\gamma\in\Delta\backslash\Gamma_4}w(\gamma^t B\gamma/d)}
       =\frac{\int P_\eta E(a,u,z)\,d\mu}
                    {\int P_\eta 1(u,z)\,d\mu}.
\end{equation}
Indeed take $\Delta'\subset\Delta$ given by
$g\gamma g^{-1}\in J$ and $y^{-1}\rho(g\gamma g^{-1})y\in\Gamma_G(N)$.
It has finite index by \eqref{eq:period}, since $\Delta$ preserves
the lattice. Also $g\Delta'g^{-1}$ has finite index in the
orbit stabilizer since the integral stabilizer of $B$ permutes
the finitely many label tuples. Unfold on $J/(g\Delta'g^{-1})$.
As $L_{a,hu}\rho(h)=L_{a,u}$, only $\eta$ varies along $J$
in each summand. Integration gives the weight $w$, which is one
on the support of $E$. Both sums descend to $\Delta$ since it
preserves the local tests, and the index and volume factors cancel.

The right side tends to zero as the squareclass leaves finite
sets. Indeed the denominator has positive Haar limit, and the
numerator has Haar average zero by construction. This holds
uniformly since the residue test has finitely many possibilities
and $a$ ranges over a compact interval. Along any subsequence
with $a\to a_0$ and fixed test, $\delta_a\otimes\mu$ converges
weakly to $\delta_{a_0}$ times product Haar probability, and
$P_\eta E$ is bounded continuous by bounded overlap.
Thus, given $\eps>0$, the ratio is at most $\eps$ in absolute
value outside finitely many squareclasses. The denominators on
the left sum to $O(H^{10})$ by \eqref{eq:weightedforms}, since
$a$ stays in this compact interval. Each exceptional squareclass
contributes $o(H^{10})$ since $|E|\le D$. This proves the assertion.

We may therefore replace the sum for each labelled form by its
spinor average with total error $o(H^{10})$. Summing the labels
and applying \eqref{eq:weightedforms} gives
\[
 \lim_{H\to\infty}H^{-10}\mathcal N_D(F,\Sigma;H)
          =\int J_D(b)\,db\prod_p\int w_p(B)\,dB .
\]
Now \eqref{eq:spinavg} and monotone convergence give
\eqref{eq:compactavg}.

\section{The density of discriminants of sextic fields and orders}\label{s:15}

\subsection{The sieve for maximality}\label{s:sieve}

Fix $L_\infty=\R^{6-2i}\times\C^i$. At each prime $p$ prescribe
a set $\Sigma_p$ of sextic \'etale $\Q_p$-algebras, unrestricted
outside a finite set $P_0$. Let $F$ be as in \S\ref{s:14},
supported on the real algebra $L_\infty$. Sum $F(B/H,[C]/H)$
over the maximal orders in $S_6$-fields satisfying these conditions,
with a basis modulo integral shears. Denote this sum by $T^{S_6}(F;H)$,
and by $T(F;H)$ the analogous sum for all primitive sextic fields.
We claim that
\begin{equation}\label{eq:fieldidentity}
 \lim_{H\to\infty}\frac{T^{S_6}(F;H)}{H^{10}}
 =\lim_{H\to\infty}\frac{T(F;H)}{H^{10}}
 =\int F(b,s)\,db\,d\mu_b(s)\prod_p m_p(\Sigma_p).
\end{equation}

Indeed a primitive sextic field has trivial automorphism group,
since an automorphism of prime order would have a quadratic or
cubic fixed field. Thus for each such basis we have a unique
labelled primitive point by Theorem~\ref{thm:spinorpoints}.
Moreover any order has $O_F(1)$ contributing bases modulo
integral shears. By Proposition~\ref{prop:jac} the bases divided
by $H$ lie in a compact set modulo real shears. Indeed the map
on the quotient by $\Aut_\R(L_\infty)$ is an injective local
diffeomorphism, hence a homeomorphism onto its image. Reducing the shear parameters modulo $\Z^4$ puts these
bases in a fixed compact subset of $\GL_5(\R)$. Only boundedly
many integral changes can carry one such basis to another.

Write $T_D^{S_6},T_D$ for the sums with multiplier $k_D$.
Take $P=P_0\cup\{p:p\le z\}$ and form $\mathcal N_D$ with the
local tests at $P$. Let $\mathcal N_D^*$ be the part for which
each of the unramified types $(6)$, $(5,1)$ and $(2,1,1,1,1)$
occurs somewhere in $P\setminus P_0$. These force a field,
double transitivity and a transposition, hence the group $S_6$.
Thus for $X=H^{10}$,
\[
           \mathcal N_D^*-O_F(X/z)\le T_D^{S_6}\le T_D\le\mathcal N_D .
\]
Indeed, having forced a field in the lower bound, we need only
remove orders $R$ nonmaximal at some $p>z$. Each has discriminant
$O_F(X)$ and total weight $O_F(w(R))$ by the bounds for bases
and labels. The error follows by Theorem~\ref{thm:linear} and
Corollary~\ref{cor:allorders}.

We can remove $k_D$ in the two field sums with error $o_F(X)$
as $H$ and then $D$ tend to infinity. To see this, fix $J_0$.
By Corollary~\ref{cor:tails}, only $O_F(XJ_0^{-1/50})$
contributing primitive fields have $J(L)>J_0$, since
$|\disc L|\asymp_F X$. For the others $\ell(L)\gg_{F,J_0}H$.
Take all five scales equal to $H$ in Lemma~\ref{lem:10.2},
using the compact set of bases above and making the bounded
orthogonal corrections of \S\ref{s:bases}. Then
\[
                    U\ll_F 1+(H/\ell(L))^2\ll_{F,J_0}1 .
\]
Since $B/H$ and its inverse are bounded, \eqref{eq:5.1}
compares the chart norm with the quotient norm after division
by $H$. Thus the contributing spinors for this labelled form lie
in a bounded box in reduced coordinates by \eqref{eq:4.1}
and \eqref{eq:4.2}. In particular $W_F\ll_{F,J_0}1$, so
$k_D=1$ for $D$ sufficiently large. Now let $J_0$ tend to infinity.

Divide the inequalities by $X$ and use \eqref{eq:compactavg},
first letting $H$ and then $D$ tend to infinity. The starred
count is a finite disjoint union of local specifications.
By \eqref{eq:pmax} and \eqref{eq:masspoly} each of the three
types has mass proportion at least an absolute $c_0>0$ at
each unrestricted prime, since the automorphism orders are
$6,5,48$. Thus requiring all three loses a proportion at most
$3(1-c_0)^{\#(P\setminus P_0)}$. Both $m_p^0$ and the
unrestricted $m_p(\Sigma_p)$ are $1+O(p^{-2})$. Letting
$z\to\infty$ proves \eqref{eq:fieldidentity}. This formula
also holds upon imposing a discriminant interval, by continuous
approximation since its boundary has measure zero by \eqref{eq:jac}.

\subsection{Forgetting the basis}\label{s:basisaverage}

\begin{proposition}\label{prop:localfields}
Let $\Sigma_p$ be a set of sextic \'etale $\Q_p$-algebras up to
isomorphism, unrestricted outside a finite set $P_0$ of primes.
The number of $S_6$-fields $L$ with $|\disc L|\le X$, real algebra
$L_\infty$ and $L\otimes\Q_p\in\Sigma_p$ for every $p$ is
\begin{equation}\label{eq:localmain}
 \frac{X}{2|\Aut_\R L_\infty|}
  \prod_p\left((1-p^{-1})\sum_{E\in\Sigma_p}
           \frac{|\disc\OO_E|_p}{|\Aut_{\Q_p} E|}\right)+o(X).
\end{equation}
The number of primitive sextic fields with Galois group other than
$S_6$ satisfying the same conditions is $o(X)$.
\end{proposition}

\begin{proof}
We now pass from \eqref{eq:fieldidentity} to the count of fields.
It suffices to average over the equations of the hyperplanes,
since we can give total weight one to the bases of each kernel.

Use the notation of Proposition~\ref{prop:jac} for $L=L_\infty$.
Give $L/\R$ the quotient metric of \S\ref{s:11}, rescaled so
the reference basis has covolume one. Put
\[
 t=|\det M|,\qquad d(M)=|D_L|t^2,\qquad
 \Lambda_M=t^{-1/5}M\Z^5,\qquad \Gamma_5=\GL_5(\Z).
\]
Modulo real shears, $t^{-1/5}M$ specifies the last row $\xi$ of
its inverse and the ordered basis $A$ of
$\Lambda_\xi=\Lambda_M\cap\ker\xi$ given by its first four columns.
As we replace $M$ by $M\gamma$ for $\gamma\in\Gamma_5/\mathcal U(\Z)$
these run once through the primitive dual vectors and the ordered
bases of their kernels. We have $\covol\Lambda_\xi=|\xi|$ by
considering the distance of a completing vector from the kernel.

Take a smooth nonnegative $\Aut_\R L$-invariant function $\psi$
of integral one on the dual of $L/\R$, supported on $1<|\xi|<2$ where $\xi(uv)$ has
signature $(3,3)$ on $L$. For example, in split coordinates
take equal numbers of $1$'s and $-1$'s at the real places
and nonzero purely imaginary conjugate pairs at the complex
places, and rescale. Splitting off the hyperbolic plane containing
$1$ gives signature $(2,2)$ on the middle space.

Write $\lambda_1$ for the length of a shortest nonzero lattice
vector. For $Y\ge1$ give the equation $\xi$ weight
\[
        Y^{-5}\theta(Y\lambda_1(\Lambda_\xi))
                                  \sum_{j\ge1}\psi(j\xi/Y),
\]
where $\theta$ is continuous between zero and one, zero up to
$1/4$ and one from $1/2$ onwards. For fixed $Y$ the weight has
compact support modulo changes of kernel basis. Indeed
$\covol\Lambda_\xi\le2Y$ and $\lambda_1(\Lambda_\xi)\ge1/(4Y)$,
so $|\xi|=\covol\Lambda_\xi\gg_Y1$ and only boundedly many $j$
occur. A completing vector has length $1/|\xi|$ modulo real shears.
The successive minima theorem gives a kernel basis $A$ of
bounded norm, where $\|A\|^2$ is the sum of the squared lengths
of its columns in the quotient metric. Take a nonnegative
continuous function $\chi$ of compact support, positive up to
this bound. Distribute the weight among the bases in proportion
to $\chi(\|A\|)$, setting all weights to zero if the sum vanishes.
The resulting continuous weight $\Phi_Y(M)$ is invariant under
$\Aut_\R L$, positive scaling and real shears, with compact
support modulo these operations.

Its sum $W_Y(M)$ over $\Gamma_5/\mathcal U(\Z)$ is particularly simple.
Every dual vector of length less than $2Y$ kills a shortest
vector if $\lambda_1(\Lambda_M)\le1/(2Y)$, by integrality.
Otherwise all cutoffs are one. Hence we may replace $\Lambda_\xi$
by $\Lambda_M$ in the cutoff. Writing each nonzero dual vector
uniquely as $j\xi$ gives
\begin{equation}\label{eq:archtest}
 W_Y(M)=\theta(Y\lambda_1(\Lambda_M))
               Y^{-5}\sum_{\eta\in\Lambda_M^*}\psi(\eta/Y)
             \ll1,\qquad W_Y(M)\longrightarrow1 .
\end{equation}
Indeed the normalized sum equals $\sum_{v\in\Lambda_M}\widehat\psi(Yv)$
by Poisson summation. On the support of the cutoff the points
$Yv$ are $1/4$-separated, giving the bound by rapid decay.
On compact sets of lattices the convergence to
$\widehat\psi(0)=1$ is uniform.

Apply \eqref{eq:fieldidentity} with the weight $\Phi_Y$ on
$1/2<d(M)\le1$, viewed as a function of $(b,s)$.
This is permitted by Proposition~\ref{prop:jac} and the interval
approximation above, using a compact cutoff in $d(M)$ equal to
one on $[1/2,1]$. For either family the left side is the limiting
count in the shell divided by $X$, with each field weighted by
$W_Y$, since the normalization of $M$ is unaffected by
dividing the basis by $H$. By \eqref{eq:jac} the real integral on the right is
\[
 \frac{|c|_\infty^{1/2}}{|\Aut_\R L|}
 \int_{\substack{\GL_5(\R)/\Gamma_5\\1/2<d(M)\le1}}
                W_Y(M)d(M)\,d^\times M ,
\]
by unfolding, since $\mathcal U(\R)/\mathcal U(\Z)$ has volume one.

Let $Y\to\infty$. On the counting side \eqref{eq:archtest}
removes the weights uniformly on compact sets of shapes,
so the error on $\mathcal K(J_0)$ divided by $X$ tends to
zero uniformly in $X$ by Theorem~\ref{thm:linear}.
Corollary~\ref{cor:tails} bounds both counts outside
$\mathcal K(J_0)$ by $O(XJ_0^{-1/50})$, and we let $J_0$
tend to infinity.
On the integral side dominated convergence and \eqref{eq:archmass}
give $|c|_\infty^{1/2}\prod_{j=2}^5\zeta(j)/(4|\Aut_\R L|)$.
Multiplication by $\prod_p m_p(\Sigma_p)$ cancels the zeta
factors and $c$ by \eqref{eq:pmax} and the product formula.
Thus both families have half the stated main term in the shell.
Summing over dyadic intervals gives \eqref{eq:localmain} by
Theorem~\ref{thm:linear}, and subtraction gives the last assertion.
\end{proof}

\subsection{Proofs of Theorems~\ref{main:density} and~\ref{main:orders}}

Without local restrictions the factor at $p$ in \eqref{eq:localmain}
is $\alpha_p$ by \eqref{eq:masspoly}. Since
$|\Aut_\R(L_\infty)|=2^i i!(6-2i)!$ and $\Disc(L)$ has sign $(-1)^i$,
Theorem~\ref{main:density} follows. Here and below we may use
strict inequalities by comparing the counts at $(1-\eps)X$ and
$X$ and letting $\eps$ tend to zero.

We pass from fields to orders in a form that will also apply to
the towers in \S\ref{s:towers}. Suppose a family has a field
density and for each $L$ we identify $\Aut_\Q(L)$ with a fixed
group $G$. If the local algebras with their $G$-actions have
independent limiting distributions at every finite set of primes,
the multiplier on the field density is
\begin{equation}\label{eq:ordermultiplier}
 \frac1{|G|}\sum_{g\in G}\prod_p
 \mathbf E\left[\sum_{\substack{R_p\subseteq\OO_p\\gR_p=R_p}}
                         [\OO_p:R_p]^{-2}\right],
\end{equation}
where $\OO_p=\OO_L\otimes\Z_p$ with its induced $G$-action and
the sum is over $\Z_p$-orders. Indeed, isomorphism classes of
orders in $L$ are $G$-orbits, since every isomorphism extends
to $L$. At index $m$ apply Burnside's lemma. The count fixed
by $g$ factors over $p^j\parallel m$ by the Chinese remainder
theorem. Since $\Disc(R)=m^2\Disc(L)$, applying the field count
at $X/m^2$ gives exactly the terms of index $m$ above.
Proposition~\ref{prop:5.3} and Theorem~\ref{thm:linear} give
the summable majorant $O(a(m)/m^2)$ after division by $X$.

For $S_6$-fields $G$ is trivial. By \eqref{eq:localmain} we
replace each $\alpha_p$ by
\[
 \frac{p-1}p\sum_E\frac{1}{|\Aut_{\Q_p}(E)|\Disc_p(E)}
     \sum_{R_p\subseteq\OO_E}[\OO_E:R_p]^{-2}=\beta_p,
\]
since the copies of $R_p$ form one $\Aut_{\Q_p}(E)$-orbit with
stabilizer $\Aut_{\Z_p}(R_p)$. This proves Theorem~\ref{main:orders}.
The same majorant shows that the orders in the remaining
primitive fields contribute $o(X)$.

\section{The number of all sextic fields and orders by signature}\label{s:towers}

In counting all quartic fields one must add to the contribution of
the $S_4$-fields that of the $D_4$-fields~\cite{Quartic}. In degree six
there are three such further contributions, arising from the groups
\[
                  C_2\wr C_3,\qquad C_2\wr S_3,\qquad S_3\wr C_2.
\]
The first two groups preserve a partition into three pairs,
giving a cubic subfield, and the third a partition into two
triples, giving a quadratic subfield. The corresponding field
counts are due to Kl\"uners~\cite{Klueners} and Alberts, Lemke
Oliver, Wang and Wood~\cite{ALWW}. We record the dependence on
the signature and include the orders in these fields.

Write $r_1(L)$ and $r_2(L)$ for the numbers of real and complex
places of $L$. Let $F$ run through the quadratic and cubic fields,
up to isomorphism. Put $n=6/[F:\Q]$, $D_F=|\Disc(F)|$,
$\rho_F=\operatorname{Res}_{s=1}\zeta_F(s)$, and $G_n=Z(S_n)$, the
center of $S_n$. Thus $|G_2|=2$ and $|G_3|=1$. Define
\begin{equation}\label{eq:towerdensity}
 B_F(t)=\frac{|G_n|\rho_F}{2|\Aut(F)|D_F^n\zeta_F(n)}
  \left(\frac{1+\binom n2 t}{n!}\right)^{r_1(F)}
  \left(\frac{t^n}{n!}\right)^{r_2(F)} .
\end{equation}
To count orders, choose independently at each finite place $v$ of
$F$ an \'etale $F_v$-algebra $E_v$ of degree $n$, with probability
proportional to $|\Disc(E_v/F_v)|_v/|\Aut_{F_v}(E_v)|$.
Put $\OO_p=\prod_{v\mid p}\OO_{E_v}$. When $n=2$ the nonidentity
element of $G_2$ acts on each factor by the quadratic involution.
Let $A_F$ be the multiplier \eqref{eq:ordermultiplier} for
these local laws and $G=G_n$. This includes orders that do
not contain $\OO_F\otimes\Z_p$. When $n=2$ the average over
$g$ is outside the product because the same global involution
acts at every prime.

\begin{corollary}\label{main:all}
Put $P(t)=(1+15t+45t^2+15t^3)/1440$. The numbers of sextic fields
and of orders in sextic fields, up to isomorphism, with $6-2i$ real
embeddings and absolute discriminant less than $X$ are asymptotic,
respectively, to $X$ times the coefficients of $t^i$ in
\begin{equation}\label{eq:towerconstants}
 P(t)\prod_p\alpha_p+\sum_F B_F(t)
 \qquad\text{and}\qquad
 P(t)\prod_p\beta_p+\sum_F A_F B_F(t).
\end{equation}
All the sums and products converge absolutely.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:localfields} for primitive fields and
\cite[Table~2]{ALWW} for imprimitive fields, only $S_6$ and the
three wreath products can contribute main terms. This holds also
for orders by Proposition~\ref{prop:5.3} and
Corollary~\ref{cor:allorders}.

Fix $F$ and let $B$ be the Galois group of its normal closure
acting on the embeddings of $F$. For
degree-$n$ extensions of $F$ with relative group $S_n$ the relative
discriminant bound is $Y=X/D_F^n$. By the quadratic and cubic
density theorems~\cite{DW,BSW}, the number up to $F$-isomorphism,
counted with weight $t^{r_2(L)}$, is
\[
                    |\Aut(F)| B_F(t)X+o_F(X)
\]
coefficientwise, with the above local distributions at any finitely many places. Indeed the
finite masses give $1/\zeta_F(n)$ and the factor $|G_n|$ removes
the automorphism weight in \cite[Theorem~2]{BSW}. At a real place
the $n$ letters are fixed or a single pair is interchanged, giving
masses $1/n!$ and $\binom n2/n!$. At a complex place the sole
algebra $\C^n$ has $n!$ automorphisms and contributes $n$ complex
places, giving the factor $t^n/n!$.

We may require the group over $\Q$ to be $S_n\wr B$. Indeed each
of the three full wreath products has a unique nontrivial block
system. A block meeting two of the given blocks contains both in
their entirety, by the permutations supported on each, and the
degrees on and within blocks are prime. Thus the intermediate
field is unique. Its degree determines the block size $n$, and
the action on the blocks is the action on the embeddings of $F$.
Hence of the three wreath products only $S_n\wr B$ can occur.
All other imprimitive groups contribute $o(X)$ fields, each
admitting at most six embeddings of $F$. In particular the
overlap of the two types of towers contributes $o(X)$.

By the supports of the transpositions, the centralizer of
$S_n\wr B$ preserves each block, acting on all blocks by the
same element of $G_n$. Thus $\Aut_\Q(L)=G_n$ fixes $F$
pointwise. Each $L$ occurs $|\Aut(F)|$ times up to $F$-isomorphism,
once for each embedding of $F$, giving the term $B_F(t)$.

The action of $G_n$ is the one specified above, so
\eqref{eq:ordermultiplier} gives $A_F B_F(t)$ for the orders.

It remains to justify summation over $F$ and $m$. Put
$h_2=|\operatorname{Cl}_F[2]|\ll_\eps D_F^{1/2+\eps}$. For the
number of relative $S_n$-extensions of discriminant norm at most
$Y=X/D_F^n$, Lemke Oliver, Wang and Wood~\cite[Lemma~5.8 and
Corollary~3.2]{LOWW} give the bounds $O_\eps(YD_F^\eps h_2)$
for $n=2$ and $O_\eps(YD_F^{1+\eps}h_2^{2/3})$ for \mbox{$n=3$}.
Both are $O_\eps(XD_F^{-3/2+\eps})$ on adjusting $\eps$.
Thus after division by $X$ the contribution at index $m$ is
$O_\eps(D_F^{-3/2+\eps}a(m)/m^2)$, summable over $F$ and $m$
for $0<\eps<1/2$ by Davenport and Heilbronn~\cite{DH} and
Proposition~\ref{prop:5.3}. The case $m=1$ gives the field count.
\end{proof}

\phantomsection
\pdfbookmark[1]{Acknowledgments}{acknowledgments}
\vspace{-.1in}
\subsection*{Acknowledgments}

This work represents a human--AI collaboration, with the two named authors also working closely with Claude and GPT.   We are very thankful to Seok Hyeong Lee, Peter Sarnak, Arul Shankar, Takashi Taniguchi, Frank Thorne, Sameera Vemulapalli, Xioheng Wang, and Kevin Wilson for helpful  conversations.  
We also thank the National Science Foundation for its kind support (Grants DMS-2302590 and DMS-2618934).

%\phantomsection
%\pdfbookmark[1]{References}{references}
%\small


\begin{thebibliography}{99}
%\setlength{\itemsep}{.27em}\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}

\bibitem{ALWW} B. Alberts, R. J. Lemke Oliver, J. Wang,
and M. Matchett Wood, Inductive methods for counting
number fields, \emph{J. Reine Angew. Math.} \textbf{835} (2026), 3--61.

\bibitem{Quartic} M. Bhargava, The density of discriminants
of quartic rings and fields, \emph{Ann. of Math.} (2) \textbf{162}
(2005), 1031--1063.

\bibitem{Quintic} M. Bhargava, The density of discriminants
of quintic rings and fields, \emph{Ann. of Math.} (2)
\textbf{172} (2010), 1559--1591.

\bibitem{Mass} M. Bhargava, Mass formulae for extensions
of local fields, and conjectures on the density of number field
discriminants, \emph{Int. Math. Res. Not. IMRN} (2007), Art.~ID
rnm052.

\bibitem{HCLIII} M. Bhargava, Higher composition laws III.
The parametrization of quartic rings, \emph{Ann. of Math.} (2)
\textbf{159} (2004), 1329--1360.

\bibitem{HCLIV} M. Bhargava, Higher composition laws IV.
The parametrization of quintic rings, \emph{Ann. of Math.} (2)
\textbf{167} (2008), 53--94.

\bibitem{BST} M. Bhargava, A. Shankar, and J. Tsimerman,
On the Davenport--Heilbronn theorems and second order terms,
\emph{Invent. Math.} \textbf{193} (2013), 439--499.

\bibitem{BSW} M. Bhargava, A. Shankar, and
X. Wang, Geometry-of-numbers methods over global fields I.
Prehomogeneous vector spaces, \href{https://arxiv.org/abs/1512.03035}{arXiv:1512.03035}.

\bibitem{BHC} A. Borel and Harish-Chandra,
Arithmetic subgroups of algebraic groups, \emph{Ann. of Math.} (2)
\textbf{75} (1962), 485--535.

\bibitem{Brakenhoff} J. F. Brakenhoff,
\emph{Counting problems for number rings}, Ph.D. thesis,
Leiden University, 2009.

\bibitem{DW} B. Datskovsky and D. J. Wright,
Density of discriminants of cubic extensions, \emph{J. Reine
Angew. Math.} \textbf{386} (1988), 116--138.

\bibitem{DH} H. Davenport and H. Heilbronn,
On the density of discriminants of cubic fields. II,
\emph{Proc. Roy. Soc. London Ser. A} \textbf{322} (1971), 405--420.

\bibitem{EMV} M. Einsiedler, G. Margulis, and
A. Venkatesh, Effective equidistribution for closed orbits
of semisimple groups on homogeneous spaces, \emph{Invent. Math.}
\textbf{177} (2009), 137--212.

\bibitem{FR} T. Fisher and L. Radi\v cevi\'c, Computing structure
constants for rings of finite rank from minimal free resolutions,
\emph{Math. Res. Lett.} \textbf{30} (2023), 1011--1044.

\bibitem{KMTB} N. Kaplan, J. Marcinek, and
R. Takloo-Bighash, Distribution of orders in number fields,
\emph{Res. Math. Sci.} \textbf{2} (2015), Art.~6.

\bibitem{Klueners} J. Kl\"uners, The distribution of number
fields with wreath products as Galois groups,
\emph{Int. J. Number Theory} \textbf{8} (2012), 845--858.

\bibitem{Kottwitz} R. E. Kottwitz, Tamagawa numbers,
\emph{Ann. of Math.} (2) \textbf{127} (1988), 629--646.

\bibitem{Lee} S. H. Lee, \emph{Parametrizing rings of rank 6},
Ph.D. thesis, Princeton University, 2022.

\bibitem{LOWW} R. Lemke Oliver, J. Wang, and M. Matchett Wood,
The average size of $3$-torsion in class groups of $2$-extensions,
\emph{Forum Math. Pi} \textbf{13} (2025), e19, 1--43.

\bibitem{PR} V. Platonov and A. Rapinchuk,
\emph{Algebraic Groups and Number Theory}, Pure and Applied
Mathematics \textbf{139}, Academic Press, Boston, MA, 1994.

\end{thebibliography}
\end{document}